\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{url}
\makeatletter
\g@addto@macro{\UrlBreaks}{\UrlOrds\do\_\do\-}
\makeatother
\usepackage[margin=1.1in]{geometry}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=green!40!black,
  urlcolor=blue!50!black,
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\arcosh}{arcosh}

\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\supp}{supp}

\newcommand{\HH}{\mathbb{H}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\DD}{\mathbb{D}}
\newcommand{\Sph}{\mathbb{S}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}

\title[First Laplace eigenvalues of hyperbolic orbifolds and genus-two surfaces]{First Laplace eigenvalues of compact hyperbolic $2$-orbifolds and genus-two surfaces}

\author{Yao Xu}
\thanks{ORCID \href{https://orcid.org/0009-0002-9474-642X}{0009-0002-9474-642X}.
Paper and code, DOI \href{https://doi.org/10.5281/zenodo.24730508}{10.5281/zenodo.24730508}.}

\begin{document}

\begin{abstract}
We determine the set $E \subset (0,\infty)$ of first positive eigenvalues of the positive Laplace--Beltrami operator across all compact, connected, orientable hyperbolic $2$-orbifolds, proving Conjecture~4.2 of Kravchuk, Maz\'a\v{c}, and Pal:
\[
  E = \bigl(0, \lambda_1(O(2,3,9))\bigr] \cup \bigl\{\lambda_1(O(2,3,8)),\, \lambda_1(O(2,4,5)),\, \lambda_1(O(2,3,7))\bigr\},
\]
together with all four uniqueness statements for the isolated values and the right endpoint of the interval.
Using the same programme of certified quasimodes, folded-pants parametrizations, symmetry-constrained local variation certificates, and interval box covers, we also prove that among all closed, connected, orientable hyperbolic surfaces of genus two, the Bolza surface $B$ uniquely (up to isometry) maximizes $\lambda_1$, with
\[
  3.8388872588421995137 < \lambda_1(B) < 3.8388872588421995235.
\]
Working on the hyperelliptic quotient $Y_X = X/\langle\iota_X\rangle$, we establish unique maximality of the regular octahedral orbifold $Y_B = B/\langle\iota_B\rangle$ in signature $[0;2,2,2,2,2,2]$, extend maximality to all compact orientable hyperbolic $2$-orbifolds of underlying genus two, and prove the quantitative local stability bounds $\lambda_1(B) - \lambda_1(X) > \|p\|_2^2/1200$ and $\lambda_1(B) - \lambda_1(X) > d_{\mathcal{M}}(X, B)^2/67500$ whenever $0 < \|p\|_2 \le 0.07$, where $p \in \RR^{12}$ records the changes in the hyperbolic cosines of the edge lengths of a geodesic octahedral triangulation of $Y_X$ and $d_{\mathcal{M}}$ is the Teichm\"uller distance.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $X = \Gamma \backslash \HH^2$ be a compact, connected, orientable hyperbolic $2$-orbifold of constant Gaussian curvature $-1$, where $\Gamma \subset \PSL_2(\RR)$ is a discrete cocompact Fuchsian group.
Equivalently, passing to a finite-index torsion-free normal subgroup $\Gamma' \trianglelefteq \Gamma$, $X$ is the quotient of a closed, connected, orientable hyperbolic surface $X' = \Gamma' \backslash \HH^2$ by the finite isometry group $\Gamma/\Gamma'$.
Topologically, $X$ is classified by its signature $[g; k_1, \dots, k_r]$, where $g \ge 0$ is the genus of the underlying surface, $r \ge 0$ is the number of cone points with integer orders $2 \le k_1 \le \dots \le k_r$, and the orbifold Euler characteristic
\begin{equation}\label{eq:euler}
  \chi(X) = 2 - 2g - \sum_{i=1}^r \frac{k_i - 1}{k_i}
\end{equation}
is negative; the hyperbolic area of $X$ is $\Area(X) = -2\pi\chi(X)$ \cite[\S 4.1, eq.~(185)]{KMP24} (in particular, $\Area(X) = 4\pi$ for a smooth closed hyperbolic surface of genus two, where $g = 2$ and $r = 0$).
The positive Laplace--Beltrami operator $-\Delta_X$ on $L^2(X)$ has discrete spectrum
\[
  0 = \lambda_0(X) < \lambda_1(X) \le \lambda_2(X) \le \cdots \longrightarrow \infty,
\]
repeated with multiplicity. (Kravchuk, Maz\'a\v{c}, and Pal~\cite[\S 1]{KMP24} instead list the distinct eigenvalues and record their multiplicities separately; in both conventions $\lambda_1(X)$ is the first positive eigenvalue of $-\Delta_X$.)

This paper resolves two extremal problems for $\lambda_1(X)$ within one programme combining certified quasimodes, folded-pants parametrizations, symmetry-constrained local variation certificates, and interval box covers: the exact image of $\lambda_1$ across all compact orientable hyperbolic $2$-orbifolds (Part~\ref{part:kmp}), and the global maximization of $\lambda_1$ in genus two (Part~\ref{part:bolza}).

For integers $2 \le p \le q \le r$ with $1/p + 1/q + 1/r < 1$, the signature $[0;p,q,r]$ is rigid: up to isometry there is a unique compact orientable hyperbolic $2$-orbifold $O(p,q,r)$ of this signature, obtained by doubling the hyperbolic triangle $T(p,q,r)$ of interior angles $\pi/p, \pi/q, \pi/r$ across its boundary.
On the two-dimensional moduli space of signature $[0;2,2,2,3]$, there is a unique isometry class $X_*$ admitting an order-three isometry that cyclically permutes the three order-two cone points (Proposition~\ref{prop:covers}); it is a degree-three orbifold cover of $O(2,3,9)$.
In \cite[\S 4.6, Conjecture~4.2]{KMP24}, Kravchuk, Maz\'a\v{c}, and Pal conjectured the exact image of $X \mapsto \lambda_1(X)$ over all compact orientable hyperbolic $2$-orbifolds together with the uniqueness of the realizing orbifolds at the top of the spectrum.
Our first main theorem proves this conjecture in full.

\begin{theorem}\label{thm:kmp}
Let $E \subset (0,\infty)$ be the set of first positive Laplace eigenvalues $\lambda_1(X)$ as $X$ ranges over all compact, connected, orientable hyperbolic $2$-orbifolds. Then
\[
  E = \bigl(0, \lambda_1(O(2,3,9))\bigr] \cup \bigl\{\lambda_1(O(2,3,8)),\, \lambda_1(O(2,4,5)),\, \lambda_1(O(2,3,7))\bigr\}.
\]
Moreover, the four distinguished values are strictly ordered as
\[
  \lambda_1(O(2,3,9)) < \lambda_1(O(2,3,8)) < \lambda_1(O(2,4,5)) < \lambda_1(O(2,3,7)),
\]
and the realizing orbifolds are precisely as follows:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\lambda_1(O(2,3,7))$ occurs only on $O(2,3,7)$;
  \item $\lambda_1(O(2,4,5))$ occurs only on $O(2,4,5)$;
  \item $\lambda_1(O(2,3,8))$ occurs precisely on $O(2,3,8)$ and $O(3,3,4)$;
  \item $\lambda_1(O(2,3,9))$ occurs precisely on $O(2,3,9)$ and the $\ZZ_3$-symmetric orbifold $X_*$ of signature $[0;2,2,2,3]$.
\end{enumerate}
\end{theorem}

Among smooth closed, connected, orientable hyperbolic surfaces of genus two, the Bolza surface $B$ is the unique (up to isometry) surface with maximal orientation-preserving isometry group $\Isom^+(B) \cong \GL_2(\FF_3)$ of order $48$ (and full isometry group $\Isom(B)$ of order $96$).
Equivalently, $B$ is obtained by identifying opposite sides of a regular hyperbolic octagon with interior angles $\pi/4$ \cite[\S 7, p.~22]{FBP24}.
Our second main theorem settles the maximization problem for hyperbolic surfaces of genus two, with uniqueness and an enclosure of the maximal value to within $10^{-17}$.

\begin{theorem}\label{thm:bolza}
Let $B$ be the Bolza surface. For every closed, connected, orientable hyperbolic surface $X$ of genus two,
\[
  \lambda_1(X) \le \lambda_1(B),
\]
with equality if and only if $X$ is isometric to $B$.
Moreover, $\lambda_1(B)$ has multiplicity three \cite[Theorem~7.1]{FBP24} and satisfies
\begin{equation}\label{eq:bolza-bracket}
  3.8388872588421995137 < \lambda_1(B) < 3.8388872588421995235.
\end{equation}
\end{theorem}

Every closed orientable hyperbolic surface $X$ of genus two admits a unique hyperelliptic involution $\iota_X \in \Isom^+(X)$ fixing six Weierstrass points.
Its quotient $Y_X := X/\langle\iota_X\rangle$ is a compact, connected, orientable hyperbolic $2$-orbifold of signature $[0;2,2,2,2,2,2]$ (a topological sphere with six cone points of order two, i.e., cone angle $\pi$) and area $2\pi$.
For $X = B$, the quotient $Y_B := B/\langle\iota_B\rangle$ is the regular hyperbolic octahedron with eight congruent equilateral triangular faces of angles $\pi/4$ and edge length $\arcosh(1+\sqrt{2})$ \cite[\S 7.1]{FBP24}.
Because our global proof in Part~\ref{part:bolza} compares $\lambda_1(Y_X)$ directly against $\lambda_1(Y_B) = \lambda_1(B)$, it proves the stronger orbifold statement on the six-cone sphere moduli space, as well as the extension to all compact orientable hyperbolic $2$-orbifolds of underlying genus two (signatures $[2; k_1, \dots, k_r]$ with $r \ge 0$ and integers $k_i \ge 2$).

\begin{corollary}\label{cor:octahedron}
Among all compact, connected, orientable hyperbolic $2$-orbifolds $Y$ of signature $[0;2,2,2,2,2,2]$, the regular octahedral orbifold $Y_B$ uniquely (up to isometry) maximizes $\lambda_1$:
\[
  \lambda_1(Y) \le \lambda_1(Y_B) = \lambda_1(B),
\]
with equality if and only if $Y$ is isometric to $Y_B$.
\end{corollary}

\begin{corollary}\label{cor:orbifolds-g2}
For every compact, connected, orientable hyperbolic $2$-orbifold $Z$ of underlying genus two,
\[
  \lambda_1(Z) \le \lambda_1(B),
\]
with equality if and only if $Z$ has no cone points and is isometric to $B$.
In fact, if $Z$ has at least one cone point, then $\lambda_1(Z) \le 16/5 < \lambda_1(B)$.
\end{corollary}

In a neighborhood of $Y_B$ parametrized by the twelve edge-cosh shifts $p_e := \cosh\ell_e - (1+\sqrt{2})$ of the marked geodesic octahedral triangulation (Section~\ref{sec:bolza-local}), the sixth-order local comparison also yields a quantitative stability estimate in both edge coordinates and Teichm\"uller distance on the genus-two moduli space $\mathcal{M}_2$, where we use the standard convention $d_{\mathcal{M}}(X, B) := \inf_f \tfrac{1}{2}\log K(f)$ over quasiconformal homeomorphisms $f \colon B \to X$ with maximal dilatation $K(f)$.

\begin{theorem}\label{thm:stability}
Let $X$ be a closed orientable hyperbolic surface of genus two whose hyperelliptic quotient $Y_X$ lies in the punctured marked octahedral cap $0 < \|p\|_2 \le 0.07$ around $Y_B$.
Then
\begin{equation}\label{eq:stability-bounds}
  \lambda_1(B) - \lambda_1(X) \ge \lambda_1(Y_B) - \lambda_1(Y_X) > \frac{\|p\|_2^2}{1200}
  \qquad\text{and}\qquad
  \lambda_1(B) - \lambda_1(X) > \frac{d_{\mathcal{M}}(X, B)^2}{67500}.
\end{equation}
Near $B$, the deficit $\lambda_1(B) - \lambda_1(X)$ is comparable to $|v| + \|p\|_2^2$, where $v \in \RR^3$ is the antipodal-even tangent component of $p$ defined in~\eqref{eq:edge-decomp}.
Real-analytic fixed-angle arcs tangent to any nonzero antipodal-odd tangent direction attain the quadratic order.
\end{theorem}

\subsection*{Related work and scope}
Using conformal bootstrap inequalities for holomorphic modular forms together with Yang--Yau bounds, Kravchuk, Maz\'a\v{c}, and Pal~\cite[\S 4.6, Theorem~4.3]{KMP24} reduced $\lambda_1(X) \ge 15.7$ to nine orbifold signatures and proved exact rational single-correlator upper bounds (recalled in Section~\ref{subsec:bootstrap}).
They also obtained nonrigorous numerical estimates for the four distinguished candidate values, identified the covering quotients $O(3,3,4) \to O(2,3,8)$ and $X_* \to O(2,3,9)$ (noting in~\cite[\S 4.4, n.~23]{KMP24} that $\ZZ_3$-invariance of the first eigenfunction on $X_*$ was expected rather than proved), and observed that continuity and degeneration yield the full interval $(0, \lambda_1(O(2,3,9))]$ once the endpoint is established~\cite[\S\S 4.3--4.4, Tables~2 and~5; \S 4.6, Conjecture~4.2 and p.~53]{KMP24}.
They left open the four triangle comparisons and the global maximization problem on $[0;2,2,2,3]$~\cite[\S 4.6, items~(1)--(5)]{KMP24}.
Subsequent literature continued to record the exact image $E$ as conjectural: Magee~\cite[\S 1.1, p.~5]{Magee24} recalled the same remaining triangle comparisons and four-cone maximization problem, and both Adve~\cite[\S 6.1, Conjecture~6.1 and eq.~(6.1)]{Adve25} and Hide and Petri~\cite[\S 1.2]{HP26} still describe the full classification of $E$ as conjectural.
Maz\'a\v{c}'s 2024 workshop slides~\cite[p.~17]{Mazac24} attribute related work in progress to Adve, Bonifacio, Maz\'a\v{c}, Pal, Sarnak, and Xu (no relation to the present author).
Two of the realization clauses also follow from work that appeared while this paper was being prepared.
Cadavid and V\'elez~\cite[\S 8.1]{CV26} established the scalar estimate $\lambda_1(O(2,3,7)) > 85/2$ in their study of Brieskorn homology spheres; together with the bounds of~\cite{KMP24} it gives the unique global maximum at $O(2,3,7)$.
Their Lemmas~8--9~\cite[\S 3]{CV26} are stated under their standing assumption of pairwise coprime cone orders; adapting their base-orbifold isoperimetric argument to $O(2,4,5)$ (with $\delta = 1/20$ and $h = 4$), we infer $\lambda_1(O(2,4,5)) \ge 93/4$, which with the earlier upper bounds gives the second-largest value and its unique realizer.
Our right-triangle certificates in Section~\ref{sec:triangles} give independent proofs of these separations.
Along $O(2,3,m)$, strict comparison of conformal densities~\cite[Lemmas~3.1 and~4.8]{KRS11} together with the conformal Rayleigh quotient already orders the eigenvalues, including $m = 10$ against $m = 9$; we certify the absolute separation at $15.7$ needed for the signature reduction.
In a neighboring family, Ye~\cite[Theorem~1]{Ye26} determined the maximum on $[0;3,3,3,3]$, attained at the regular tetrahedral orbifold, and showed that the values on that family fill $(0, \lambda_1(O(3,3,9))]$.

Several geometric and analytic ingredients in Part~\ref{part:kmp} have earlier antecedents.
The degree-two branched cover $O(3,3,4) \to O(2,3,8)$ was also recorded by Diarra~\cite[\S 4, p.~50]{Diarra15}; a cover gives a one-sided eigenvalue inequality, whereas proving equality of $\lambda_1$ requires excluding lower eigenvalues on the orthogonal complement of the deck-invariant subspace.
Earlier numerical studies treated the $(2,3,8)$ reflection triangle under all boundary-condition assignments~\cite[\S 4.4]{Ninnemann95}, and Cook~\cite[\S 3.4, pp.~64--68, and Appendices~C--D]{Cook21} used reflections, symmetry sectors, and the hyperbolic Faber--Krahn inequality~\cite[\S 1, pp.~2--3]{AKN23} to bound symmetry sectors of the Bolza surface via $(2,3,8)$ triangles.
Our right-triangle lower bounds build on the planar Crouzeix--Raviart interpolation estimate of You, Xie, and Liu~\cite[\S 3.2, Lemma~3.2, eq.~(3.12)]{YXL18} and Liu~\cite[\S 4, eq.~(18)]{Liu19}; our $[0;2,2,2,3]$ moduli chart uses the orthogonal-seam quadrilateral decomposition of hyperbolic cone pairs of pants~\cite[\S 9, p.~35]{TWZ06}; and the lower subinterval $(0, 3.83]$ already follows from genus-two degeneration of the Bolza surface (cf.~\cite[\S 1]{HP26}) using the collar theorem~\cite[Theorem~4.1.1]{Buser92} together with Jenni's enclosure $3.83 < \lambda_1(B) < 3.85$~\cite[\S 1.2, p.~194]{Jenni84} or Strohmaier and Uski's $10^{-6}$-certified value~\cite[\S 5.3, p.~26]{SU13}.

Maximality of $\lambda_1(B)$ among genus-two hyperbolic surfaces was conjectured by Strohmaier and Uski~\cite[\S 5.3, p.~26]{SU13}, who computed $\lambda_1(B)$ to high precision with a certified error bound of $10^{-6}$ and gave numerical evidence across Teichm\"uller space.
Kapita~\cite[\S 8.5, Table~10]{Kap26} later computed $\lambda_1(B)$ by a conformal Bernstein--B\'ezier discretization, in agreement with this benchmark.
Using conformal bootstrap inequalities for holomorphic differentials, Kravchuk, Maz\'a\v{c}, and Pal~\cite[Theorem~1.1(2) and \S 4.5, pp.~5, 49--50]{KMP24} proved the rigorous universal bound $\lambda_1 < 3.8388976481$ for all compact hyperbolic $2$-orbifolds of underlying genus two and formulated the orbifold conjecture settled by Corollary~\ref{cor:orbifolds-g2}; concurrently Bonifacio~\cite[\S 4.2, eq.~(4.11)]{Bon22} obtained the numerical bound $\lambda_1 \le 3.8388977$ for closed hyperbolic surfaces.
Petri's S\'eminaire Bourbaki survey~\cite[\S 2.2, Conjecture~2.2(a), p.~15]{Petri26} states the conjecture with uniqueness explicitly.
After the first version of this paper appeared, Jeong and Lee, who report having developed this result independently, released a Lean formalization~\cite{JL27} that extends the genus-two statement to all genera: its main theorems state that $\lambda_1(X) \le \lambda_1(B)$ for every closed, connected, oriented hyperbolic surface $X$ of any genus, with equality if and only if $X$ is isometric to $B$, and that $3.83888721 < \lambda_1(B) \le 3.83888726$.

Theorem~\ref{thm:bolza} solves the optimization problem within the class of \emph{hyperbolic} metrics (constant curvature $-1$, fixed area $4\pi$), and must be distinguished from maximizing the scale-invariant product $\lambda_1(g)\Area(g)$ over \emph{all} Riemannian metrics on a genus-two surface.
In the all-metrics problem, Jakobson, Levitin, Nadirashvili, Nigam, and Polterovich~\cite[\S 1.3, Conjecture~1.3.1]{JLNNP05} conjectured the sharp bound $\lambda_1(g)\Area(g) \le 16\pi$, and Nayatani and Shoda~\cite[Main Theorem, p.~2]{NS19} proved that equality $16\pi$ is attained by a one-parameter family of singular branched spherical metrics (curvature $+1$, area $8\pi$, $\lambda_1 = 2$) including the Bolza conformal class.
In constant curvature $-1$, the area is $4\pi$ and $4\pi\lambda_1(B) \approx 48.24 < 16\pi \approx 50.27$.

Theorem~\ref{thm:bolza} must also be distinguished from local maximality results around $B$.
Strohmaier~\cite[\S 4, pp.~21--22]{Stroh16} gave numerical perturbation evidence that $B$ is a local maximum of $\lambda_1$ due to the splitting of its triple first eigenspace.
More recently, Speagle~\cite[Main Theorem, pp.~3--4]{Speagle26} gave a computer-assisted proof of strict local maximality of $B$ in genus-two Teichm\"uller space conditional on cited spectral and geometric inputs, explicitly leaving global maximality open~\cite[Remark~10.3, p.~21]{Speagle26}.
Pullagurla~\cite[Theorems~2--6 and \S 5]{Pul26} subsequently gave an independent computer-assisted proof of strict local maximality, using polynomial quasimodes, a systole-based heat-trace estimate and a conformal chart, and likewise left global maximality open.
The global comparison in Part~\ref{part:bolza} uses the hyperelliptic quotient and gives explicit stability constants on the stated cap.
The methods developed in Part~\ref{part:kmp} for Theorem~\ref{thm:kmp} extend directly to the six-dimensional genus-two problem in Part~\ref{part:bolza}.

The proof of Theorem~\ref{thm:kmp} takes the conformal bootstrap reduction \eqref{eq:kmp-list}--\eqref{eq:kmp-table2} of~\cite{KMP24} as input.
Part~\ref{part:bolza} quotes $m_1(B) = 3$ and the exclusion of one- and two-dimensional representations in the Bolza first eigenspace from Fortier Bourque and Petri~\cite[Theorem~7.1, Lemmas~7.2--7.3]{FBP24} without reproving them.

\subsection*{Overview of the programme}
Section~\ref{sec:prelim} collects the shared preliminaries: the conformal bootstrap inputs from~\cite{KMP24}, the hyperbolic Faber--Krahn and rational Bessel bound $j_{0,1}^2 > 289/50$, and the summary of all certified computations across both parts.

In Part~\ref{part:kmp} (Sections~\ref{sec:covers}--\ref{sec:kmp-proof}), building on \eqref{eq:kmp-list}--\eqref{eq:kmp-table2}, the five components that complete the proof of Theorem~\ref{thm:kmp} are:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Cover spectral gaps} (Section~\ref{sec:covers}): by unfolding reflection quotients into embedded hyperbolic polygons and applying Lemma~\ref{lem:fk}, we bound the non-deck-invariant spectrum below by $3 j_{0,1}^2 > 17.34$ on $X_* \to O(2,3,9)$ and by $4 j_{0,1}^2 > 23.12$ on $O(3,3,4) \to O(2,3,8)$. Combined with \eqref{eq:kmp-table2}, this proves $\lambda_1(X_*) = \lambda_1(O(2,3,9))$ and $\lambda_1(O(3,3,4)) = \lambda_1(O(2,3,8))$.
  \item \emph{Right-triangle enclosures} (Section~\ref{sec:triangles}): using Crouzeix--Raviart nonconforming lower bounds with certified $LDL^{\T}$ inertia and conforming piecewise-affine upper bounds in the Beltrami--Klein disk, we place $O(2,3,10)$, $O(2,4,6)$, and $O(2,5,5)$ strictly below $15.7$, separate $O(2,3,9)$, $O(2,3,8)$, $O(2,4,5)$, and $O(2,3,7)$, and prove that $\lambda_1(O(2,3,9))$ is simple with $\lambda_2(O(2,3,9)) > 39$ (so $\lambda_1(X_*)$ is simple with $\lambda_2(X_*) > 17.34$).
  \item \emph{Reference eigenpair enclosure} (Section~\ref{sec:kmp-mps}): a certified Neumann quasimode on $T(2,3,9)$ proves
  \begin{equation}\label{eq:lambda-star-intro}
    \bigl|\lambda_* - 15.790239662990656\bigr| < 2.5 \times 10^{-9}, \qquad \lambda_* := \lambda_1(X_*) = \lambda_1(O(2,3,9)).
  \end{equation}
  \item \emph{Compact comparison on $[0;2,2,2,3]$} (Sections~\ref{sec:chart}--\ref{sec:comparison}): we parametrize every orbifold $X$ of signature $[0;2,2,2,3]$ by a folded pair of pants with parameters $(d,t)$, where $d = d(X) \in (0, d_*]$ is the minimum distance between distinct order-two cone points, $0 \le t \le d/2$, and $d_* = \arcosh(\tfrac12 + \cos(2\pi/9))$ is attained uniquely by $X_*$. An explicit collar trial gives $\lambda_1(X) < 31/2 < 15.7$ for $0 < d \le 1/2$ (and $< 127/50$ at $d = 1/10$). On $1/2 \le d \le 7/10$, $21$ contiguous interval length boxes prove $\lambda_1(X) < 15.79023 < \lambda_*$. On $7/10 \le d \le d_*$, $\ZZ_3$-isotropy forces the gradient of $\lambda_1$ to vanish at $X_*$, and a quantitative second-variation certificate over $15$ subintervals covering $[0.70, 0.715] \ni d_*$ proves $\lambda_1(X) < \lambda_*$ for every $X \neq X_*$.
  \item \emph{Full lower interval} (Section~\ref{sec:kmp-proof}): the explicit symmetric folded path $t = d/2$ realizes $[127/50, \lambda_*]$, overlapping the genus-two Fenchel--Nielsen degeneration interval $(0, 3.83]$ starting at the Bolza surface via the collar theorem~\cite[Theorem~4.1.1]{Buser92} and the Bolza enclosure of \cite[\S 5.3, p.~26]{SU13} (see also \cite[\S 1.2, p.~194]{Jenni84}).
\end{enumerate}

In Part~\ref{part:bolza} (Sections~\ref{sec:reference}--\ref{sec:bolza-global}), the proof of Theorems~\ref{thm:bolza} and~\ref{thm:stability} and Corollaries~\ref{cor:octahedron}--\ref{cor:orbifolds-g2} has five stages partitioning every candidate surface $X$ with $\lambda_1(X) \ge \lambda_1(B)$ into explicitly verified closed regions, with harmless overlaps at region interfaces and no uncovered seam:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Hyperelliptic quotient and reference value} (Section~\ref{sec:reference}): pullback along $X \to Y_X = X/\langle\iota_X\rangle$ gives $\lambda_1(X) \le \lambda_1(Y_X)$ for every genus-two surface $X$ (even when $X$ has an $\iota_X$-odd first eigenfunction). At $B$, representation theory and~\cite[Theorem~7.1, Lemmas~7.2--7.3]{FBP24} force $\iota_B$ to act trivially on the first eigenspace, giving $\lambda_1(B) = \lambda_1(Y_B) = \lambda_1^D(\Omega_8)$ on the regular right-angled octagon $\Omega_8$, together with $\lambda_2^D(\Omega_8) > 5.78$. A certified radial Dirichlet quasimode on $\Omega_8$ then establishes~\eqref{eq:bolza-bracket} and a broken $H^1$ projection error below $2 \times 10^{-18}$.
  \item \emph{Compact folded-pants chart} (Section~\ref{sec:compact}): every simple closed geodesic $\gamma \subset X$ is preserved setwise by $\iota_X$, with orientation preserved when separating and reversed when nonseparating (Lemma~\ref{lem:hyperelliptic-geodesics}). Explicit $\iota_X$-invariant collar trials exclude separating geodesics of length $\le 4.5$, single geodesics of length $\le 1.54$, and pairs of disjoint geodesics of length $\le 1.8$ whenever $\lambda_1(Y_X) \ge 3.83$. Gendulphe's genus-two Bers constant $B_2 < 4.5$~\cite{Gen11} then produces a theta pants decomposition minimizing its longest cuff among those below $4.5$, placing $Y_X$ in the reduced folded-pants chart with half-lengths $0.77 < d_1 \le d_2 \le d_3 < 2.25$, $d_2 > 0.90$, and normalized fold phases $\tau_1 \in [0, 1/2]$, $\tau_2, \tau_3 \in [0, 1]$. Alternate noncrossing matchings of the six cone points yield explicit closed-form exclusions whenever an alternate decomposition has smaller maximum cuff or enters the excluded short-cuff range.
  \item \emph{Fixed atlas and phase-independent cover} (Section~\ref{sec:phase-free}): over the entire length cube $[0.77, 2.25]^3$, cuff collars of half-width $w = \artanh(1/5)$ are embedded and disjoint, leaving a star-shaped hexagon core around the Lorentz vertex average. Shearing only the collars keeps the mass phase-independent and makes the stiffness separately convex in each normalized fold phase. For $d_1 \le 1.2875$, an analytic Fermi-strip trial ($d_1 \le 0.97$) and constant-cuff polynomial trials on the untrimmed hexagon ($0.97 \le d_1 \le 1.2875$) certify $\lambda_1(Y_X) < 3.838886 < \lambda_1(B)$ at every fold phase.
  \item \emph{Sixth-order local comparison and stability} (Section~\ref{sec:bolza-local}): analytic isotopy from the symmetric Bolza point $(d_*, \tau_*)$ (with $d_* = \arcosh(1+\sqrt{2})$ in Part~\ref{part:bolza}) maintains twelve geodesic arcs bounding eight hyperbolic triangles with octahedral incidence throughout the chart. Transporting the three Bolza eigenmodes by normalized barycentric coordinates and adding equivariant conforming piecewise-affine correctors yields a $3 \times 3$ signed Rayleigh matrix $F(p)$ and an area-adjusted trace $T(p)$ whose Taylor expansion through degree six is enclosed by Duffy quadrature. Positive facial majorants control all higher orders. On the punctured cap $0 < \|p\|_2 \le 0.07$, necessary positive-semidefiniteness inequalities force $T(p)/\|p\|_2^2 < -0.1374$, ruling out $\lambda_1(Y_X) \ge \lambda_1(B)$ and, after shifting by $(\|p\|_2^2/100)I$, proving Theorem~\ref{thm:stability}.
  \item \emph{Global closed box partition and uniqueness} (Section~\ref{sec:bolza-global}): the remaining domain $d_1 \in [1.2875, 2.25]$ is divided into $14$ length layers ($17{,}920$ exact rational roots) and partitioned into $425{,}599$ closed leaves. Each leaf is certified as strictly unordered, excluded geometrically by alternate matchings, excluded below $3.838886$ by a phase-free or phase-dependent conforming polynomial Rayleigh trial checked at all eight phase corners, or handled by the sixth-order centered comparison (which either rules out $F(p) \succeq 0$ outside the cap or places the leaf inside the uniform cap $\|p\|_2 \le 0.07$). Only $p = 0$ survives, identifying $Y_X \cong Y_B$ and, by uniqueness of the smooth connected double cover, $X \cong B$.
\end{enumerate}

\section{Preliminaries: bootstrap inputs, Faber--Krahn bounds, and certified computation}\label{sec:prelim}

\subsection{Conformal bootstrap inputs}\label{subsec:bootstrap}
In Part~\ref{part:kmp}, we rely on two rigorous results of Kravchuk, Maz\'a\v{c}, and Pal~\cite{KMP24}.
First, by~\cite[\S 4.6, Theorem~4.3]{KMP24}, if a compact orientable hyperbolic $2$-orbifold $X$ satisfies $\lambda_1(X) \ge 15.7$, then its signature belongs to the nine-element list
\begin{equation}\label{eq:kmp-list}
\begin{gathered}
  [0;2,3,7],\; [0;2,3,8],\; [0;2,3,9],\; [0;2,3,10],\; [0;2,4,5],\; [0;2,4,6],\; [0;2,5,5],\; [0;3,3,4],\\
  [0;2,2,2,3].
\end{gathered}
\end{equation}
Second, we use their exact rational single-correlator upper bounds~\cite[\S 4.4, eq.~(188) and Table~2]{KMP24}: if $n_{\min}$ denotes the smallest integer $n \ge 1$ for which the Riemann--Roch multiplicity~\cite[\S 4.2, eq.~(186)]{KMP24}
\begin{equation}\label{eq:rr}
  \ell_n = (g - 1)(2n - 1) + \sum_{i=1}^r \left\lfloor n\,\frac{k_i - 1}{k_i} \right\rfloor + \delta_{n,1}
\end{equation}
is positive, then $\lambda_1(X) < \lambda_1^{\mathrm{single}}(n_{\min})$, where the rational numbers
\begin{equation}\label{eq:kmp-table2}
\begin{aligned}
  \lambda_1^{\mathrm{single}}(2) &= 15.79144, & \lambda_1^{\mathrm{single}}(3) &= 23.07917,\\
  \lambda_1^{\mathrm{single}}(4) &= 30.35432, & \lambda_1^{\mathrm{single}}(6) &= 44.8883537
\end{aligned}
\end{equation}
apply respectively to $[0;2,2,2,3]$ ($n_{\min}=2$), $[0;3,3,4]$ ($n_{\min}=3$), $[0;2,4,5]$ ($n_{\min}=4$), and $[0;2,3,7]$ ($n_{\min}=6$).
Part~\ref{part:bolza} does not use bootstrap bounds as proof inputs (it works directly from the multiplicity-three theorem of~\cite{FBP24}, Gendulphe's Bers constant~\cite{Gen11}, and the collar theorem~\cite{DP07}).

\subsection{Hyperbolic Faber--Krahn and Bessel lower bound}\label{subsec:fk}
We begin with a simple lower bound on the first Dirichlet eigenvalue $\lambda_1^D(D)$ of a bounded Lipschitz domain $D \subset \HH^2$, expressed in terms of the first positive zero $j_{0,1}$ of the Bessel function $J_0$.

\begin{lemma}\label{lem:fk}
For every bounded Lipschitz domain $D \subset \HH^2$ of hyperbolic area $a = \Area(D)$,
\begin{equation}\label{eq:fk}
  \lambda_1^D(D) \ge \frac{\pi j_{0,1}^2}{a}.
\end{equation}
Moreover, $j_{0,1}^2 > 289/50 = 5.78$.
\end{lemma}

\begin{proof}
By the hyperbolic Faber--Krahn inequality \cite[\S 1, pp.~2--3]{AKN23}, $\lambda_1^D(D) \ge \lambda_1^D(B_R)$, where $B_R \subset \HH^2$ is a geodesic disk of hyperbolic radius $R$ and area $a = 2\pi(\cosh R - 1) = 4\pi \sinh^2(R/2)$.
The first Dirichlet eigenfunction of $B_R$ is unique up to scaling and hence radial.
In geodesic polar coordinates $(r,\theta)$ on $B_R$, the metric is $dr^2 + \sinh^2 r\, d\theta^2$ and the area element is $\sinh r\, dr\, d\theta$.
Introduce $s = 2\sinh(r/2)$ for $r \in [0, R]$, with $S := 2\sinh(R/2)$ satisfying $\pi S^2 = a$.
Then
\[
  \frac{ds}{dr} = \cosh(r/2), \qquad \left(\frac{ds}{dr}\right)^2 = 1 + \frac{s^2}{4}, \qquad s\,ds = \sinh r\, dr.
\]
Writing a radial $H^1_0(B_R)$ function $u(r) = v(s)$ with $v(S) = 0$, its Rayleigh quotient satisfies
\[
  \frac{\int_{B_R} |\nabla_{\HH^2} u|^2\, dA}{\int_{B_R} u^2\, dA}
  = \frac{\int_0^S |v'(s)|^2 (1 + s^2/4)\, s\, ds}{\int_0^S |v(s)|^2\, s\, ds}
  \ge \frac{\int_0^S |v'(s)|^2\, s\, ds}{\int_0^S |v(s)|^2\, s\, ds}
  \ge \frac{j_{0,1}^2}{S^2} = \frac{\pi j_{0,1}^2}{a},
\]
where the last inequality is the Euclidean radial Dirichlet eigenvalue bound on the disk of radius $S$. This proves \eqref{eq:fk}.

For the rational lower bound on $j_{0,1}^2$, set $t = x^2/4$ and $T = 289/200$ (so $x^2 = 4T = 289/50$).
In the power series $J_0(x) = \sum_{k=0}^\infty (-1)^k t^k/(k!)^2$, the ratio of successive magnitudes is $t/(k+1)^2 \le T/49 < 1$ for all $t \in [0, T]$ and $k \ge 6$.
Since the $k = 6$ term is positive, the alternating tail from $k = 6$ onward is nonnegative, so
\[
  J_0(x) \ge P(t) := \sum_{k=0}^5 \frac{(-1)^k}{(k!)^2}\, t^k \qquad (0 \le t \le T).
\]
Differentiating gives
\[
  P'(t) = -1 + \frac{t}{2} - \frac{t^2}{12} + \frac{t^3}{144} - \frac{t^4}{2880}
  \le -1 + \frac{T}{2} + \frac{T^3}{144} < 0
\]
on $[0, T]$, so $P$ is strictly decreasing on $[0, T]$.
Exact rational evaluation yields
\[
  P(T) = \frac{502163101517}{1536000000000000} > 0,
\]
whence $J_0(x) > 0$ on $[0, \sqrt{289/50}]$ and therefore $j_{0,1}^2 > 289/50$.
\end{proof}

\subsection{Certified computation and interval arithmetic}\label{subsec:certified}
Finite inequalities across Part~\ref{part:kmp} (Sections~\ref{sec:covers}, \ref{sec:triangles}, \ref{sec:kmp-mps}, and~\ref{sec:comparison}) and Part~\ref{part:bolza} (Sections~\ref{sec:reference}--\ref{sec:bolza-global}) are established by computer-assisted certificates built on four certified arithmetic layers:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{Exact unbounded integer and rational arithmetic}, used for the Bessel polynomial bound of Lemma~\ref{lem:fk}, $S_3$ coset gluing and cover separation, Riemann--Roch weights, $O_h$ representation and $\QQ(\sqrt{2})$ cone-angle Jacobian checks, and exact rational root and closed-partition verifications.
  \item \emph{$192$-bit exact dyadic integer interval arithmetic} (together with $52$-bit signed integer endpoints and exact $128$-bit integer intermediates for symmetric band $LDL^{\T}$ elimination in Section~\ref{sec:triangles}), used for the right-triangle enclosures, both high-precision reference quasimode residuals, the standalone Hessian check at $X_*$, the collar/Bers checks, Gauss--Legendre root isolation via Legendre sign changes, marked systole verification, and locating the Bolza reference leaf.
  \item \emph{Outward-rounded binary64 interval arithmetic}, in which rational and $192$-bit dyadic inputs are converted outward via exact rational comparison, every elementary operation is rounded strictly outward while trapping overflow, invalid operations, and division by zero, every square-root endpoint is rescaled when small and certified by outward squaring, and array sums use pairwise binary trees of outward additions.
  \item \emph{Bounded-error direct binary64 matrix contractions} (in Part~\ref{part:bolza}), verifying IEEE binary64 round-to-nearest mode, rejecting nonfinite outputs, and enclosing matrix products of inner dimension $d \le 2^{20}$ with explicit rounding and perturbation allowances of $(1 + 16d \cdot 2^{-53})$ and $2^{-900}$.
\end{enumerate}
Table~\ref{tab:certificates} summarizes every computer-assisted certificate used in the proof together with its arithmetic mode; implementation details, file inventories, negative controls, and replay commands appear in Appendix~\ref{app:reproducibility}.
No claim in this paper relies on unenclosed floating-point arithmetic.

\begin{table}[t]
\centering
\caption{Summary of computer-assisted certificates across both parts, what each decides, and the arithmetic used.}
\label{tab:certificates}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{6.9cm}>{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
Certificate & Statement decided & Arithmetic \\
\midrule
\multicolumn{3}{@{}l}{\emph{Shared preliminaries}} \\
Bessel lower bound (Lem.~\ref{lem:fk}) & $j_{0,1}^2 > 289/50 = 5.78$ via alternating $J_0$ polynomial $P(289/200) > 0$ and monotonicity & Exact rational arithmetic \\
\midrule
\multicolumn{3}{@{}l}{\emph{Part~\ref{part:kmp}: First Laplace eigenvalues of compact hyperbolic $2$-orbifolds}} \\
Cover arithmetic (Prop.~\ref{prop:covers}) & $S_3$ coset gluing, Riemann--Roch $n_{\min}$, and cover separation & Exact rational arithmetic \\
\addlinespace[2pt]
Triangle enclosures (Prop.~\ref{prop:triangles}) & $8$ strict bounds on $O(2,q,r)$ (Table~\ref{tab:triangles}) & $192$-bit dyadic; $52$-/$128$-bit integer $LDL^{\T}$ \\
\addlinespace[2pt]
$X_*$ quasimode (Prop.~\ref{prop:kmp-mps}) & $|\lambda_1(X_*) - 15.790239662990656| < 2.5 \times 10^{-9}$ & $192$-bit exact dyadic intervals \\
\addlinespace[2pt]
Quantitative local (Prop.~\ref{prop:local}) & $F''/2 < -66$, $C + (0.06)^2 D < -10$ on $[0.70,0.715]$ & Outward-rounded binary64 intervals \\
\addlinespace[2pt]
Global $21$-box cover (Prop.~\ref{prop:global}) & $\lambda_1 < 15.79023$ on $[1/2, 7/10]$ & Outward-rounded binary64 intervals \\
\addlinespace[2pt]
Standalone Hessian$^\dagger$ (Rem.~\ref{rem:standalone-hessian}) & Phase second variation $< -1$ at $X_*$ & $192$-bit exact dyadic intervals \\
\midrule
\multicolumn{3}{@{}l}{\emph{Part~\ref{part:bolza}: Maximality of the Bolza surface in genus two}} \\
Bolza quasimode (Prop.~\ref{prop:bolza-mps}) & Boundary trace $|U| < 2\cdot 10^{-23}$, $|U'| < 5\cdot 10^{-21}$, core positivity $u > 1/2$, and~\eqref{eq:bolza-bracket} & $192$-bit exact dyadic intervals \\
\addlinespace[2pt]
Bers and collar bounds (Prop.~\ref{prop:compact-chart}) & $B_2 < 4.5$ and strict $< 3.83$ bounds for separating, single-short, and paired-short collars & Exact rational and $192$-bit dyadic intervals \\
\addlinespace[2pt]
Star-shaped core (Prop.~\ref{prop:core}) & Collar width $\artanh(1/5)$ embedded and center-visibility margin positive over $[1.31, 4.80]^3$ ($14{,}186$ boxes) & $192$-bit dyadic and outward-rounded binary64 intervals \\
\addlinespace[2pt]
Phase-free cover (Prop.~\ref{prop:phase-free}) & Analytic strip ($d_1 \le 0.97$) and closed rational covers through $d_1 = 1.2875$ ($1{,}066 + 809$ trials) give $\lambda_1 < 3.838886$ & Exact rational partitions and outward-rounded binary64 intervals \\
\addlinespace[2pt]
Marked arcs and symmetry (Props.~\ref{prop:marked-oct}, \ref{prop:edge-sym}) & Twelve arcs are Bolza systoles; $O_h$ invariants, flip characters, and cone-angle Jacobian kernel and Gram matrix & Exact integer/rational arithmetic and $192$-bit dyadic intervals \\
\addlinespace[2pt]
Sixth-order table, cap, and stability (Prop.~\ref{prop:sixth-table}, Thm.~\ref{thm:stability}) & Degree-$6$ facial table ($84 \times 91$); $T/r^2 < -0.1374$ and stability shift $(T+3r^2/100)/r^2 < 0$, mass $< 12$ on $0 < r \le 0.07$ & Outward-rounded binary64 intervals with bounded-error direct contractions \\
\addlinespace[2pt]
Global closed partition and leaves (\S\ref{sec:bolza-global}) & Exact tiling of $17{,}920$ roots by $425{,}599$ leaves; all geometric, spectral (with checked curvature moments), and centered exclusions; unique layer-$5$ reference cap leaf & Exact rational cuts, $192$-bit dyadic intervals, outward-rounded binary64 intervals, and bounded-error direct contractions \\
\bottomrule
\addlinespace[4pt]
\multicolumn{3}{@{}p{15.4cm}@{}}{$^\dagger$Independent dyadic certificate for negative definiteness of the Hessian at $X_*$; not required for Theorem~\ref{thm:kmp} once Proposition~\ref{prop:local} holds.}
\end{tabular}
\end{table}

\part{The set of first Laplace eigenvalues of compact hyperbolic \texorpdfstring{$2$}{2}-orbifolds}\label{part:kmp}

\section{Spectral gaps on two orbifold covers}\label{sec:covers}

We now apply Lemma~\ref{lem:fk} to the degree-three cover $X_* \to O(2,3,9)$ and the degree-two cover $O(3,3,4) \to O(2,3,8)$.

\begin{proposition}\label{prop:covers}
Up to isometry, there is a unique compact orientable hyperbolic $2$-orbifold $X_*$ of signature $[0;2,2,2,3]$ admitting an order-three isometry that cyclically permutes the three order-two cone points. It is a degree-three normal orbifold cover of $O(2,3,9)$, and:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Every Laplace eigenvalue of $X_*$ on the orthogonal complement of the deck-invariant subspace is at least $3 j_{0,1}^2 > 17.34$.
  \item On the degree-two cover $O(3,3,4) \to O(2,3,8)$, every Laplace eigenvalue on the orthogonal complement of the deck-invariant subspace is at least $4 j_{0,1}^2 > 23.12$.
  \item Consequently,
  \[
    \lambda_1(X_*) = \lambda_1(O(2,3,9)) \qquad\text{and}\qquad \lambda_1(O(3,3,4)) = \lambda_1(O(2,3,8)),
  \]
  with every first positive eigenfunction on either cover being deck-invariant.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Construction and uniqueness of $X_*$.}
Let $T_0 = \triangle ABC \subset \HH^2$ be a hyperbolic triangle with angles $\pi/2, \pi/3, \pi/9$ at $A, B, C$ respectively; its area is $\pi(1 - 1/2 - 1/3 - 1/9) = \pi/18$.
Let $W = \langle x, y, z \mid x^2 = y^2 = z^2 = (xy)^2 = (xz)^3 = (yz)^9 = 1 \rangle$ be the reflection group generated by reflections $x, y, z$ in the sides $AB, AC, BC$, and let $W^+ \subset W$ be its index-two orientation-preserving subgroup, so $O(2,3,9) = W^+ \backslash \HH^2$.
Fix two distinct transpositions $s, t \in S_3$, so $st$ has order $3$.
Because $s^2 = t^2 = (s^2)^2 = (st)^3 = (st)^9 = 1$, the assignments $\phi(x) = \phi(y) = s$ and $\phi(z) = t$ define a surjective homomorphism $\phi \colon W \to S_3$.
Its composition with $\sgn \colon S_3 \to \{\pm 1\}$ is the orientation character of $W$, so $K := \ker \phi \subset W^+$.
Thus $X := K \backslash \HH^2$ is a compact orientable hyperbolic $2$-orbifold covering $O(2,3,9)$ with deck group $W^+/K \cong A_3 \cong C_3$ and full isometry quotient $W/K \cong S_3$.
The vertex rotations $xy, xz, yz \in W^+$ of orders $2, 3, 9$ map under $\phi$ to elements of orders $1, 3, 3$.
Therefore $A$ lifts to three cone points of order $2$, $B$ lifts to one smooth point, and $C$ lifts to one cone point of order $3$.
Since $\Area(X) = 3 \Area(O(2,3,9)) = 6 \Area(T_0) = \pi/3$, \eqref{eq:euler} gives $-1/6 = \chi(X) = 2 - 2g - (3/2 + 2/3) = -2g - 1/6$, so $g = 0$ and $X$ has signature $[0;2,2,2,3]$.

Conversely, suppose $Y$ has signature $[0;2,2,2,3]$ and carries an order-three isometry $\rho$ permuting the three order-two cone points cyclically.
Since $\rho$ has odd order, it preserves orientation; it must fix the unique order-three cone point.
By the Riemann--Hurwitz formula on the underlying $2$-sphere, $\rho$ has exactly two fixed points, so the second fixed point is smooth.
The quotient $Y/\langle\rho\rangle$ therefore has genus zero and three cone points of orders $2, 3, 9$, hence is isometric to $O(2,3,9) = W^+ \backslash \HH^2$.
The fundamental group $W^+ = \langle \alpha, \beta, \gamma \mid \alpha^2 = \beta^3 = \gamma^9 = \alpha\gamma\beta = 1 \rangle$ admits a unique kernel of a surjection onto $C_3$, because $\alpha$ must map to the identity and $\beta, \gamma$ must map to inverse generators of $C_3$.
Hence $Y$ is isometric to $X_* := K \backslash \HH^2$.

\smallskip
\emph{Proof of \textup{(1)}.}
Let $H = \langle s \rangle \subset S_3$ and $L = \phi^{-1}(H) \subset W$, so $K \trianglelefteq L$ has index $2$.
Consider the six-triangle domain $D \subset \HH^2$ built around $A_1 := z(A)$ as the union of the tiles
\[
  z T_0,\quad z x T_0,\quad z y T_0,\quad z x y T_0,\quad z^2 T_0 = T_0,\quad z x y z T_0.
\]
The first four tiles form the four right-angle quadrants around $A_1$ obtained by reflecting $z T_0$ across its orthogonal legs $z(AB)$ and $z(AC)$.
The last two tiles are attached across the hypotenuses $z(BC)$ of $z T_0$ and $z x y(BC)$ of $z x y T_0$.
We check that these six tiles have pairwise disjoint interiors, so $D$ is an embedded hyperbolic polygon of area $6(\pi/18) = \pi/3$.
Indeed, the union $z T_0 \cup T_0$ is a geodesic quadrilateral with vertices $A_1, B, A, C$ and interior angles $\pi/2$ at $A_1$, $2\pi/3$ at $B$, $\pi/2$ at $A$, and $2\pi/9$ at $C$.
Because the rays $BA$ and $CA$ enter the open first quadrant at $A_1$ (the angles $2\pi/3$ and $2\pi/9$ are strictly less than $\pi$) and two distinct geodesics in $\HH^2$ meet at most once, the vertex $A$ lies in that open quadrant; by geodesic convexity of the quadrant, $T_0$ lies inside it, and by symmetry $z x y z T_0$ lies in the opposite quadrant.

Next, examine the six boundary edges of $D$.
A tile $w T_0$ crossing its edge of type $g \in \{x,y,z\}$ meets $w g T_0$, whose reflection across that edge is $w g w^{-1}$.
For the six outer boundary edges of $D$, the corresponding reflections are:
\begin{itemize}
  \item $x$ and $y$ on $T_0$ ($\phi = s$);
  \item $(zxyz) x (zxyz)^{-1}$ and $(zxyz) y (zxyz)^{-1}$ on $zxyz T_0$ ($\phi = (tsst) s (tsst) = s$);
  \item $(zx) z (zx)^{-1}$ on $zx T_0$ and $(zy) z (zy)^{-1}$ on $zy T_0$ ($\phi = tstst = s$).
\end{itemize}
Every boundary edge of $D$ is therefore fixed by a reflection in $\phi^{-1}(s) = L \setminus K$.
Moreover, the right cosets $H \phi(w) \in H \backslash S_3 = \{H, Ht, Hts\}$ of the six tiles $w \in \{1, zxyz, z, zxy, zx, zy\}$ are $\{H, H, Ht, Ht, Hts, Hts\}$, so each of the three right cosets in $H \backslash S_3$ appears exactly twice in $D$ (and likewise twice in any six-tile fundamental domain of $K$ in $\HH^2$).

Now let $E_\lambda$ be a nonzero real eigenspace of $-\Delta_{X_*}$ orthogonal to the $A_3$-invariant functions.
Since $W/K \cong S_3$ acts on $X_*$ by isometries, it preserves $E_\lambda$.
If the involution $s \in S_3$ acted trivially on $E_\lambda$, then all of its conjugates in $S_3$ would act trivially as well; since the three transpositions generate $S_3$, $A_3$ would act trivially on $E_\lambda$, a contradiction.
Hence there exists a nonzero eigenfunction $u \in E_\lambda$ that is odd under $s$.
Let $\tilde u \in C^\infty(\HH^2)$ be its $K$-invariant lift.
Then $\tilde u \circ \gamma = \tilde u$ for all $\gamma \in K$ and $\tilde u \circ \gamma = -\tilde u$ for all $\gamma \in L \setminus K$.
In particular, $\tilde u$ vanishes identically on the fixed geodesic of every reflection in $L \setminus K$, hence $\tilde u|_D \in H^1_0(D)$.
Furthermore, $|\tilde u|^2$ and $|\nabla_{\HH^2} \tilde u|^2$ are $L$-invariant, so their integrals over a tile $w T_0$ depend only on the right coset $H \phi(w)$.
Since each of the three right cosets occurs twice in $D$ and twice in $X_*$,
\[
  \int_D \tilde u^2\, dA = \int_{X_*} u^2\, dA > 0, \qquad
  \int_D |\nabla_{\HH^2} \tilde u|^2\, dA = \int_{X_*} |\nabla_{\HH^2} u|^2\, dA = \lambda \int_{X_*} u^2\, dA.
\]
Applying Lemma~\ref{lem:fk} to $D$ (of area $\pi/3$) gives
\[
  \lambda \ge \lambda_1^D(D) \ge \frac{\pi j_{0,1}^2}{\pi/3} = 3 j_{0,1}^2 > 3 \cdot \frac{289}{50} = 17.34.
\]

\smallskip
\emph{Proof of \textup{(2)}.}
Realize $O(3,3,4)$ as the double of the hyperbolic triangle $T = T(3,3,4)$ of angles $\pi/3, \pi/3, \pi/4$ and area $\pi/12$.
Let $\sigma$ be the orientation-reversing involution exchanging the two halves of $O(3,3,4)$, and let $q$ act on each half by reflecting $T$ across its altitude joining the $\pi/4$ vertex $V_4$ to the midpoint $M$ of the opposite side $V_3 V_3'$.
Then $\sigma$ and $q$ commute, and $\tau := \sigma q$ is an orientation-preserving involution.
Since $\sigma$ swaps the interiors of the two copies of $T$ and fixes $\partial T$, the fixed points of $\tau$ are precisely the fixed points of $q$ on $\partial T$, namely $M$ (smooth in $O(3,3,4)$) and $V_4$ (cone order $4$), while $V_3$ and $V_3'$ are exchanged.
Thus the quotient $O(3,3,4)/\langle\tau\rangle$ has area $\pi/12$ and cone orders $2, 3, 8$; by \eqref{eq:euler} its genus is zero, so it is isometric to $O(2,3,8)$.

Let $u \neq 0$ be a $\tau$-odd eigenfunction of $-\Delta_{O(3,3,4)}$ with eigenvalue $\lambda$.
Since $\sigma$ commutes with $\tau$ and $-\Delta$, we may choose $u$ to be either $\sigma$-odd or $\sigma$-even.
If $u$ is $\sigma$-odd, then $u$ vanishes on $\partial T$, so $u|_T \in H^1_0(T)$ is nonzero with Rayleigh quotient $\lambda$, and Lemma~\ref{lem:fk} yields $\lambda \ge \pi j_{0,1}^2/(\pi/12) = 12 j_{0,1}^2 > 4 j_{0,1}^2$.
If $u$ is $\sigma$-even, then $u$ is $q$-odd.
Cut $T$ along the $q$-axis $M V_4$ into two congruent halves and let $T' = \triangle M V_3 V_4$ (angles $\pi/2, \pi/3, \pi/8$, area $\pi/24$).
Lift $u$ to a smooth eigenfunction $\tilde u$ on $\HH^2$ invariant under the $(3,3,4)$ triangle group, even across reflections in the sides of $T$, and odd across reflections in lifts of the $q$-axis $M V_4$.
Reflect $T'$ repeatedly across the two edges $V_3 M$ and $V_3 V_4$ incident at $V_3$ to obtain six copies of $T'$ around $V_3$.
At $M$ the angle is $\pi/2$, so adjacent pairs of copies of $M V_4$ merge into straight geodesic segments; at $V_4$ the angle doubles to $\pi/4$.
Thus the six copies form an embedded equilateral hyperbolic triangle $P_6 \subset \HH^2$ with angles $\pi/4, \pi/4, \pi/4$ and area $\pi/4$, whose three sides are lifts of the $q$-axis.
Hence $\tilde u|_{P_6} \in H^1_0(P_6)$, and by $\sigma$-evenness and $q$-oddness its Rayleigh quotient on $P_6$ equals that of $u$ on $T'$ and hence $\lambda$.
Lemma~\ref{lem:fk} gives
\[
  \lambda \ge \lambda_1^D(P_6) \ge \frac{\pi j_{0,1}^2}{\pi/4} = 4 j_{0,1}^2 > 4 \cdot \frac{289}{50} = 23.12.
\]

\smallskip
\emph{Proof of \textup{(3)}.}
By \eqref{eq:rr}, $[0;2,2,2,3]$ has $\ell_1 = 0$ and $\ell_2 = -3 + 4 = 1$, so $n_{\min} = 2$, while $[0;3,3,4]$ has $\ell_1 = \ell_2 = 0$ and $\ell_3 = -5 + 6 = 1$, so $n_{\min} = 3$.
The single-correlator upper bounds \eqref{eq:kmp-table2} from \cite[\S 4.4, Table~2]{KMP24} therefore give
\[
  \lambda_1(X_*) < 15.79144 < 17.34 \qquad\text{and}\qquad \lambda_1(O(3,3,4)) < 23.07917 < 23.12.
\]
By \textup{(1)} and \textup{(2)}, no eigenfunction at $\lambda_1$ on either cover can have a nonzero component orthogonal to the deck-invariant subspace.
Since pullback identifies the spectrum of an orbifold quotient with the deck-invariant spectrum of its cover, \textup{(3)} follows.
\end{proof}

\section{Certified eigenvalue enclosures for right hyperbolic triangles}\label{sec:triangles}

For integers $q, r \ge 3$ with $1/q + 1/r < 1/2$, let $T = T(2, q, r)$ be the hyperbolic right triangle with angles $\pi/2, \pi/q, \pi/r$.
Represent $T$ in the Beltrami--Klein disk $\{x \in \RR^2 : |x| < 1\}$ with the right-angle vertex at the origin $O = (0,0)$, the $\pi/q$ vertex at $(a,0)$, and the $\pi/r$ vertex at $(0,b)$, where $a, b \in (0,1)$.
Since radial hyperbolic distance from the origin in the Klein disk is $\artanh(|x|)$, standard right-triangle hyperbolic trigonometry ($\cosh(\artanh a) = \cos(\pi/r)/\sin(\pi/q)$ and symmetrically for $b$) yields
\begin{equation}\label{eq:klein-legs}
  a = \sqrt{1 - \frac{1 - \cos^2(\pi/q)}{\cos^2(\pi/r)}}, \qquad
  b = \sqrt{1 - \frac{1 - \cos^2(\pi/r)}{\cos^2(\pi/q)}}.
\end{equation}
Writing $s(x) := 1 - |x|^2$, the hyperbolic metric is $ds^2 = s^{-1}|dx|^2 + s^{-2}(x \cdot dx)^2 = dx^{\T} G(x)\, dx$, with $\det G = s^{-3}$ and $G^{-1} = s(I - x x^{\T})$.
Consequently, the Neumann quadratic forms on $H^1(T)$ are
\[
  a(u) = \int_T \nabla u^{\T} A(x)\, \nabla u\, dx, \qquad b(u) = \int_T u^2 \rho(x)\, dx =: \|u\|_\rho^2,
\]
with stiffness matrix $A$, inverse stiffness $B = A^{-1}$, and area density $\rho$ given by
\begin{equation}\label{eq:klein-forms}
  A(x) = s^{-1/2}(I - x x^{\T}), \qquad
  B(x) = A(x)^{-1} = s^{1/2} I + s^{-1/2} x x^{\T}, \qquad
  \rho(x) = s^{-3/2}.
\end{equation}
Since $|x|^2$ is convex on $T$, $s_0 := \min_{x \in T} s(x) = 1 - \max(a^2, b^2) > 0$.

\subsection{Nonconforming lower bounds and conforming upper bounds}
Let $\mathcal{T}$ be a conforming straight triangulation of $T$ into triangles $K$ of Euclidean diameter at most $h$, and let $V_h^{\mathrm{CR}}$ be the Crouzeix--Raviart space of piecewise affine functions continuous at edge midpoints (equivalently, having matching edge averages across interior edges).
For $u \in H^1(T)$, let $I_h u \in V_h^{\mathrm{CR}}$ be the cellwise interpolant determined by $\int_e (I_h u - u)\, ds = 0$ on every edge $e$ of $\mathcal{T}$.

\begin{lemma}\label{lem:cr-lower}
For each cell $K \in \mathcal{T}$, let $\bar B_K := |K|^{-1} \int_K B(x)\, dx$ and $A_{h,K} := \bar B_K^{-1}$, and define the discrete stiffness form $a_h(v) := \sum_{K \in \mathcal{T}} |K| (\nabla v|_K)^{\T} A_{h,K} (\nabla v|_K)$ on $V_h^{\mathrm{CR}}$.
Set
\[
  L := \frac{\sqrt{1 - s_0}}{s_0^{3/2}}, \qquad
  C_0 := \frac{0.1893\, h}{s_0}, \qquad
  C_1 := \frac{C_0 L h}{\sqrt{12}}.
\]
Suppose symmetric matrices $K_-, M_+$ on $V_h^{\mathrm{CR}}$ satisfy $K_- \le a_h$ and $M_+ \ge b$ as quadratic forms, and suppose that for some $\mu > 0$ the pencil $K_- - \mu M_+$ is nonsingular with exactly $k$ negative eigenvalues.
Then the Neumann eigenvalue $\lambda_k^N(T)$ (counting $\lambda_0^N(T) = 0$ as index $0$) satisfies
\begin{equation}\label{eq:cr-bound}
  \lambda_k^N(T) \ge \frac{1}{(\mu^{-1/2} + C_1)^2 + C_0^2}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $u \in H^1(T)$. On each cell $K \in \mathcal{T}$, let $p := \nabla(I_h u)|_K \in \RR^2$.
By the divergence theorem and the edge-mean condition on $I_h u$,
\[
  \int_K (\nabla u - p)\, dx = \int_{\partial K} (u - I_h u)\, n\, ds = 0,
\]
so $p$ is the cell mean of $\nabla u$.
Put $q := A_{h,K} p$ and $e(x) := \nabla u(x) - B(x) q$.
Then $\int_K e\, dx = |K| p - |K| \bar B_K A_{h,K} p = 0$, and because $A B = I$,
\begin{align*}
  \int_K \nabla u^{\T} A \nabla u\, dx
  &= \int_K (B q + e)^{\T} A (B q + e)\, dx \\
  &= |K| q^{\T} \bar B_K q + 2 q^{\T} \int_K e\, dx + \int_K e^{\T} A e\, dx
   = |K| p^{\T} A_{h,K} p + \int_K e^{\T} A e\, dx.
\end{align*}
Summing over $K \in \mathcal{T}$ yields the orthogonal energy decomposition
\begin{equation}\label{eq:energy-split}
  a(u) = a_h(I_h u) + a_{\mathrm{rem}}(u), \qquad a_{\mathrm{rem}}(u) := \sum_{K \in \mathcal{T}} \int_K e^{\T} A e\, dx.
\end{equation}

We next bound $\|u - I_h u\|_\rho$.
At every $x \in T$, the eigenvalues of $A(x)$ are $s^{1/2}$ and $s^{-1/2}$, so all eigenvalues of $A(x)$, $B(x)$, $\bar B_K$, and $A_{h,K}$ lie in $[\sqrt{s_0}, 1/\sqrt{s_0}]$.
In particular, $|e|^2 \le s_0^{-1/2} e^{\T} A e$ and $|q|^2 \le s_0^{-1/2} q^{\T} \bar B_K q = s_0^{-1/2} p^{\T} A_{h,K} p$.
To verify that $L$ is a Euclidean spectral-norm Lipschitz constant for $B$ on $T$, rotate coordinates so $x = (r, 0)$ with $r = |x| \ge 0$, and differentiate $B$ along a unit vector $v = (v_1, v_2)$:
\[
  DB(x)[v] = \frac{r}{\sqrt{s}} \begin{pmatrix} v_1/s & v_2 \\ v_2 & -v_1 \end{pmatrix}.
\]
The $2 \times 2$ symmetric matrix has trace $(s^{-1} - 1) v_1$ and diagonal difference $(s^{-1} + 1) v_1$, so its spectral norm is
\[
  \frac{(s^{-1} - 1)|v_1|}{2} + \sqrt{\frac{(s^{-1} + 1)^2 v_1^2}{4} + 1 - v_1^2}.
\]
Since $s \le 1$, the coefficient of $v_1^2$ under the square root is $(s^{-1}-1)(s^{-1}+3)/4 \ge 0$, so both terms are nondecreasing in $|v_1| \in [0,1]$ and attain their maximum $s^{-1}$ at $|v_1| = 1$.
Thus $\|DB(x)[v]\|_2 \le r s^{-3/2} \le \sqrt{1 - s_0}\, s_0^{-3/2} = L$.

On a cell $K$ with centroid $\bar x$ and vertices $v_1, v_2, v_3$, the $L^2$-mean minimizes squared deviation, so
\[
  \int_K |(B(x) - \bar B_K) q|^2\, dx
  \le \int_K |B(x) q - B(\bar x) q|^2\, dx
  \le L^2 |q|^2 \int_K |x - \bar x|^2\, dx.
\]
Using exact barycentric quadratic moments, $|K|^{-1} \int_K |x - \bar x|^2\, dx = \frac{1}{36} \sum_{1 \le i < j \le 3} |v_i - v_j|^2 \le h^2/12$.
Since $\nabla(u - I_h u) = e + (B - \bar B_K) q$, the elementwise Crouzeix--Raviart interpolation inequality $\|u - I_h u\|_{L^2(K)} \le 0.1893 \diam(K) \|\nabla(u - I_h u)\|_{L^2(K)}$ \cite[\S 3.2, Lemma~3.2, eq.~(3.12), p.~8]{YXL18} (see also \cite[\S 4, eq.~(18), p.~7]{Liu19}), multiplied by $\sqrt{\rho} \le s_0^{-3/4}$, gives
\[
  \|u - I_h u\|_{\rho, K}
  \le 0.1893\, h\, s_0^{-3/4} \left( s_0^{-1/4} \sqrt{\int_K e^{\T} A e} + \frac{L h}{\sqrt{12}}\, s_0^{-1/4} \sqrt{|K| p^{\T} A_{h,K} p} \right).
\]
Applying Minkowski's inequality in $\ell^2(\mathcal{T})$ yields
\begin{equation}\label{eq:cr-interp-weighted}
  \|u - I_h u\|_\rho \le C_0 \sqrt{a_{\mathrm{rem}}(u)} + C_1 \sqrt{a_h(I_h u)}.
\end{equation}

Finally, since $K_- - \mu M_+$ has $k$ negative eigenvalues and no zero eigenvalue, there is a codimension-$k$ subspace $W \subset V_h^{\mathrm{CR}}$ on which $a_h \ge K_- \ge \mu M_+ \ge \mu b$.
Set $U := \Span\{u_0, \dots, u_k\}$ for the first $k+1$ continuum Neumann eigenfunctions of $T$.
By dimension count, there exists a nonzero $u \in U$ with $I_h u \in W$, hence $\|I_h u\|_\rho \le \mu^{-1/2} \sqrt{a_h(I_h u)}$.
Combining this with \eqref{eq:cr-interp-weighted}, the triangle inequality, Cauchy--Schwarz, and \eqref{eq:energy-split} gives
\[
  \|u\|_\rho
  \le (\mu^{-1/2} + C_1) \sqrt{a_h(I_h u)} + C_0 \sqrt{a_{\mathrm{rem}}(u)}
  \le \sqrt{(\mu^{-1/2} + C_1)^2 + C_0^2}\, \sqrt{a(u)}.
\]
Since $u \in U \setminus \{0\}$, we have $a(u) \le \lambda_k^N(T) \|u\|_\rho^2$, establishing \eqref{eq:cr-bound}.
\end{proof}

To construct certified element matrices $K_- \le a_h$, $M_+ \ge b$ for Lemma~\ref{lem:cr-lower}, as well as upper stiffness and lower mass forms $K_+ \ge a$, $M_- \le b$ for conforming piecewise-affine upper bounds, we bound the second derivatives of $A, B, \rho$ on each cell $K$.

\begin{lemma}\label{lem:elem-bounds}
On a cell $K \in \mathcal{T}$ with centroid $c$, set $S := \min_{x \in K} s(x)$, $R^2 := 1 - S = \max_{x \in K} |x|^2$, $J := |K|^{-1} \int_K |x - c|^2\, dx$, and $D^2 := \max_{x \in K} |x - c|^2$.
Then for every $x \in K$ and every Euclidean unit vector $v$,
\begin{align*}
  \|D_v^2 B(x)\|_2 &\le S^{-3/2} + 2 S^{-1/2} + 5 R^2 S^{-3/2} + 3 R^4 S^{-5/2} =: M_B, \\
  \|D_v^2 A(x)\|_2 &\le S^{-3/2} + 3 R^2 S^{-5/2} + 2 S^{-1/2} + 5 R^2 S^{-3/2} + 3 R^4 S^{-5/2} =: M_A, \\
  |D_v^2 \rho(x)| &\le 3 S^{-5/2} + 15 R^2 S^{-7/2} =: M_\rho.
\end{align*}
Consequently, in the quadratic-form order on $\RR^2$,
\begin{equation}\label{eq:elem-loewner}
  \bigl(B(c) + (M_B J / 2) I\bigr)^{-1} \le \bar B_K^{-1}, \qquad
  \bar A_K := |K|^{-1} \int_K A(x)\, dx \le A(c) + (M_A J / 2) I,
\end{equation}
and the affine functions $\rho_\pm(x) := \rho(c) + D\rho(c)[x - c] \pm M_\rho D^2/2$ satisfy $\rho_-(x) \le \rho(x) \le \rho_+(x)$ for all $x \in K$.
\end{lemma}

\begin{proof}
For any $\alpha \in \RR$, differentiating $s^\alpha = (1 - |x|^2)^\alpha$ along a unit vector $v$ gives $D_v(s^\alpha) = -2\alpha (x \cdot v) s^{\alpha - 1}$ and $D_v^2(s^\alpha) = -2\alpha s^{\alpha - 1} + 4\alpha(\alpha - 1)(x \cdot v)^2 s^{\alpha - 2}$.
Setting $\alpha = -3/2$ gives $|D_v^2 \rho| \le 3 S^{-5/2} + 15 R^2 S^{-7/2} = M_\rho$.
For $s^{1/2} I$, $|D_v^2(s^{1/2})| = (s + (x \cdot v)^2) s^{-3/2} \le (s + |x|^2) s^{-3/2} = s^{-3/2} \le S^{-3/2}$.
For $s^{-1/2} I$, $|D_v^2(s^{-1/2})| \le S^{-3/2} + 3 R^2 S^{-5/2}$.
For the product $s^{-1/2} x x^{\T}$, the Leibniz rule together with $\|x x^{\T}\|_2 = |x|^2 \le R^2$, $\|x v^{\T} + v x^{\T}\|_2 \le 2 R$, $\|2 v v^{\T}\|_2 = 2$, and $|x \cdot v| \le R$ yields
\begin{align*}
  \|D_v^2(s^{-1/2} x x^{\T})\|_2
  &\le (S^{-3/2} + 3 R^2 S^{-5/2}) R^2 + 2 (R S^{-3/2})(2 R) + 2 S^{-1/2} \\
  &= 2 S^{-1/2} + 5 R^2 S^{-3/2} + 3 R^4 S^{-5/2}.
\end{align*}
Summing with the bounds for $s^{1/2} I$ and $s^{-1/2} I$ proves the bounds for $M_B$ and $M_A$.

By Taylor's theorem around the centroid $c$, $\bar B_K \le B(c) + (M_B J / 2) I$ and $\bar A_K \le A(c) + (M_A J / 2) I$ (the linear terms integrate to zero on $K$).
Since matrix inversion reverses the Loewner order on positive definite symmetric matrices, \eqref{eq:elem-loewner} follows, as does $\rho_- \le \rho \le \rho_+$ from $|x - c|^2 \le D^2$.
\end{proof}

On a uniform $N \times N$ right-triangular mesh of $T$ (with leg steps $a_x = a/N$, $b_y = b/N$, where every cell is a right triangle or its central reflection), all integrals of products of affine basis functions ($1 - 2\lambda_i$ for Crouzeix--Raviart and $\lambda_i$ for conforming $P_1$) against $\rho_\pm$ are computed exactly from the barycentric cubic moments $\int_K \lambda_0^{n_0}\lambda_1^{n_1}\lambda_2^{n_2}\, dx = |K| n_0! n_1! n_2!/60$ ($n_0+n_1+n_2=3$).
For a conforming piecewise-affine trial $u$, the Neumann Rayleigh quotient after subtracting the true weighted mean has denominator $\inf_{c \in \RR} b(u - c)$.
Because $(u - c)^2 \ge 0$ pointwise and $\rho_- \le \rho$, we have $b(u - c) \ge b_-(u - c) = b_-(u, u) - 2c\, b_-(u, 1) + c^2 b_-(1, 1)$ for every $c \in \RR$; once $b_-(1,1) > 0$ is verified, completing the square gives the certified lower bound $b_-(u,u) - b_-(u,1)^2/b_-(1,1)$ on the variance, without requiring pointwise positivity of $\rho_-$.

\subsection{Transfer to doubled triangles and certified enclosures}
On the doubled triangle orbifold $O(2, q, r)$, reflection across $\partial T(2, q, r)$ splits $L^2(O(2, q, r))$ into even (Neumann on $T$) and odd (Dirichlet on $T$) subspaces, so $\Spec(O(2, q, r)) = \Spec_N(T) \cup \Spec_D(T)$ as multisets.
In particular, any conforming upper bound on $\lambda_1^N(T)$ is an upper bound on $\lambda_1(O(2, q, r))$, while a lower bound $\lambda_k(O(2, q, r)) > \Lambda$ follows from $\lambda_k^N(T) > \Lambda$ together with $\lambda_1^D(T) > \Lambda$ (via Lemma~\ref{lem:fk}, $\lambda_1^D(T) > 5.78\pi/\Area(T)$).

\begin{proposition}\label{prop:triangles}
The Laplace eigenvalues of the doubled right-triangle orbifolds satisfy the eight strict inequalities listed in Table~\ref{tab:triangles}.
In particular:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\lambda_1(O(2,3,10)) < 15.7$, $\lambda_1(O(2,4,6)) < 15.7$, and $\lambda_1(O(2,5,5)) < 15.7$;
  \item $15.7 < \lambda_1(O(2,3,9)) < 15.79144 < 20 < \lambda_1(O(2,3,8)) = \lambda_1(O(3,3,4)) < 23.07917 < 26 < \lambda_1(O(2,4,5)) < 30.35432 < 40 < \lambda_1(O(2,3,7)) < 44.8883537$;
  \item $\lambda_1(O(2,3,9))$ is simple with $\lambda_2(O(2,3,9)) > 39$, and $\lambda_1(X_*)$ is simple with $\lambda_2(X_*) > 17.34$.
\end{enumerate}
\end{proposition}

\begin{table}[t]
\centering
\caption{Certified eigenvalue enclosures on doubled right hyperbolic triangles $O(2,q,r)$.}
\label{tab:triangles}
\small
\begin{tabular}{@{}ccccccc@{}}
\toprule
$(2,q,r)$ & Index $k$ & Mesh $N$ & Method & Threshold $\mu$ & Dirichlet bound & Certified bound \\
\midrule
$(2,3,9)$  & $1$ & $40$ & CR inertia & $15.76$ & $> 104.04$ & $\lambda_1 > 15.7$ \\
$(2,3,9)$  & $2$ & $40$ & CR inertia & $40$    & $> 104.04$ & $\lambda_2 > 39$ \\
$(2,3,7)$  & $1$ & $12$ & CR inertia & $42$    & $> 242.76$ & $\lambda_1 > 40$ \\
$(2,3,8)$  & $1$ & $12$ & CR inertia & $21$    & $> 138.72$ & $\lambda_1 > 20$ \\
$(2,4,5)$  & $1$ & $12$ & CR inertia & $27$    & $> 115.60$ & $\lambda_1 > 26$ \\
$(2,3,10)$ & $1$ & $12$ & $P_1$ trial & ---    & ---        & $\lambda_1 < 15.7$ \\
$(2,4,6)$  & $1$ & $12$ & $P_1$ trial & ---    & ---        & $\lambda_1 < 15.7$ \\
$(2,5,5)$  & $1$ & $12$ & $P_1$ trial & ---    & ---        & $\lambda_1 < 15.7$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Each inequality in Table~\ref{tab:triangles} is certified by applying Lemmas~\ref{lem:cr-lower} and \ref{lem:elem-bounds} in exact $192$-bit dyadic integer interval arithmetic (see Appendix~\ref{app:reproducibility}).
The computation encloses $\pi$ via Machin's formula with $56$ alternating terms of $\arctan(1/5)$ and $\arctan(1/239)$, computes cosines by alternating $34$-term Taylor series, assembles the certified matrices $K_-, M_+$ (for lower bounds) and $K_+, M_-$ (for upper bounds) from \eqref{eq:klein-legs} and Lemma~\ref{lem:elem-bounds}, and verifies $\lambda_1^D(T) > 5.78\pi/\Area(T)$ against each target.
For each lower bound, the interval pencil $K_- - \mu M_+$ is rounded outward to $52$-bit dyadic integer endpoints and factored by symmetric band $LDL^{\T}$ elimination in exact $128$-bit signed integer arithmetic with overflow checks; every pivot interval strictly avoids zero, so by Sylvester's law of inertia every real symmetric matrix in the enclosure is nonsingular with the exact reported negative-pivot count $k$.
For each upper bound, an explicit archived integer nodal vector on the $N = 12$ mesh satisfies $b_-(1,1) > 0$, positive variance, and Rayleigh upper bound strictly below $15.7$.

Assertion \textup{(1)} is immediate from Table~\ref{tab:triangles}.
Assertion \textup{(2)} combines Table~\ref{tab:triangles} with Proposition~\ref{prop:covers}\textup{(3)} and the rational upper bounds \eqref{eq:kmp-table2} from \cite[\S 4.4, Table~2]{KMP24}.
For \textup{(3)}, $\lambda_1(O(2,3,9)) < 15.79144 < 39 < \lambda_2(O(2,3,9))$ proves simplicity of $\lambda_1(O(2,3,9))$; since the non-deck-invariant spectrum of $X_*$ lies above $17.34$ by Proposition~\ref{prop:covers}\textup{(1)}, $\lambda_1(X_*)$ is simple and $\lambda_2(X_*) > 17.34$.
\end{proof}

\section{High-precision reference eigenpair enclosure for \texorpdfstring{$X_*$}{X*}}\label{sec:kmp-mps}

To compare $\lambda_* = \lambda_1(X_*) = \lambda_1(O(2,3,9))$ against trial Rayleigh quotients on $[0;2,2,2,3]$, we enclose $\lambda_*$ to accuracy $2.5 \times 10^{-9}$ using a certified Neumann quasimode on $T = T(2,3,9)$.

\begin{proposition}\label{prop:kmp-mps}
Let $\mu := 15.790239662990656$. Then
\[
  |\lambda_* - \mu| < \frac{1}{400000000} = 2.5 \times 10^{-9}.
\]
Furthermore, there exists an explicit smooth function $u$ on $T(2,3,9)$ whose $H^1(T)$ distance (with $\|v\|_{H^1(T)}^2 = a(v) + b(v)$) to its $L^2$-orthogonal projection onto the first Neumann eigenspace is strictly less than $4 \times 10^{-11}$.
\end{proposition}

\begin{proof}
Place $T = T(2,3,9)$ in the Poincar\'e disk $\DD = \{z = \rho e^{i\theta} : \rho < 1\}$ with the $\pi/9$ vertex at the origin $0$, its leg to the $\pi/2$ vertex along the positive real axis $[0, \rho_0]$, and its leg to the $\pi/3$ vertex along the ray $\theta = \pi/9$.
Let $a, b$ be the Klein leg lengths of $T(2,3,9)$ from \eqref{eq:klein-legs} (so $b = \tanh(\operatorname{dist}_{\HH^2}(0, \rho_0)) = 2\rho_0/(1 + \rho_0^2)$).
The edge $E$ opposite the origin meets the real axis orthogonally at $\rho_0$, so it is an arc of the Euclidean circle orthogonal to $\partial\DD$ with real center $c > 1$ and radius $R = \sqrt{c^2 - 1}$ satisfying $c - \sqrt{c^2 - 1} = \rho_0$; squaring gives $c = (1 + \rho_0^2)/(2\rho_0) = 1/b$.
Setting $t := |z|^2 = \rho^2$, the circle equation $|z - c|^2 = c^2 - 1$ reads
\begin{equation}\label{eq:circle-eq}
  2 c \operatorname{Re} z = 1 + t,
\end{equation}
and along $E$ we have $\rho(\theta) = c\cos\theta - \sqrt{c^2\cos^2\theta - 1}$ for $\theta \in [0, \pi/9]$, which is strictly increasing in $\theta$.
Exact $192$-bit dyadic interval evaluation gives $3/16 < \rho(0)^2 < \rho(\pi/9)^2 < 23/100$, so $t \in (3/16, 23/100)$ on $E$.

In $\DD$, $-\Delta_{\HH^2} = -\frac{1}{4}(1 - t)^2 \Delta_{\mathrm{Euc}}$.
For an integer $m \ge 0$ and a harmonic polynomial $h_m(z) = \operatorname{Re}((z/R_0)^m)$ ($R_0 = 0.48$), Euler's identity gives $\Delta_{\mathrm{Euc}}(h_m(z) f_m(t)) = 4 h_m(z)(t f_m''(t) + (m+1) f_m'(t))$.
Thus $-\Delta_{\HH^2}(h_m f_m) = \mu h_m f_m$ is equivalent to $t f_m'' + (m+1) f_m' = -\mu (1 - t)^{-2} f_m$.
Expanding $f_m(t) = \sum_{k=0}^\infty f_{m,k} t^k$ with $f_{m,0} = 1$ and $(1 - t)^{-2} = \sum_{\ell=0}^\infty (\ell + 1) t^\ell$ yields the recurrence
\begin{equation}\label{eq:radial-rec}
  f_{m,k+1} = -\frac{\mu}{(k+1)(k+m+1)} \sum_{j=0}^k (k - j + 1) f_{m,j} \qquad (k \ge 0).
\end{equation}
Set $q := 5/4$ and $C_m := \max_{0 \le k \le 19} |f_{m,k}| q^{-k}$.
Since $\mu < 16$ and $\sum_{\ell=1}^\infty \ell q^{-(\ell-1)} = (1 - 4/5)^{-2} = 25$, induction from $k+1 \ge 20$ gives
\[
  |f_{m,k+1}| \le \frac{\mu}{(k+1)^2} C_m q^k \sum_{\ell=1}^\infty \ell q^{-(\ell-1)} < \frac{16 \cdot 25}{400}\, C_m q^k < C_m q^{k+1},
\]
so $|f_{m,k}| \le C_m q^k$ for all $k \ge 0$.
Consequently, for $0 \le t < q^{-1}$, the $N$-term truncation errors of $f_m$ and $f_m'$ are bounded by
\begin{equation}\label{eq:radial-tail}
  \sum_{k=N}^\infty |f_{m,k}| t^k \le C_m \frac{(qt)^N}{1 - qt}, \qquad
  \sum_{k=N}^\infty k |f_{m,k}| t^{k-1} \le C_m \frac{q N (qt)^{N-1}}{(1 - qt)^2}.
\end{equation}

Define the quasimode
\[
  u(z) := \sum_{i=0}^8 \alpha_i \operatorname{Re}\!\left((z/R_0)^{9i}\right) f_{9i}(|z|^2)
\]
using nine explicit archived rational coefficients $\alpha_i$ ($\alpha_0 = 1$; see Appendix~\ref{app:reproducibility}).
Then $u$ is real-analytic on $\DD$, satisfies $-\Delta_{\HH^2} u = \mu u$ identically on $T$, and has zero normal derivative on both radial sides $\theta = 0$ and $\theta = \pi/9$ because every frequency $m = 9i$ is a multiple of $9$.

Along the hypotenuse $E$, $T$ lies outside the circle $|z - c| = R$, so the outward Euclidean unit normal is $\nu_{\mathrm{Euc}} = (c - z)/R$.
Using \eqref{eq:circle-eq}, the directional derivatives along $R \nu_{\mathrm{Euc}} = c - z$ satisfy $(c - z) \cdot \nabla t = 2c\operatorname{Re} z - 2t = 1 - t$ and
\[
  (c - z) \cdot \nabla \operatorname{Re}\!\left((z/R_0)^m\right)
  = \operatorname{Re}\!\left((c - z) \frac{m}{R_0} (z/R_0)^{m-1}\right)
  = m \bigl( (c/R_0) S_{m-1}(t) - S_m(t) \bigr),
\]
where $S_m(t) := \operatorname{Re}((z/R_0)^m)|_E$.
Since $\zeta = z/R_0$ on $E$ has $\zeta + \bar\zeta = (1 + t)/(c R_0)$ and $\zeta \bar\zeta = t/R_0^2$, the restrictions $S_m(t)$ are univariate polynomials given by $S_0 = 1$, $S_1 = (1 + t)/(2 c R_0)$, and $S_m = \frac{1+t}{c R_0} S_{m-1} - \frac{t}{R_0^2} S_{m-2}$.
Hence $R\, \partial_{\nu_{\mathrm{Euc}}} u|_E = F(t)$, where
\[
  F(t) = \sum_{i=0}^8 \alpha_i \Bigl( 9i\bigl((c/R_0) S_{9i-1}(t) - S_{9i}(t)\bigr) f_{9i}(t) + (1 - t) S_{9i}(t) f'_{9i}(t) \Bigr).
\]
In exact $192$-bit dyadic interval arithmetic, expanding the $N = 40$ polynomial truncation of $F(t)$ in the affine coordinate mapping $[3/16, 23/100]$ to $[-1, 1]$, summing the absolute coefficient bounds, and adding the analytic tails \eqref{eq:radial-tail} (using $|S_m(t)| \le (\sqrt{t}/R_0)^m$) certifies $\sup_E |F| < 5 \times 10^{-12}$.
The same majorant verifies $|u(z) - 1| < 1/2$ on the sector $\{\rho \le 1/8, 0 \le \theta \le \pi/9\} \subset T$, which has hyperbolic area $\frac{\pi}{9} \cdot \frac{2/64}{1 - 1/64} > \frac{\pi}{9 \cdot 32}$; since $\pi/9 > 1/3$, this gives $\|u\|_{L^2(T)}^2 > \frac{1}{4} \cdot \frac{1}{96} > \frac{1}{625}$, hence $\|u\|_{L^2(T)} > 1/25$.

Because $\partial_{\nu_{\HH^2}} u = \frac{1 - t}{2} \partial_{\nu_{\mathrm{Euc}}} u = \frac{1 - t}{2 R} F(t)$ and exact dyadic interval evaluation verifies $R^2 = c^2 - 1 > 1/4$, we obtain $\sup_E |\partial_{\nu_{\HH^2}} u| \le \sup_E |F|$.
To bound the weak residual, we prove the trace inequality
\begin{equation}\label{eq:trace-bound}
  \|v\|_{L^1(E, ds_{\HH^2})} < 4 \|v\|_{H^1(T)} \qquad (v \in H^1(T)).
\end{equation}
Switch to the Klein chart of Section~\ref{sec:triangles} with right angle at $O = (0,0)$, $\pi/3$ vertex at $B = (a,0)$, and $\pi/9$ vertex at $C = (0, b)$, so $E$ is the horizontal segment $OB = [0, a] \times \{0\}$.
Exact dyadic interval evaluation verifies $a^2 + b^2 < 1$, $a < 0.4$, $b > 0.7$, $b > a$, and $1 - b^2 > 4/9$.
Applying the Euclidean divergence theorem to $(x - C) v^2$ on $T$ kills the two edges incident to $C$ and gives $(x - C) \cdot n_{\mathrm{Euc}} = b$ on $E$, while $\operatorname{div}((x - C) v^2) = 2 v^2 + 2 v (x - C) \cdot \nabla v \le 3 v^2 + |\nabla v|^2$ because $\diam_{\mathrm{Euc}}(T) = \sqrt{a^2 + b^2} < 1$.
Since $\rho = s^{-3/2} \ge 1$ and the smallest eigenvalue of $A$ is $s^{1/2} \ge \sqrt{1 - b^2} > 2/3$, we have
\[
  b \int_E v^2\, dx_1 \le 3 b(v) + \frac{3}{2} a(v) \le 3 \|v\|_{H^1(T)}^2.
\]
Along $E$, $ds_{\HH^2} = (1 - x_1^2)^{-1} dx_1 < (1 - b^2)^{-1} dx_1 < \frac{9}{4} dx_1$, so the hyperbolic length of $E$ is less than $\frac{9}{4} a < 1$.
Cauchy--Schwarz yields
\[
  \|v\|_{L^1(E, ds_{\HH^2})}^2 \le L_{\HH^2}(E) \int_E v^2\, ds_{\HH^2} < \frac{9}{4} \cdot \frac{3}{b}\, \|v\|_{H^1(T)}^2 < \frac{27}{2.8}\, \|v\|_{H^1(T)}^2 < 16 \|v\|_{H^1(T)}^2,
\]
proving \eqref{eq:trace-bound}.

By Green's formula and \eqref{eq:trace-bound}, every $v \in H^1(T)$ satisfies
\[
  |a(u, v) - \mu b(u, v)| = \left|\int_E (\partial_{\nu_{\HH^2}} u)\, v\, ds_{\HH^2}\right| \le \epsilon \|v\|_{H^1(T)}, \qquad \epsilon := 4 \sup_E |F| < 2 \times 10^{-11}.
\]
Expanding $u = \sum_{j \ge 0} u_j \phi_j$ in an $L^2(T)$-orthonormal Neumann eigenbasis (with eigenvalues $\lambda_j = \lambda_j^N(T)$) and testing against finite partial sums of $\sum_{j \ge 0} \frac{\lambda_j - \mu}{1 + \lambda_j} u_j \phi_j$ gives
\[
  \sum_{j \ge 0} \frac{|\lambda_j - \mu|^2}{1 + \lambda_j}\, |u_j|^2 \le \epsilon^2.
\]
By Proposition~\ref{prop:triangles} and the bound $\mu \in (15.78, 15.80)$, we have $\lambda_0 = 0$, $\lambda_1 \in (15.7, 15.79144)$, and $\lambda_j > 39$ for all $j \ge 2$.
Because $x \mapsto (x - \mu)/\sqrt{1 + x}$ is increasing on $(\mu, \infty)$, the minimum of $|\lambda_j - \mu|/\sqrt{1 + \lambda_j}$ over $j \ge 0$ is attained at $j = 1$.
Therefore
\[
  |\lambda_* - \mu| \le \frac{\sqrt{1 + \lambda_*}}{\|u\|_{L^2(T)}}\, \epsilon < 25\sqrt{16.8}\, \epsilon < 125 \epsilon = 500 \sup_E |F| < 2.5 \times 10^{-9}.
\]
Finally, for every $j \neq 1$, either $\lambda_j = 0$ (giving $(1 + \lambda_j)/|\lambda_j - \mu| = 1/\mu < 2$) or $\lambda_j > 39$ (giving $(1 + \lambda_j)/(\lambda_j - \mu) < 1 + 16.8/23.2 < 2$), so
\[
  \|u - u_1 \phi_1\|_{H^1(T)}^2 = \sum_{j \neq 1} (1 + \lambda_j) |u_j|^2 \le 4 \sum_{j \neq 1} \frac{|\lambda_j - \mu|^2}{1 + \lambda_j}\, |u_j|^2 \le 4 \epsilon^2,
\]
giving $\|u - u_1 \phi_1\|_{H^1(T)} \le 2\epsilon < 4 \times 10^{-11}$.
\end{proof}

\section{Compact moduli chart and thin-region estimate for \texorpdfstring{$[0;2,2,2,3]$}{[0;2,2,2,3]}}\label{sec:chart}

Let $X$ be a compact orientable hyperbolic $2$-orbifold of signature $[0;2,2,2,3]$, with order-two cone points $p_1, p_2, p_3$ and order-three cone point $q$.
Define
\[
  d(X) := \min_{1 \le i < j \le 3} \dist_X(p_i, p_j) > 0, \qquad
  d_* := \arcosh\!\left(\tfrac{1}{2} + \cos(2\pi/9)\right).
\]

\begin{proposition}\label{prop:chart}
Every orbifold $X$ of signature $[0;2,2,2,3]$ can be constructed as a folded pair of pants $X(d, t)$ with parameters $d = d(X) > 0$ and $0 \le t \le d/2$, satisfying
\begin{equation}\label{eq:chart-ineq}
  \cosh d \le \sqrt{1 + \frac{1}{4\sinh^2 d}}\, \cosh t.
\end{equation}
In particular, $d(X) \le d_*$, with equality $d(X) = d_*$ if and only if $X$ is isometric to $X_*$ (which corresponds to $d = d_*$ and $t = d_*/2$).
\end{proposition}

\begin{proof}
\emph{Cutting and quadrilateral decomposition.}
Choose a minimizing geodesic segment $\gamma$ of length $d = d(X)$ joining two distinct order-two cone points, say $p_1$ and $p_2$.
The interior of $\gamma$ is embedded and avoids all cone points: a self-intersection or visit to $p_1, p_2$ would yield a shorter path, and a minimizing path passing through a cone point requires angle at least $\pi$ on both sides, which is impossible at cone points of total angle $\pi$ or $2\pi/3$.
Cutting $X$ along $\gamma$ produces a compact hyperbolic orbifold $P$ topologically a disk with smooth geodesic boundary $\partial P$ of length $2d$ (at each endpoint the cone angle $\pi$ opens to a straight angle) and two interior cone points $p_3$ (order $2$) and $q$ (order $3$).

We decompose $P$ along its three orthogonal seams into two congruent copies of a hyperbolic quadrilateral $Q_d$ of angles $\pi/2, \pi/2, \pi/3, \pi/2$ \cite[\S 9, p.~35]{TWZ06}.
To see this directly and determine $Q_d$ explicitly, lift $P$ to its universal orbifold cover $\tilde P \subset \HH^2$, bounded by lifts of $\partial P$.
The orbifold fundamental group $\Gamma_P = \langle e_2, e_3 \mid e_2^2 = e_3^3 = 1 \rangle \subset \PSL_2(\RR)$ is generated by counterclockwise rotations $e_2$ of angle $\pi$ around a lift $\tilde p_3$ and $e_3$ of angle $2\pi/3$ around a lift $\tilde q$, such that $h := e_2 e_3$ is hyperbolic of translation length $2d$ along a boundary geodesic $\tilde\gamma$ of $\tilde P$.
Let $\tilde\sigma_3$ be the geodesic through $\tilde p_3$ and $\tilde q$, with reflection $r_3$, and write $e_2 = r_1 r_3$ and $e_3 = r_3 r_2$, where $r_1, r_2$ are reflections in geodesics $\tilde\sigma_1$ (through $\tilde p_3$, orthogonal to $\tilde\sigma_3$) and $\tilde\sigma_2$ (through $\tilde q$, at angle $\pi/3$ to $\tilde\sigma_3$).
Then $h = r_1 r_2$ is hyperbolic of translation length $2d$ with axis $\tilde\gamma$, which holds if and only if $\tilde\sigma_1$ and $\tilde\sigma_2$ are ultraparallel, both orthogonal to $\tilde\gamma$, at distance $d$ along $\tilde\gamma$.

Introduce Fermi coordinates $(x, r)$ based on $\tilde\gamma$ with $\tilde\sigma_1 = \{x = 0\}$, $\tilde\sigma_2 = \{x = d\}$, $\tilde p_3 = (0, a)$ ($a > 0$), and $\tilde q = (d, b)$.
The metric is $dr^2 + \cosh^2 r\, dx^2$, realized on the hyperboloid $\langle X, X \rangle = -X_0^2 + X_1^2 + X_2^2 = -1$ by $F(x, r) = (\cosh r \cosh x, \cosh r \sinh x, \sinh r)$.
Because $\tilde\sigma_3$ is orthogonal to $\tilde\sigma_1$ at $(0, a)$, it is cut out by the plane with unit spacelike normal $N = (\sinh a, 0, \cosh a)$, yielding the top edge
\begin{equation}\label{eq:top-edge}
  r = h_d(x) := \artanh(\tanh a \cosh x) \qquad (0 \le x \le d),
\end{equation}
so in particular $b = h_d(d) > a > 0$.
At $(d, b)$, the unit vertical tangent to $\tilde\sigma_2$ is $F_r(d, b) = (\sinh b \cosh d, \sinh b \sinh d, \cosh b)$.
Using $\tanh b = \tanh a \cosh d$, its inner product with $N$ is
\[
  \langle N, F_r(d, b) \rangle = -\sinh a \sinh b \cosh d + \cosh a \cosh b = \frac{\cosh a}{\cosh b}.
\]
Since the interior angle between $\tilde\sigma_3$ and $\tilde\sigma_2$ is $\pi/3$, we have $\cosh a / \cosh b = \sin(\pi/3) = \sqrt{3}/2$, so $\cosh^2 b = \frac{4}{3} \cosh^2 a$.
Combining this with $1 = \cosh^2 b (1 - \tanh^2 a \cosh^2 d) = \frac{4}{3}(\cosh^2 a - \sinh^2 a \cosh^2 d) = \frac{4}{3}(1 - \sinh^2 a \sinh^2 d)$ yields
\begin{equation}\label{eq:sinh-a}
  \sinh a = \frac{1}{2\sinh d}, \qquad
  \kappa(d) := \tanh a = \frac{1}{\sqrt{1 + 4\sinh^2 d}}, \qquad
  \cosh a = \sqrt{1 + \frac{1}{4\sinh^2 d}}.
\end{equation}
Notice that $(\kappa(d) \cosh d)^2 = (1 + \sinh^2 d)/(1 + 4\sinh^2 d) < 1$ for all $d > 0$, so $h_d(x)$ is finite on $[0, d]$ and uniquely determines the quadrilateral $Q_d = \{(x, r) : 0 \le x \le d,\, 0 \le r \le h_d(x)\}$ from $d$.
The reflection $r_3$ shows that $P$ is obtained by gluing two copies of $Q_d$ along their vertical and top sides.

\smallskip
\emph{Boundary folding and upper bound on $d$.}
Parametrize $\partial P$ by oriented arclength $s \bmod 2d$ with $s = 0$ at the foot of $\tilde\sigma_1$ (below $p_3$) and $s \in [0, d]$ along the bottom of one copy of $Q_d$.
Regluing $\gamma$ folds $\partial P$ by an orientation-reversing involution $s \mapsto 2t - s \pmod{2d}$ with fixed points $s = t$ and $s = t + d$ (the cone points $p_1, p_2$).
Replacing $t$ by $t + d$ gives the same fold, and exchanging the two copies of $Q_d$ ($s \mapsto -s$) replaces $t$ by $-t$, so every orbifold $X$ is represented with $0 \le t \le d/2$.
Conversely, every pair $(d, t)$ with $d > 0$ and $t \in \RR$ defines a compact orientable hyperbolic orbifold $X(d, t)$ of signature $[0;2,2,2,3]$.

Because $Q_d$ is geodesically convex (all four angles are at most $\pi/2$), the geodesic segment inside $Q_d$ from $(0, a)$ to $(t, 0)$ joins two distinct order-two cone points of $X$ and has length $\arcosh(\cosh a \cosh t)$ by the hyperbolic Pythagorean theorem.
Since $d = d(X)$ is minimal, $d \le \arcosh(\cosh a \cosh t)$, which is \eqref{eq:chart-ineq}.
Using $\cosh t \le \cosh(d/2) = \sqrt{(c+1)/2}$ with $c := \cosh d > 1$ and squaring \eqref{eq:chart-ineq} gives
\[
  c^2 \le \frac{4c^2 - 3}{4(c^2 - 1)}\cdot \frac{c + 1}{2} = \frac{4c^2 - 3}{8(c - 1)}
  \iff 8c^3 - 12c^2 + 3 \le 0.
\]
The polynomial $p(c) = 8c^3 - 12c^2 + 3$ has $p'(c) = 24 c(c-1) > 0$ on $c > 1$, so it is strictly increasing there.
Substituting $c = \tfrac{1}{2} + \cos\theta$ gives $p(\tfrac{1}{2} + \cos\theta) = 2(4\cos^3\theta - 3\cos\theta) + 1 = 2\cos(3\theta) + 1$, whose unique root with $c > 1$ is $\theta = 2\pi/9$.
Hence $d \le d_*$, and equality $d = d_*$ forces $t = d_*/2$, allowing at most one isometry class.

\smallskip
\emph{Equality at $X_*$.}
In the six-triangle presentation of $X_*$ from Proposition~\ref{prop:covers}, pair the six copies of $T_0 = T(2,3,9)$ into three cells, each formed by the two triangles incident to one of the three order-two vertices $A_1, A_2, A_3$ (glued along their legs $AB, AC$).
Each pair of distinct cells shares a unique hypotenuse seam of type $BC$.
Let $r_0$ be the altitude from $A$ to $BC$ in $T_0$; because the angles $\pi/3, \pi/9$ at $B, C$ are acute, the foot of this altitude lies in the open segment $BC$.
Every path in $X_*$ joining two distinct order-two cone points $A_i, A_j$ must exit cell $i$ and enter cell $j$, hence has length at least $2 r_0$, with equality if and only if it follows the two perpendicular altitudes through their shared seam $BC$.
In Klein coordinates centered at $A = (0,0)$, the vertices $B = (u, 0)$ and $C = (0, v)$ satisfy $u^2 = 1 - \frac{3}{4\cos^2\gamma}$ and $v^2 = 4\cos^2\gamma - 3$ ($\gamma = \pi/9$) by \eqref{eq:klein-legs}.
The Euclidean distance from $0$ to the line $x_1/u + x_2/v = 1$ is $(u^{-2} + v^{-2})^{-1/2}$, which equals $\tanh r_0$ by rotational symmetry at the origin.
Therefore
\[
  \sinh^2 r_0 = \frac{1}{u^{-2} + v^{-2} - 1} = \frac{4\cos^2\gamma - 3}{4},
  \qquad
  \cosh(2 r_0) = 1 + 2\sinh^2 r_0 = \frac{1}{2} + \cos(2\gamma) = \cosh d_*.
\]
Thus $d(X_*) = 2 r_0 = d_*$, so $X_*$ is the unique orbifold attaining $d = d_*$, and its three shortest cone-pair arcs are precisely the three perpendicular segments of length $d_*$ through the seams $BC$.
\end{proof}

\begin{proposition}\label{prop:thin}
For every folded orbifold $X(d, t)$ of signature $[0;2,2,2,3]$ with $0 < d \le 1/2$ and any $t \in \RR$,
\begin{equation}\label{eq:thin}
  \lambda_1(X(d, t)) < 2 + 54 d^2.
\end{equation}
In particular, $\lambda_1(X(d, t)) < 31/2 = 15.5$ whenever $0 < d \le 1/2$, and $\lambda_1(X(1/10, t)) < 127/50 = 2.54$.
\end{proposition}

\begin{proof}
In the folded-pants construction of $X(d, t)$, the strip $0 \le r < a$, $s \in \RR/2d\ZZ$ embeds smoothly into $P_d$, with the boundary fold at $r = 0$ leaving $r$ unchanged.
Putting $q := \sinh r \in [0, \sinh a)$, we have $dA = \cosh r\, dr\, ds = dq\, ds$, and a function $f = f(q)$ of $q$ alone has gradient energy density $(f'(q) \cosh r)^2 = (1 + q^2) |f'(q)|^2$ against $dq\, ds$.
For $0 < d \le 1/2$, the Taylor series gives $2\sinh d \le 3d$, so $Q := 1/(3d) \le 1/(2\sinh d) = \sinh a$.
Thus $f(q) := (1 - q/Q)_+$, extended by zero outside the strip, defines a Lipschitz (hence $H^1$) trial function on $X(d, t)$ agreeing across the fold $r = 0$.
Direct integration over $s \in [0, 2d]$ and $q \in [0, Q]$ gives
\[
  \int_X f\, dA = d Q = \frac{1}{3}, \qquad
  \int_X f^2\, dA = \frac{2}{3} d Q = \frac{2}{9}, \qquad
  \int_X |\nabla f|^2\, dA = \frac{2d}{Q} + \frac{2d Q}{3} = 6 d^2 + \frac{2}{9}.
\]
Since $\Area(X) = \pi/3$ and $\pi > 3$, the variance after subtracting the mean is
\[
  \Var(f) = \frac{2}{9} - \frac{1/9}{\pi/3} = \frac{2}{9} - \frac{1}{3\pi} > \frac{2}{9} - \frac{1}{9} = \frac{1}{9}.
\]
Hence $\lambda_1(X(d, t)) \le (6 d^2 + 2/9)/\Var(f) < 9(6 d^2 + 2/9) = 2 + 54 d^2$.
Evaluating at $d = 1/2$ and $d = 1/10$ yields $31/2$ and $127/50$.
\end{proof}

\section{Global maximality on \texorpdfstring{$[0;2,2,2,3]$}{[0;2,2,2,3]}}\label{sec:comparison}

By Propositions~\ref{prop:chart} and \ref{prop:thin}, it remains to show $\lambda_1(X(d, t)) < \lambda_*$ for every eligible $(d, t) \neq (d_*, d_*/2)$ with $1/2 \le d \le d_*$.

\subsection{Fixed-domain quadratic forms and \texorpdfstring{$\ZZ_3$}{Z3}-isotropy}\label{sec:forms-isotropy}
Change the Fermi radial coordinate on $P_d$ to $\eta := \tanh r \in [0, \kappa(d) \cosh x]$, where $\kappa(d) = (1 + 4\sinh^2 d)^{-1/2}$.
Putting $p := 1 - \eta^2$, the hyperbolic metric is $ds^2 = p^{-2} d\eta^2 + p^{-1} dx^2$, with area element $p^{-3/2} d\eta\, dx$ and energy density $(\sqrt{p}\, f_\eta^2 + p^{-1/2} f_x^2)\, d\eta\, dx$.
Fix the collar height $H := 1/4$.
Whenever $0 < d \le 0.72$, we have $\sinh d < 0.8$ and hence $\kappa(d) > (1 + 2.56)^{-1/2} > 1/2 > H$, so $l(\xi) := \kappa(d)\cosh(d\xi) - H > 0$ on $[0,1]$.

Write $\delta := t/d - 1/2$.
We map four copies of the reference square $(\xi, z) \in [0, 1]^2$ — two collar squares and two core squares indexed by $\varepsilon \in \{+1, -1\}$ for the two copies of $Q_d$ — onto $X(d, t)$ as follows:
\begin{align}
  \text{Collar:}\quad &\eta = H z, \qquad x = d\bigl(\varepsilon\xi + \delta(1 - z)\bigr) \pmod{2d}, \label{eq:collar-map}\\
  \text{Core:}\quad &\eta = H + z\, l(\xi), \qquad l(\xi) = \kappa(d)\cosh(d\xi) - H, \qquad x = \varepsilon d \xi. \label{eq:core-map}
\end{align}
At $z = 1$ in the collar, $x = \varepsilon d \xi$, matching the bottom $z = 0$ of the core square with the same $\varepsilon$.
At $\xi = 0$ and $\xi = 1$ in the collar, both $\varepsilon = \pm 1$ map to the same $x \pmod{2d}$, so the vertical edges of the two collar squares glue pointwise, just as the vertical and top edges of the two core squares glue pointwise.
At $z = 0$ in the collar ($\eta = 0$), $x = t + d(\varepsilon\xi - 1/2)$, so the folding map $x \mapsto 2t - x \pmod{2d}$ becomes $\xi \mapsto 1 - \xi$ within each copy $\varepsilon = \pm 1$.
Thus the gluing identifications are independent of $(d, \delta)$, yielding a fixed Sobolev space $H^1_{\mathrm{ref}}$ of functions on the four reference squares with matching traces along the glued edges.

Computing the Jacobians of \eqref{eq:collar-map}--\eqref{eq:core-map} gives the area density $d H / p^{3/2}$ and energy density
\begin{equation}\label{eq:collar-energy}
  \frac{d\sqrt{p}}{H} (f_z + \varepsilon\delta f_\xi)^2 + \frac{H}{d\sqrt{p}} f_\xi^2
\end{equation}
on each collar square, and the area density $d l / p^{3/2}$ and energy density
\begin{equation}\label{eq:core-energy}
  \frac{d\sqrt{p}}{l} f_z^2 + \frac{l}{d\sqrt{p}} \left(f_\xi - \frac{c}{l} f_z\right)^2, \qquad c := z \kappa(d) d \sinh(d\xi),
\end{equation}
on each core square.
Summing over $\varepsilon = \pm 1$, the mass form $b_d$ is independent of $\delta$, and the Dirichlet form decomposes as
\[
  a_{d,\delta} = a_{d,0} + \delta a_{d,1} + \delta^2 a_{d,2},
\]
where $a_{d,1}$ and $a_{d,2}$ are supported on the collar.
Exchanging the two copies ($\varepsilon \mapsto -\varepsilon$) preserves $a_{d,0}$, $a_{d,2}$, and $b_d$, and negates $a_{d,1}$.
For any nonconstant $v \in H^1_{\mathrm{ref}}$, let $\Var_d(v) := b_d(v, v) - b_d(v, 1)^2 / A$ with $A := \pi/3$.

\begin{lemma}\label{lem:isotropy}
In a neighborhood of $(d_*, 0)$, the first positive eigenvalue $\lambda_1(d, \delta) := \lambda_1(X(d, d(1/2 + \delta)))$ is real-analytic and admits a real-analytic $b_d$-unit eigenfunction branch $u(d, \delta) \in H^1_{\mathrm{ref}}$.
Moreover:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The gradient of $\lambda_1$ vanishes at $(d_*, 0)$, and its Hessian at $(d_*, 0)$ is a scalar multiple of a positive definite $\ZZ_3$-invariant inner product on the marked tangent plane.
  \item The unit first eigenfunction $u = u(d_*, 0)$ at $X_*$ is even under the half-exchange $\varepsilon \mapsto -\varepsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $(d, \delta)$ near $(d_*, 0)$, the coefficients in \eqref{eq:collar-energy}--\eqref{eq:core-energy} are real-analytic in $(d, \delta)$ and uniformly elliptic, so $a_{d,\delta}$ and $b_d$ define real-analytic families of bounded symmetric operators $A_{d,\delta}, B_d$ on the fixed Hilbert space $H^1_{\mathrm{ref}}$ (equipped with the reference inner product $a_* + b_*$, where $a_* := a_{d_*,0}$ and $b_* := b_{d_*}$).
By Rellich--Kondrachov on the four squares, $B_d$ is compact, so $A_* - \lambda_* B_* = I - (1 + \lambda_*) B_*$ is Fredholm of index $0$.
Because $\lambda_*$ is simple (Proposition~\ref{prop:triangles}\textup{(3)}), $\ker(A_* - \lambda_* B_*) = \RR u$ and $\operatorname{ran}(A_* - \lambda_* B_*) = (B_* u)^\perp$.
Hence the Fr\'echet derivative in $(w, \lambda)$ of the real-analytic map
\[
  (d, \delta, w, \lambda) \longmapsto \bigl((A_{d,\delta} - \lambda B_d) w,\; b_d(w, w) - 1\bigr) \in H^1_{\mathrm{ref}} \times \RR
\]
at $(d_*, 0, u, \lambda_*)$ is a Banach-space isomorphism.
By the real-analytic implicit function theorem, there is a unique real-analytic eigenpair branch $(u(d, \delta), \lambda(d, \delta))$ through $(u, \lambda_*)$; by continuity of the spectrum under uniformly equivalent quadratic forms, $\lambda(d, \delta) = \lambda_1(d, \delta)$ near $(d_*, 0)$.

For \textup{(1)}, keep markings for the three order-two cone points and the three minimizing cone-pair arcs $\gamma_1, \gamma_2, \gamma_3$ of length $d_*$ at $X_*$ (unique by the proof of Proposition~\ref{prop:chart}).
In the folded chart near $(d_*, 0)$ (cutting along $\gamma_1$), the other two marked arcs are the straight segments in the two halves of $P_d$ from $(0, a(d))$ to $(t, 0)$ and $(d - t, 0)$, so the coshes of the three marked lengths are
\[
  C_1 = \cosh d, \qquad
  C_2 = \cosh a(d) \cosh\!\bigl(d(\tfrac{1}{2} + \delta)\bigr), \qquad
  C_3 = \cosh a(d) \cosh\!\bigl(d(\tfrac{1}{2} - \delta)\bigr).
\]
Because $d_* > 0$ and $t_* = d_*/2 > 0$, cutting along $\gamma_2$ or $\gamma_3$ instead of $\gamma_1$ yields a real-analytic change of folded coordinates (recovering $d', t'$ via $\arcosh$).
At $(d_*, 0)$, $\partial_d C_1 = \sinh d_* > 0$, $\partial_\delta C_1 = 0$, and $\partial_\delta C_2 = -\partial_\delta C_3 = d_* \cosh a(d_*) \sinh(d_*/2) > 0$, so the map $\Phi(d, \delta) = (C_1, C_2, C_3)$ has injective differential at $(d_*, 0)$.
Since the order-three isometry of $X_*$ cyclically permutes $(C_1, C_2, C_3)$, the image $V := d\Phi_{(d_*,0)}(\RR^2) \subset \RR^3$ is a two-dimensional subspace invariant under the cyclic coordinate shift $(x_1, x_2, x_3) \mapsto (x_2, x_3, x_1)$.
The unique two-dimensional real invariant subspace of this shift is the irreducible rotation plane $\{x_1 + x_2 + x_3 = 0\}$.
Consequently, the $\ZZ_3$-invariant function $\lambda_1$ has vanishing differential at $(d_*, 0)$ and its Hessian is a scalar multiple of a positive definite $\ZZ_3$-invariant inner product on $V$.

For \textup{(2)}, at $t = d_*/2$ the half-exchange $\varepsilon \mapsto -\varepsilon$ ($x \mapsto -x$ on $P_{d_*}$) preserves the fold $x \mapsto d_* - x \pmod{2d_*}$, fixes $p_3$ and $q$, and exchanges $p_1$ and $p_2$.
It is therefore an orientation-reversing reflection in the symmetry group $W/K \cong S_3$ of $X_*$.
By Propositions~\ref{prop:covers}\textup{(3)} and \ref{prop:triangles}\textup{(3)}, $u$ lifts from the first positive Neumann eigenfunction of $T(2,3,9)$, which is invariant under the entire reflection group $W$ and hence even under $\varepsilon \mapsto -\varepsilon$.
\end{proof}

\subsection{Complex polydisk bounds, quadrature remainders, and interval arithmetic}\label{sec:quadrature}
Both the quantitative local certificate and the $21$-box global certificate use piecewise tensor-polynomial trial functions of coordinatewise degree $p$ on the mesh $(n_x, n_z, n_c)$ ($n_x$ cells in $\xi$, $n_z$ core cells and $n_c$ collar cells in $z$), specified by integer node values over a common integer denominator.
Matching node values at the $p + 1$ equidistant nodes of every glued edge enforces membership in $H^1_{\mathrm{ref}}$, and even/odd parity under $\varepsilon \mapsto -\varepsilon$ is verified directly at every node.

For a real length parameter $d_0$, denote the normalized Taylor coefficients in $d$ of any form coefficient $g(d, \xi, z)$ by $g^{[j]}(\xi, z) := \frac{1}{j!} \partial_d^j g(d_0, \xi, z)$, and correspondingly write $a^{[j]}, b^{[j]}$ for the normalized length derivatives of $a_{d,0}, b_d$.

\begin{lemma}\label{lem:polydisk}
For any real $\xi_0, z_0 \in [0, 1]$ and either
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $1/2 \le d_0 \le 0.72$ with length radius $R_d = 1/100$, or
  \item $0.69 \le d_0 \le 0.72$ with length radius $R_d = 1/25$,
\end{enumerate}
every core metric coefficient ($l/(d\sqrt{p})$, $-c/(d\sqrt{p})$, $d\sqrt{p}/l + c^2/(d l\sqrt{p})$, and $d l / p^{3/2}$) is holomorphic on the polydisk $|d - d_0| \le R_d$, $|\xi - \xi_0| \le R_s := 7/100$, $|z - z_0| \le R_s$ and bounded in modulus by $B_{\mathrm{core}} = 64$.
Every collar metric coefficient ($d\sqrt{p}/H$, $H/(d\sqrt{p})$, and $d H / p^{3/2}$) is holomorphic on $|d - d_0| \le R_d$, $|z - z_0| \le 1$ and bounded in modulus by $B_{\mathrm{col}} = 8$.

Consequently, if a patch is subdivided so that every subcell has half-width at most $r R_{\mathrm{sp}}$ ($r < 1$, with $R_{\mathrm{sp}} = 7/100$ on the core and $1$ on the collar) and integrated by tensor Gauss--Legendre quadrature of order $q$ with $2q - 2p \ge 1$, then for every normalized jet $g^{[j]}$ ($j \ge 0$), the coefficient approximation error satisfies
\begin{equation}\label{eq:quad-err}
  \varepsilon_j \le \begin{cases}
    2 B_{\mathrm{core}} R_d^{-j} r^{2q - 2p} / (1 - r)^2 & \text{(core)}, \\
    B_{\mathrm{col}} R_d^{-j} r^{2q - 2p} / (1 - r) & \text{(collar)},
  \end{cases}
\end{equation}
and the resulting quadrature discrepancies between exact and Gauss--Legendre integrals of two piecewise degree-$p$ trial functions $f, g$ are bounded by $2\varepsilon_j \|f\|_{L^2} \|g\|_{L^2}$ for the mass form and $4\varepsilon_j \|\nabla f\|_{L^2} \|\nabla g\|_{L^2}$ for the stiffness and phase forms (with unweighted $L^2$ norms on the two reference squares).
\end{lemma}

\begin{proof}
We verify the complex bounds on the core polydisk.
In case \textup{(a)} ($R_d = 1/100$), $|\sinh d - \sinh d_0| \le \cosh(0.72)(e^{0.01} - 1) < 0.013$, while $1 + 4\sinh^2 d_0 > 2$.
Thus the relative perturbation of $1 + 4\sinh^2 d$ is below $0.042$, and the binomial series for $(1 + u)^{-1/2}$ gives $|\kappa(d)/\kappa(d_0) - 1| < 0.03$.
Moreover, $|d\xi - d_0\xi_0| \le 0.72 \cdot 0.07 + 0.01 \cdot 1.07 = 0.0611$, so $|\cosh(d\xi)| \le \cosh(d_0 + 0.0611) \le e^{0.0611} \cosh d_0 < 1.07 \cosh d_0$.
Since $\kappa(d_0)\cosh d_0 < 0.8$ on $[0.5, 0.72]$, we obtain $|\kappa(d)\cosh(d\xi)| < 1.03 \cdot 0.8 \cdot 1.07 < 0.882$.
Hence $|\eta| \le |1 - z| H + |z|\,|\kappa(d)\cosh(d\xi)| \le 0.07 \cdot 0.25 + 1.07 \cdot 0.882 < 0.97$, which gives $\operatorname{Re} p > 0$ (selecting the principal square root) and $0.24 < |\sqrt{p}| < 1.4$.
Since $\kappa(d_0) > 1/2$ and $|\operatorname{Im}(d\xi)| \le 0.0611$, we also have
\[
  \operatorname{Re} l \ge \kappa(d_0)\cosh(\operatorname{Re}(d\xi))\bigl(\cos(0.0611) - 0.03\bigr) - \frac{1}{4} > \frac{1}{2}(0.998 - 0.03) - 0.25 > \frac{1}{5},
\]
$|l| < 0.882 + 0.25 < 1.14$, $|c| < 0.7$, and $0.49 \le |d| \le 0.73$.
Substituting into the four core coefficients gives $d|l|/|\sqrt{p}|^3 < 0.73 \cdot 1.14 / 0.24^3 < 60.3 < 64$, with the three stiffness entries each below $26 < 64$.

In case \textup{(b)} ($0.69 \le d_0 \le 0.72$, $R_d = 1/25$), $\sinh d_0 > 0.74$, $|\sinh d - \sinh d_0| < 0.053$, the relative perturbation of $1 + 4\sinh^2 d$ is below $0.11$, and $|\kappa(d)/\kappa(d_0) - 1| < 0.07$.
Here $|d\xi - d_0\xi_0| \le 0.72 \cdot 0.07 + 0.04 \cdot 1.07 = 0.0932$, $e^{0.0932} < 1.104$, and $\kappa(d_0)\cosh d_0 < 0.70$, yielding $|\kappa(d)\cosh(d\xi)| < 0.83$, $|\eta| < 0.93$, $|\sqrt{p}| > 0.36$, $\operatorname{Re} l > 1/5$, $|l| < 1.14$, $|c| < 0.7$, and $0.65 \le |d| \le 0.76$, so every core entry is again strictly below $64$.
On the collar, $|z - z_0| \le 1$ implies $|z| \le 2$, hence $|\eta| = |H z| \le 1/2$, $\sqrt{3/4} \le |\sqrt{p}| \le \sqrt{5/4}$, and all collar coefficients have modulus at most $8$.

By Cauchy's integral formula in $d$, $|g^{[j]}(\xi, z)| \le B R_d^{-j}$ throughout the spatial polydisk.
Expanding $g^{[j]}$ in a spatial Taylor series around a subcell center and truncating at coordinatewise degree $M := 2q - 2p - 1$, Cauchy's estimates bound the truncation error on the subcell by $\sum_{\max(m,n) \ge M+1} B R_d^{-j} r^{m+n} \le 2 B R_d^{-j} r^{M+1}/(1 - r)^2$ on the core, and $B R_d^{-j} r^{M+1}/(1 - r)$ on the collar, proving \eqref{eq:quad-err}.
Because every product of two degree-$p$ trial functions or their derivatives has coordinatewise degree at most $2p$, multiplying by the degree-$M$ Taylor polynomial $P_M$ yields coordinatewise degree at most $2q - 1$, which order-$q$ Gauss--Legendre integrates exactly.
Denoting exact integration by $I$ and the positive-weight quadrature by $Q$, we have $Q(f^2) = I(f^2)$ and $Q(|\nabla f|^2) = I(|\nabla f|^2)$ exactly.
Therefore, for the mass form,
\[
  |I(g^{[j]} fg) - Q(g^{[j]} fg)| \le \varepsilon_j \bigl(I(|fg|) + Q(|fg|)\bigr) \le 2\varepsilon_j \|f\|_{L^2} \|g\|_{L^2}
\]
by Cauchy--Schwarz.
For a symmetric $2 \times 2$ stiffness matrix whose entries each differ from their degree-$M$ Taylor polynomials by at most $\varepsilon_j$, the pointwise error is at most $\varepsilon_j (|f_\xi| + |f_z|)(|g_\xi| + |g_z|) \le 2\varepsilon_j |\nabla f|\,|\nabla g|$, so $I$ and $Q$ contribute at most $4\varepsilon_j \|\nabla f\|_{L^2} \|\nabla g\|_{L^2}$ in total.
\end{proof}

For the local and global certificates below, these integrals and their length jets (through order $2$) are evaluated in interval arithmetic with outward rounding, where binary64 floating-point endpoints sit inside outward-rounded intervals:
rational and $192$-bit dyadic inputs are enclosed outward by exact rational comparison; every elementary addition, subtraction, multiplication, and reciprocal is rounded strictly outward to enclosing binary64 endpoints while trapping overflow, invalid operations, and division by zero; square-root endpoints are rescaled when small to prevent underflow and certified by outward squaring; summations use a pairwise binary tree of outward additions; and Gauss--Legendre nodes and weights are first isolated by sign changes of the Legendre polynomial in exact $192$-bit dyadic arithmetic before outward conversion to binary64 intervals (implementation details are given in Appendix~\ref{app:reproducibility}).

\subsection{Quantitative local comparison on \texorpdfstring{$7/10 \le d \le d_*$}{7/10 <= d <= d*}}\label{sec:kmp-local}
We first note a monotone phase cap derived from \eqref{eq:chart-ineq}.

\begin{lemma}\label{lem:phase-cap}
Suppose $d_0 > 0$ and $\tau \in [0, 1/2]$ satisfy
\begin{equation}\label{eq:cap-test}
  \sqrt{1 + \frac{1}{4\sinh^2 d_0}}\, \cosh(\tau d_0) < \cosh d_0.
\end{equation}
Then every eligible pair $(d, t)$ satisfying \eqref{eq:chart-ineq} with $d \ge d_0$ and $0 \le t \le d/2$ satisfies $|\delta| = |t/d - 1/2| \le \beta := 1/2 - \tau$.
\end{lemma}

\begin{proof}
Consider $g(d) := \sqrt{1 + 1/(4\sinh^2 d)}\, \cosh(\tau d)/\cosh d$.
The first factor is strictly decreasing in $d > 0$, and the logarithmic derivative of $\cosh(\tau d)/\cosh d$ is $\tau \tanh(\tau d) - \tanh d \le \frac{1}{2}\tanh(d/2) - \tanh d < 0$.
Thus $g(d) \le g(d_0) < 1$ for all $d \ge d_0$.
Combining this with \eqref{eq:chart-ineq} gives $\cosh t > \cosh(\tau d)$, hence $\tau \le t/d \le 1/2$ and $|\delta| = 1/2 - t/d \le 1/2 - \tau$.
\end{proof}

\begin{proposition}\label{prop:local}
For every orbifold $X \neq X_*$ of signature $[0;2,2,2,3]$ with $7/10 \le d(X) \le d_*$, one has $\lambda_1(X) < \lambda_*$.
\end{proposition}

\begin{proof}
At $d_0 = 7/10$ and $\tau = 0.44$, outward-rounded interval arithmetic certifies \eqref{eq:cap-test}, so Lemma~\ref{lem:phase-cap} gives $|\delta| \le 0.06$ throughout $7/10 \le d \le d_*$; the same arithmetic certifies $d_* \in (0.70, 0.715)$.
Write $\alpha := d - d_*$.
Let $u \in H^1_{\mathrm{ref}}$ be a $b_*$-unit first eigenfunction at $X_*$ (even by Lemma~\ref{lem:isotropy}\textup{(2)}, with sign chosen below), and take explicit archived piecewise bicubic correctors $W$ (even) and $Z$ (odd) on the $n_x = 8, n_z = 8, n_c = 2$ grid (see Appendix~\ref{app:reproducibility}).
Set $U(d) := u + \alpha W$ and test the Rayleigh quotient at $X(d, d(1/2 + \delta))$ with $U(d) + \delta Z$.
By reflection parity ($U$ even, $Z$ odd), the cross terms $b_d(U, Z)$, $b_d(1, Z)$, $a_{d,0}(U, Z)$, $a_{d,2}(U, Z)$, $a_{d,1}(U, U)$, and $a_{d,1}(Z, Z)$ all vanish.
Thus $\Var_d(U + \delta Z) = \Var_d(U) + \delta^2 b_d(Z, Z)$, and the Rayleigh numerator at $\lambda_*$ is
\[
  a_{d,\delta}(U + \delta Z, U + \delta Z) - \lambda_* \Var_d(U + \delta Z)
  = F(d) + \delta^2 C(d) + \delta^4 D(d),
\]
where
\begin{align*}
  F(d) &:= a_{d,0}(U(d), U(d)) - \lambda_* \Var_d(U(d)), \\
  C(d) &:= a_{d,2}(U(d), U(d)) + 2 a_{d,1}(U(d), Z) + a_{d,0}(Z, Z) - \lambda_* b_d(Z, Z), \\
  D(d) &:= a_{d,2}(Z, Z) \ge 0.
\end{align*}
Note that if $F(d) + \delta^2 C(d) + \delta^4 D(d) < 0$, then necessarily $\Var_d(U + \delta Z) > 0$ (since $a_{d,\delta} \ge 0$ and $\lambda_* > 0$), so $U + \delta Z$ is nonconstant and $\lambda_1(X) < \lambda_*$.

At $d = d_*$, we have $U(d_*) = u$, $b_*(u, 1) = 0$, $b_*(u, u) = 1$, and $a_*(u, u) = \lambda_*$, so $F(d_*) = 0$.
Differentiating $F(d)$ at $d_*$ and using $b_*(u, 1) = 0$ together with the weak eigenvalue equation $a_*(u, W) - \lambda_* b_*(u, W) = 0$ yields
\[
  F'(d_*) = a'_{d_*,0}(u, u) - \lambda_* b'_{d_*}(u, u).
\]
Along the real-analytic eigenpair branch $(u(d, 0), \lambda_1(d, 0))$ of Lemma~\ref{lem:isotropy}, differentiating
\[
  a_{d,0}(u(d,0), u(d,0)) = \lambda_1(d,0)\, b_d(u(d,0), u(d,0))
\]
at $d = d_*$ and again using the weak eigenvalue equation yields
\[
  a'_{d_*,0}(u, u) - \lambda_* b'_{d_*}(u, u) = \partial_d \lambda_1(d_*, 0) = 0
\]
by Lemma~\ref{lem:isotropy}\textup{(1)}.
Thus $F(d_*) = F'(d_*) = 0$.

For any $d \in [0.70, 0.715]$, Taylor's formula with $F(d_*) = F'(d_*) = 0$ implies $F(d) = \frac{1}{2} F''(\xi)(d - d_*)^2$ for some $\xi$ between $d$ and $d_*$, while $D(d) \ge 0$ implies $\delta^2 C(d) + \delta^4 D(d) \le \delta^2(C(d) + (0.06)^2 D(d))$.
To enclose $F''(d)/2$ and $C(d) + (0.06)^2 D(d)$, note that in terms of the normalized length derivatives $a^{[j]}, b^{[j]}$,
\begin{align*}
  \frac{1}{2} F''(d)
  &= a^{[2]}(U, U) + 2 a^{[1]}(U, W) + a^{[0]}(W, W) \\
  &\quad - \lambda_* \left(b^{[2]}(U, U) + 2 b^{[1]}(U, W) + b^{[0]}(W, W) - \frac{m_1^2 + 2 m_0 m_2}{A}\right),
\end{align*}
where $m_0 = b^{[0]}(U, 1)$, $m_1 = b^{[1]}(U, 1) + b^{[0]}(W, 1)$, and $m_2 = b^{[2]}(U, 1) + b^{[1]}(W, 1)$.

Since the exact eigenfunction $u$ is unknown explicitly, we replace it by an explicit archived centered, $b_*$-normalized even bicubic trial $v$ on the same grid, and choose the sign of $u$ so that $c_0 := b_*(u, v) \ge 0$.
Write $v = c_0 u + v_\perp$ with $b_*(u, v_\perp) = b_*(1, v_\perp) = 0$, $R := a_*(v, v)$, $g := 17.34 < \lambda_2(X_*)$ (Proposition~\ref{prop:triangles}\textup{(3)}), and $s := (R - \lambda_*)/(g - \lambda_*)$.
Since $R = \lambda_* c_0^2 + a_*(v_\perp, v_\perp) \ge \lambda_* + (g - \lambda_*) b_*(v_\perp, v_\perp)$, we get $b_*(v_\perp, v_\perp) \le s$, $1 - c_0 \le 1 - c_0^2 \le s$, and $a_*(v_\perp, v_\perp) = (R - \lambda_*) + \lambda_*(1 - c_0^2) \le g s$.
By $a_*$- and $b_*$-orthogonality of $u$ and $v_\perp$,
\begin{equation}\label{eq:eigen-approx}
  \|u - v\|_{a_*}^2 = (1 - c_0)^2 \lambda_* + a_*(v_\perp, v_\perp) \le g s + \lambda_* s^2, \qquad
  \|u - v\|_{b_*}^2 = (1 - c_0)^2 + b_*(v_\perp, v_\perp) \le s + s^2.
\end{equation}

To bound the replacement error when substituting $\tilde U := v + \alpha W$ for $U = u + \alpha W$, we enclose the relative operator norms $L_{a,j}, L_{b,j}$ of $a^{[j]}, b^{[j]}$ with respect to $a_*, b_*$ on each subinterval of $[0.70, 0.715]$.
Write the reference energy density \eqref{eq:collar-energy}--\eqref{eq:core-energy} at $d_*$ as $A_*(f_\xi - h_* f_z)^2 + B_* f_z^2$.
In the whitened gradient coordinates $p_1 = \sqrt{A_*}(f_\xi - h_* f_z)$, $p_2 = \sqrt{B_*} f_z$, any symmetric density $a_1 f_\xi^2 + 2 b_1 f_\xi f_z + c_1 f_z^2$ has matrix
\[
  \begin{pmatrix} r_0 & r_1 \\ r_1 & r_2 \end{pmatrix}, \qquad
  r_0 = \frac{a_1}{A_*}, \quad r_1 = \frac{a_1 h_* + b_1}{\sqrt{A_* B_*}}, \quad r_2 = \frac{a_1 h_*^2 + 2 b_1 h_* + c_1}{B_*},
\]
whose Euclidean spectral norm is at most $\max(|r_0|, |r_2|) + |r_1|$.
A $20 \times 20$ interval partition of $[0, 1]^2$ on both core and collar encloses $L_{a,j}$, and the pointwise weight ratio bounds $L_{b,j}$.
On the collar, directly comparing \eqref{eq:collar-energy} at $d$ and $d_*$ (using $p \le 1$) gives $|a_{d,2}(f, g)| \le (d d_*/H^2) \|f\|_{a_*} \|g\|_{a_*}$ and $|a_{d,1}(f, g)| \le (d/H) \|f\|_{a_*} \|g\|_{a_*}$.
For every bilinear form $Q$ of relative norm at most $L$, replacing $U$ by $\tilde U$ alters $Q(U, U)$ by at most $L(2\|\tilde U\|\|u - v\| + \|u - v\|^2)$ and alters $Q(U, f)$ by at most $L \|u - v\| \|f\|$.

With order-$11$ Gauss--Legendre quadrature, $4$-fold subcell splitting, the eigenvalue bracket of Proposition~\ref{prop:kmp-mps}, and Lemma~\ref{lem:polydisk}\textup{(b)} ($R_d = 1/25$), outward-rounded binary64 interval evaluation over $15$ adjacent subintervals of width $1/1000$ partitioning $[0.70, 0.715]$ certifies
\[
  \frac{1}{2} F''(d) < -66 \qquad\text{and}\qquad C(d) + (0.06)^2 D(d) < -10
\]
across every subinterval.
Hence $F(d) + \delta^2 C(d) + \delta^4 D(d) < 0$ for every $(d, \delta) \in [7/10, d_*] \times [-0.06, 0.06]$ other than $(d_*, 0)$, proving $\lambda_1(X) < \lambda_*$.
\end{proof}

\begin{remark}\label{rem:standalone-hessian}
An independent $192$-bit exact dyadic interval certificate (using archived bilinear trials on a $40 \times (40 + 13)$ grid and order-$7$ Gauss--Legendre quadrature; see Appendix~\ref{app:reproducibility}) certifies at $d = d_*$ that the phase second-order coefficient $a_{d_*,2}(u, u) + 2 a_{d_*,1}(u, w) + a_{d_*,0}(w, w) - \lambda_* b_{d_*}(w, w)$ lies strictly below $-1$ (enclosed in $[-4.55, -4.52]$).
By Lemma~\ref{lem:isotropy}\textup{(1)}, this shows that the Hessian of $\lambda_1$ at $X_*$ is strictly negative definite on the marked deformation space.
\end{remark}

\subsection{Global compact comparison on \texorpdfstring{$1/2 \le d \le 7/10$}{1/2 <= d <= 7/10}}\label{sec:kmp-global}

\begin{proposition}\label{prop:global}
For every orbifold $X$ of signature $[0;2,2,2,3]$ with $1/2 \le d(X) \le 7/10$, one has $\lambda_1(X) < 15.79023 < \lambda_*$.
\end{proposition}

\begin{proof}
Set $\Lambda := 15.79023$; by Proposition~\ref{prop:kmp-mps}, $\Lambda < \lambda_*$.
Partition $[1/2, 7/10]$ into $21$ contiguous rational length boxes $[d_0, d_1]$: nineteen intervals of width $1/100$ from $1/2$ to $69/100$, followed by $[69/100, 139/200]$ and $[139/200, 7/10]$.
On each box $[d_0, d_1]$, a $12$-step bisection verifies a rational $\tau \in [0, 1/2)$ satisfying \eqref{eq:cap-test} at $d_0$ (with $\tau = 0$ on the first $16$ boxes and $\tau$ increasing up to $853/2048$ on the last box), so Lemma~\ref{lem:phase-cap} bounds $|\delta| \le \beta := 1/2 - \tau$ throughout the box.

On each box, take explicit archived even and odd piecewise bicubic trials $V, Z \in H^1_{\mathrm{ref}}$ on the $n_x = 6, n_z = 6, n_c = 2$ grid (see Appendix~\ref{app:reproducibility}), and test with $V + \delta Z$.
By parity, the Rayleigh numerator at $\Lambda$ is a quadratic polynomial in $y := \delta^2 \in [0, \beta^2]$:
\begin{align*}
  P_d(y) &:= a_{d,0}(V, V) - \Lambda \Var_d(V) \\
  &\quad + y\bigl(a_{d,2}(V, V) + 2 a_{d,1}(V, Z) + a_{d,0}(Z, Z) - \Lambda b_d(Z, Z)\bigr) + y^2 a_{d,2}(Z, Z).
\end{align*}
Because $a_{d,2}(Z, Z) \ge 0$, $P_d(y)$ is convex in $y$ and attains its maximum on $[0, \beta^2]$ at $y = 0$ or $y = \beta^2$.
For each endpoint $y \in \{0, \beta^2\}$, the mean-value theorem gives
\[
  P_d(y) \le P_{d_{\mathrm{mid}}}(y) + \frac{d_1 - d_0}{2} \sup_{\xi \in [d_0, d_1]} \bigl|\partial_d P_\xi(y)\bigr|, \qquad d_{\mathrm{mid}} := \frac{d_0 + d_1}{2}.
\]
Using order-$11$ Gauss--Legendre quadrature with $5$-fold subcell splitting and Lemma~\ref{lem:polydisk}\textup{(a)} ($R_d = 1/100$), outward-rounded binary64 interval arithmetic verifies contiguity of the $21$ boxes covering $[1/2, 7/10]$, verifies $\Var_{d_{\mathrm{mid}}}(V) > 0$, encloses $P_{d_{\mathrm{mid}}}(y)$ and $\partial_d P_{[d_0, d_1]}(y)$, and confirms that the resulting upper bounds on $P_d(0)$ and $P_d(\beta^2)$ are strictly negative on all $21$ boxes.
Hence $P_d(\delta^2) < 0$ (which also ensures $\Var_d(V + \delta Z) > 0$) and $\lambda_1(X) < \Lambda < \lambda_*$ throughout $1/2 \le d \le 7/10$.
\end{proof}

\section{Proof of \texorpdfstring{Theorem~\ref{thm:kmp}}{Theorem 1.1}}\label{sec:kmp-proof}

We now combine the preceding results to prove Theorem~\ref{thm:kmp}.

\begin{proof}[Proof of Theorem~\ref{thm:kmp}]
\emph{Step 1: Realizing $(0, \lambda_*] \subset E$.}
First consider the one-parameter family $d \mapsto X(d, d/2)$ of signature $[0;2,2,2,3]$ for $d \in [1/10, d_*]$ (fixed phase $\delta = 0$).
On this compact interval, $\kappa(d) \ge \kappa(d_*) > 1/2 > H = 1/4$, so the fixed-domain forms $(a_{d,0}, b_d)$ of \eqref{eq:collar-energy}--\eqref{eq:core-energy} are uniformly equivalent with coefficients continuous in $d$.
By the min-max characterization of $\lambda_1$, the function $d \mapsto \lambda_1(X(d, d/2))$ is continuous on $[1/10, d_*]$.
Since $\lambda_1(X(1/10, 1/20)) < 127/50$ by Proposition~\ref{prop:thin} and $\lambda_1(X(d_*, d_*/2)) = \lambda_1(X_*) = \lambda_*$ by Proposition~\ref{prop:chart}, the intermediate value theorem gives $[127/50, \lambda_*] \subset E$.

Next, let $B$ be the genus-two Bolza surface, and choose an essential separating simple closed geodesic $\gamma_0 \subset B$ of length $\ell_0 > 0$.
Cutting $B$ along $\gamma_0$ produces two hyperbolic one-holed tori $T_1, T_2$ of area $2\pi$ each; cutting each $T_i$ along an essential simple closed geodesic of length $L_i > 0$ decomposes $B$ into two hyperbolic pairs of pants $Y(\ell_0, L_1, L_1)$ and $Y(\ell_0, L_2, L_2)$.
Varying $\ell = \ell(\gamma_0)$ continuously through $(0, \ell_0]$ while holding $L_1, L_2$ and the three Fenchel--Nielsen twist parameters fixed yields a continuous path $S_\ell$ of closed, connected, orientable genus-two hyperbolic surfaces with $S_{\ell_0} = B$, along which $\ell \mapsto \lambda_1(S_\ell)$ is continuous.

By the collar theorem~\cite[Thm.~4.1.1]{Buser92}, the simple closed geodesic $\gamma_0$ has an embedded collar of width $w(\ell)=\operatorname{arsinh}(1/\sinh(\ell/2))$ in $S_\ell$, and $w(\ell)\to\infty$ as $\ell\to0^+$. Whenever $\sinh(\ell/2) \le 1/\sinh(1)$, we have $w(\ell)\ge 1$, so the central collar $\mathcal{C}_1 = \{(r, s) : |r| \le 1,\, s \in \RR/\ell\ZZ\}$ of area $\ell \int_{-1}^1 \cosh r\, dr = 2\ell\sinh(1)$ embeds into $S_\ell$, separating $S_\ell$ into two halves $T_1, T_2$ of area $2\pi$ each.
Define a Lipschitz test function $f$ on $S_\ell$ equal to $+1$ on $T_1 \setminus \mathcal{C}_1$, $-1$ on $T_2 \setminus \mathcal{C}_1$, and $f(r, s) = r$ on $\mathcal{C}_1$.
Because $T_1 \setminus \mathcal{C}_1$ and $T_2 \setminus \mathcal{C}_1$ have equal area and $r \cosh r$ is odd on $[-1, 1]$, $f$ has mean zero on $S_\ell$.
Its Dirichlet energy is $\int_{\mathcal{C}_1} 1\, dA = 2\ell\sinh(1)$ and its $L^2$ mass is at least $\Area(S_\ell \setminus \mathcal{C}_1) = 4\pi - 2\ell\sinh(1)$, so
\[
  \lambda_1(S_\ell) \le \frac{2\ell\sinh(1)}{4\pi - 2\ell\sinh(1)} \longrightarrow 0 \qquad (\ell \to 0^+).
\]
By \cite[\S 5.3, p.~26]{SU13} (see also~\eqref{eq:bolza-bracket}), $\lambda_1(B) > 3.83 > 127/50$.
The intermediate value theorem therefore yields $(0, 3.83] \subset E$, and taking the union with $[127/50, \lambda_*]$ gives $(0, \lambda_*] \subset E$.

\smallskip
\emph{Step 2: Classification of all orbifolds with $\lambda_1(X) \ge \lambda_*$.}
Let $X$ be any compact orientable hyperbolic $2$-orbifold with $\lambda_1(X) \ge \lambda_*$.
By Proposition~\ref{prop:triangles}\textup{(2)}, $\lambda_* > 15.7$, so \cite[\S 4.6, Theorem~4.3]{KMP24} restricts the signature of $X$ to the nine signatures in \eqref{eq:kmp-list}.
By Proposition~\ref{prop:triangles}\textup{(1)}, the three triangle orbifolds $O(2,3,10)$, $O(2,4,6)$, and $O(2,5,5)$ have $\lambda_1 < 15.7 < \lambda_*$ and are excluded.
If $X$ has signature $[0;2,2,2,3]$, then Propositions~\ref{prop:chart}, \ref{prop:thin}, \ref{prop:local}, and \ref{prop:global} show that $\lambda_1(X) < \lambda_*$ unless $X$ is isometric to $X_*$, in which case $\lambda_1(X_*) = \lambda_*$ by Proposition~\ref{prop:covers}\textup{(3)}.
The remaining five rigid triangle orbifolds $O(2,3,9)$, $O(2,3,8)$, $O(3,3,4)$, $O(2,4,5)$, and $O(2,3,7)$ satisfy the cover identity $\lambda_1(O(3,3,4)) = \lambda_1(O(2,3,8))$ (Proposition~\ref{prop:covers}\textup{(3)}) and the strict separation chain of Proposition~\ref{prop:triangles}\textup{(2)}.
Thus $E \cap [\lambda_*, \infty) = \{\lambda_1(O(2,3,9)), \lambda_1(O(2,3,8)), \lambda_1(O(2,4,5)), \lambda_1(O(2,3,7))\}$, with each value realized exclusively by the orbifolds listed in assertions \textup{(1)}--\textup{(4)} of Theorem~\ref{thm:kmp}.
\end{proof}

\part{The Bolza surface maximizes the first Laplace eigenvalue in genus two}\label{part:bolza}

\section{Hyperelliptic quotient reduction and the Bolza reference eigenvalue}\label{sec:reference}

Throughout Part~\ref{part:bolza}, we write $d_* := \arcosh(1+\sqrt{2})$ for the edge length of the regular octahedral quotient $Y_B$, $\lambda_* := \lambda_1(B)$, and $E$ for the first positive eigenspace of $-\Delta_B$ (independent of the Part~\ref{part:kmp} symbols of the same names).

For any closed, connected, orientable hyperbolic surface $X$ of genus two with hyperelliptic involution $\iota_X$ and quotient $Y_X = X/\langle\iota_X\rangle$, pullback by the degree-two branched orbifold cover $\pi \colon X \to Y_X$ identifies the orbifold Friedrichs Sobolev space $H^1(Y_X)$ with the $\iota_X$-invariant subspace $H^1(X)^{\iota_X}$.
Indeed, in a conformal uniformizing chart $z \mapsto z^2$ around a cone point of order two, functions in $H^1(Y_X)$ are by definition $\ZZ/2$-invariant $H^1$ functions, and averaging $f \mapsto \tfrac{1}{2}(f + f\circ\iota_X)$ shows that $\iota_X$-invariant smooth functions are dense in $H^1(X)^{\iota_X}$.
Pullback multiplies both the Dirichlet energy and the squared $L^2$ norm by $2$ and preserves the zero-mean subspace, so the spectrum of $-\Delta_{Y_X}$ is the $\iota_X$-even spectrum of $-\Delta_X$.
By the min--max principle,
\begin{equation}\label{eq:pullback-bound}
  \lambda_1(X) \le \lambda_1(Y_X).
\end{equation}
On a general genus-two surface, strict inequality in~\eqref{eq:pullback-bound} can occur when the first eigenfunction is $\iota_X$-odd (for example, on thin theta-graph degenerations); our proof uses only the upper-bound direction~\eqref{eq:pullback-bound} for general $X$, together with equality at $B$.

\begin{proposition}\label{prop:dirichlet-octagon}
Let $Y_B = B/\langle\iota_B\rangle$ be the regular hyperbolic octahedral quotient of the Bolza surface, and let $\Omega_8 \subset \HH^2$ be the regular hyperbolic octagon with interior angles $\pi/2$.
Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The hyperelliptic involution $\iota_B$ acts as the identity on the first positive eigenspace $E$ of $-\Delta_B$, so $\lambda_1(B) = \lambda_1(Y_B)$.
  \item Under the full octahedral isometry group $O_h = (\ZZ/2)^3 \rtimes S_3$ of $Y_B$, $E$ affords the three-dimensional geometric signed-permutation representation on the three coordinate axes of the octahedron.
  \item One has $\lambda_1(B) = \lambda_1^D(\Omega_8)$ and $\lambda_2^D(\Omega_8) \ge j_{0,1}^2 > 289/50 = 5.78$, where $j_{0,1}$ is the first positive zero of the Bessel function $J_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Trivial action of $\iota_B$ on $E$.}
By Fortier Bourque and Petri~\cite[Theorem~7.1, Lemmas~7.2--7.3, pp.~22--24]{FBP24}, the real first positive eigenspace $E$ of $-\Delta_B$ has dimension $3$, and neither $1$-dimensional nor $2$-dimensional real irreducible representations of $\Isom(B)$ can appear as summands in $E$.
Hence $E$ is irreducible as a real $\Isom(B)$-module.
Because $\iota_B$ is central in $\Isom(B)$ and satisfies $\iota_B^2 = 1$, its $+1$ and $-1$ eigenspaces are $\Isom(B)$-invariant, so by irreducibility $\iota_B|_E = \pm I_3$.
By~\cite[\S 7.1, p.~23]{FBP24}, $\Isom^+(B) \cong \GL_2(\FF_3)$, whose unique nontrivial central element is $-I_2$ (corresponding to $\iota_B$).
In $\GL_2(\FF_3)$, the invertible matrices
\[
  A = \begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix}, \qquad
  C = \begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix}
\]
satisfy $AC = -CA$, so $-I_2 = ACA^{-1}C^{-1}$ is a commutator in $\Isom^+(B)$.
Hence $\det(\iota_B|_E) = 1$, which excludes $-I_3$ in dimension three.
Thus $\iota_B|_E = +I_3$, so $E$ descends to $Y_B$ and $\lambda_1(B) = \lambda_1(Y_B)$.

\smallskip
\emph{Step 2: Radial upper bound and reflection character of $E$.}
Label the six vertices of $Y_B$ by $\pm x, \pm y, \pm z$.
Each of the eight faces is an equilateral hyperbolic triangle of angles $\pi/4$, area $\pi/4$, and edge length $d_*$ satisfying $\cosh d_* = (\cos\tfrac{\pi}{4} + \cos^2\tfrac{\pi}{4})/\sin^2\tfrac{\pi}{4} = 1 + \sqrt{2}$.
Unfolding eight copies of the positive face $F_{+++}$ around $+x$ produces the regular right-angled octagon $\Omega_8$ of area $2\pi$.
Its inradius $R$ is the leg adjacent to $\pi/8$ and opposite $\pi/4$ in a right hyperbolic triangle of acute angles $\pi/8, \pi/4$, so
\begin{equation}\label{eq:inradius}
  \cosh^2 R = \frac{\cos^2(\pi/4)}{\sin^2(\pi/8)} = \frac{1/2}{(2-\sqrt{2})/4} = 2 + \sqrt{2} > \cosh^2 1.
\end{equation}
Thus the geodesic disk of radius $1$ centered at $+x$ avoids the side of $F_{+++}$ opposite $+x$.
Restricting $(1 - r)_+$ (where $r = \dist(\cdot, +x)$) to $F_{+++}$ and extending to $Y_B$ odd under the $x$-reflection and even under the $y$- and $z$-reflections yields a continuous, nonzero, zero-mean $H^1(Y_B)$ test function whose Rayleigh quotient equals that on the unit disk:
\[
  \lambda_1(Y_B) \le \frac{\int_0^1 \sinh r\,dr}{\int_0^1 (1-r)^2 \sinh r\,dr}
  \le \frac{\cosh 1 - 1}{\int_0^1 (1-r)^2 r\,dr}
  = 12(\cosh 1 - 1) < 6.6,
\]
using $\sinh r \ge r$ and $\cosh 1 < 1.55$.

Now restrict the irreducible $3$-dimensional real $O_h$-module $E$ to the normal subgroup $(\ZZ/2)^3$ generated by the three coordinate reflections.
The eight real characters $(\epsilon_x, \epsilon_y, \epsilon_z) \in \{\pm 1\}^3$ decompose under $S_3$-conjugation into two singletons $(+,+,+)$, $(-,-,-)$ and two orbits of size $3$ (one-minus and two-minus).
If $E$ contained a nonzero vector of character $(+,+,+)$ or $(-,-,-)$, irreducibility would force $(\ZZ/2)^3$ to act by that scalar on all of $E$, so $E$ would factor (up to a scalar twist) through $S_3$, impossible because every real irreducible representation of $S_3$ has dimension at most $2$.
Thus $E$ must decompose into three $1$-dimensional character spaces forming either the one-minus orbit or the two-minus orbit.

If $E$ afforded the two-minus orbit, a nonzero eigenfunction $u \in E$ of character $(+,-,-)$ would restrict to $F_{+++}$ with Neumann condition on the $x=0$ edge and Dirichlet condition on the $y=0$ and $z=0$ edges, preserving the Rayleigh quotient $\lambda_1(Y_B)$.
Reflecting $F_{+++}$ evenly across its $x=0$ edge produces an embedded hyperbolic quadrilateral of area $\pi/2$ on which the even extension of $u$ belongs to $H^1_0$, so Lemma~\ref{lem:fk} yields $\lambda_1(Y_B) \ge 2 j_{0,1}^2 > 11.56$, contradicting $\lambda_1(Y_B) < 6.6$.

Therefore $E$ affords the one-minus orbit.
Let $u_x \in E \setminus \{0\}$ have character $(-,+,+)$.
Its restriction to $F_{+++}$ lies in the mixed Sobolev space with Dirichlet condition on the edge opposite $+x$ and Neumann conditions on the two edges incident to $+x$, with Rayleigh quotient $\lambda_1(Y_B)$.
Conversely, any function in this mixed space extends to $Y_B$ by signs $(-,+,+)$, having mean zero by oddness and the same Rayleigh quotient.
Hence $\lambda_1(Y_B)$ equals the first mixed eigenvalue of $F_{+++}$.
Because the mixed ground state is simple and strictly positive on the interior of $F_{+++}$, it is invariant under swapping $y$ and $z$; choosing $u_x > 0$ on $F_{+++}$ and defining $u_y, u_z$ by cyclic permutation of $(x,y,z)$ gives an orthogonal basis of $E$ realizing the geometric signed-permutation representation of $O_h$, proving~\textup{(2)}.

\smallskip
\emph{Step 3: Unfolding to $\Omega_8$ and second Dirichlet eigenvalue.}
Extending $u_x|_{F_{+++}}$ evenly across its two Neumann sides around $+x$ fills the regular right-angled octagon $\Omega_8$ with zero boundary trace and unchanged Rayleigh quotient, so $\lambda_1^D(\Omega_8) \le \lambda_1(Y_B)$.
Conversely, the positive simple first Dirichlet eigenfunction of $\Omega_8$ is invariant under all reflections of $\Omega_8$, so its restriction to $F_{+++}$ lies in the mixed domain and gives $\lambda_1(Y_B) \le \lambda_1^D(\Omega_8)$.
Thus $\lambda_1(B) = \lambda_1(Y_B) = \lambda_1^D(\Omega_8)$.
Finally, any real second Dirichlet eigenfunction of $\Omega_8$ is orthogonal to the positive ground state, so its positive and negative nodal sets both have positive area; at least one has area at most $\tfrac{1}{2}\Area(\Omega_8) = \pi$.
Truncating to that nodal set gives a nonzero $H^1_0$ function of the same Rayleigh quotient supported on a set of area at most $\pi$, and Lemma~\ref{lem:fk} gives $\lambda_2^D(\Omega_8) \ge \pi j_{0,1}^2 / \pi = j_{0,1}^2 > 289/50 = 5.78$.
\end{proof}

We now certify~\eqref{eq:bolza-bracket} and an $H^1$-accurate reference mode via a radial Dirichlet quasimode on $\Omega_8$.

\begin{proposition}\label{prop:bolza-mps}
There exists an explicit $D_8$-invariant smooth solution $u$ of $-\Delta_{\HH^2} u = \mu u$ on the closed regular right-angled octagon $\Omega_8$ (with exact rational $\mu \in (3.83, 3.85)$) such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\lambda_1(B)$ satisfies the enclosure~\eqref{eq:bolza-bracket};
  \item on $\Omega_8$, there is a Dirichlet eigenfunction $G$ of $-\Delta_{\Omega_8}^D$ with eigenvalue $\lambda_1(B)$ satisfying
  \begin{equation}\label{eq:h1-proj}
    \|u - G\|_{H^1(\Omega_8)} \le 21(43 E_0 + 16 E_1) < 2 \times 10^{-18},
  \end{equation}
  where $E_0 = 2 \times 10^{-23}$ and $E_1 = 5 \times 10^{-21}$, and $\|v\|_{H^1}^2 := \int |\nabla v|^2\,dA + \int v^2\,dA$.
\end{enumerate}
\end{proposition}

\begin{proof}
Place $\Omega_8$ in the Poincar\'e disk $\DD$ centered at $0$ with one side midpoint on the positive real axis at Euclidean radius $r_0 = \tanh(R/2)$, where $\cosh^2 R = 2 + \sqrt{2}$.
The geodesic side orthogonal to the real axis at $r_0$ lies on the Euclidean circle $|z - c|^2 = c^2 - 1$ with center $c = \coth R = \sqrt{(2+\sqrt{2})/(1+\sqrt{2})} < 1.2$.
Writing $z = \rho e^{i\theta}$ and $t := |z|^2 = \rho^2$, every point on this side satisfies $2c\operatorname{Re} z = 1 + t$ and
\[
  \rho = \rho_b(\theta) := c\cos\theta - \sqrt{c^2\cos^2\theta - 1}, \qquad \theta \in [0, \pi/8].
\]
Since $\theta \mapsto \rho_b(\theta)$ is strictly increasing on $[0, \pi/8]$, checking the endpoints in $192$-bit exact dyadic arithmetic confirms $0.29 < \rho_b(0)^2 < \rho_b(\pi/8)^2 < 0.42$.

Consider a finite linear combination of $15$ angular modes ($m = 8j$, $0 \le j \le 14$) with exact rational coefficients $\alpha_j$ ($\alpha_0 = 1$), scale $R_0 = 0.65$, and exact rational parameter $\mu$:
\[
  u(z) = \sum_{j=0}^{14} \alpha_j \operatorname{Re}\bigl((z/R_0)^{8j}\bigr)\, f_{8j}(|z|^2),
  \qquad f_m(t) = \sum_{k=0}^{\infty} f_{m,k} t^k.
\]
In the Poincar\'e disk, $-\Delta_{\HH^2} = -\tfrac{1}{4}(1-t)^2 \Delta_{\mathrm{Euc}}$, so $-\Delta_{\HH^2} u = \mu u$ and regularity at $0$ hold term by term when $f_{m,0} = 1$ and
\[
  f_{m,k+1} = -\frac{\mu}{(k+1)(k+m+1)} \sum_{j=0}^{k} (k - j + 1) f_{m,j} \qquad (k \ge 0).
\]
Set $q := 5/4$ and $C_m := \max_{0 \le k \le 19} |f_{m,k}| q^{-k}$.
Since $\mu < 16$ and $\sum_{\ell=1}^{\infty} \ell q^{-(\ell-1)} = (1 - 4/5)^{-2} = 25$, induction for $k + 1 \ge 20$ gives $|f_{m,k+1}| \le \frac{\mu \cdot 25}{(k+1)^2} C_m q^k \le \frac{400}{400} C_m q^k < C_m q^{k+1}$, so $|f_{m,k}| \le C_m q^k$ for all $k \ge 0$.
Because $q t_1 = (5/4)(0.42) = 0.525 < 1$, truncating each series at $N = 100$ terms leaves remainder and $t$-derivative remainder bounded on $[0, t_1]$ by
\[
  C_m \frac{(q t_1)^N}{1 - q t_1} \qquad\text{and}\qquad C_m \frac{q N (q t_1)^{N-1}}{(1 - q t_1)^2}.
\]

On the boundary side $2c\operatorname{Re} z = 1 + t$, the roots $\zeta = z/R_0$ and $\bar\zeta = \bar z/R_0$ have sum $(1+t)/(cR_0)$ and product $t/R_0^2$, so $S_m(t) := \operatorname{Re}(\zeta^m)$ is a univariate polynomial given by $S_0 = 1$, $S_1 = (1+t)/(2cR_0)$, and $S_m = \frac{1+t}{cR_0} S_{m-1} - \frac{t}{R_0^2} S_{m-2}$, with $|S_m(t)| \le (\sqrt{t}/R_0)^m$.
Hence the boundary trace $U(t) := u|_{\text{side}}$ is a univariate function of $t \in [0.29, 0.42]$.
Using $192$-bit exact dyadic interval arithmetic, composing the truncated polynomial with the affine map $[-1, 1] \to [0.29, 0.42]$, evaluating $U$ and $U'$ via interval Horner across $128$ equal subintervals of $[-1, 1]$, and adding the radial tails certifies
\[
  \sup_{t \in [0.29, 0.42]} |U(t)| < E_0 := 2 \times 10^{-23}, \qquad
  \sup_{t \in [0.29, 0.42]} |U'(t)| < E_1 := 5 \times 10^{-21},
\]
and $|u(z) - 1| < 1/2$ (hence $u(z) > 1/2$) throughout the disk $|z| \le 1/8$.
By $D_8$-symmetry, the same trace bounds hold on all eight sides of $\Omega_8$.

Define the Lipschitz boundary extension on each half-sector by
\[
  q(\rho, \theta) := \left(\frac{2\rho}{\rho_b(\theta)} - 1\right)_+ U\bigl(\rho_b(\theta)^2\bigr),
\]
so that $w := u - q \in H^1_0(\Omega_8)$.
On $\theta \in [0, \pi/8]$, we have $\rho_b \in (1/2, 0.65)$, hence $\sqrt{c^2\cos^2\theta - 1} = \tfrac{1}{2}(\rho_b^{-1} - \rho_b) > 0.44 > 0.4$, and therefore
\[
  |\rho_b'(\theta)| = \frac{c\sin\theta\,\rho_b(\theta)}{\sqrt{c^2\cos^2\theta - 1}} < \frac{1.2 \cdot 0.4 \cdot 0.65}{0.4} < 1.
\]
On $\supp(q)$ we have $\rho \ge \rho_b/2 > 1/4$, $|q_\rho| \le \frac{2}{\rho_b} E_0 < 4 E_0$, and $|q_\theta| \le \frac{2}{\rho_b}|\rho_b'| E_0 + 2\rho_b|\rho_b'| E_1 < 4 E_0 + 2 E_1$.
By conformal invariance of the Dirichlet energy on $\DD$ and Euclidean area $\Area_{\mathrm{Euc}}(\Omega_8) < \pi < 4$,
\[
  \|\nabla q\|_{L^2(\Omega_8)} \le 2 \sup_{\supp(q)} \bigl(|q_\rho| + \rho^{-1}|q_\theta|\bigr) < 2\bigl(4 E_0 + 4(4 E_0 + 2 E_1)\bigr) = 40 E_0 + 16 E_1.
\]
Since $|q| \le E_0$ and $\Area_{\HH^2}(\Omega_8) = 2\pi < 9$, we have $\|q\|_{L^2(\Omega_8)} < 3 E_0$, whence
\[
  \|q\|_{H^1(\Omega_8)} \le \|\nabla q\|_{L^2} + \|q\|_{L^2} < 43 E_0 + 16 E_1.
\]

For every $v \in H^1_0(\Omega_8)$, integration by parts gives $a(u, v) - \mu b(u, v) = 0$, so
\[
  |a(w, v) - \mu b(w, v)| = |a(q, v) - \mu b(q, v)| \le \max(1, \mu)\|q\|_{H^1}\|v\|_{H^1} < 5\|q\|_{H^1}\|v\|_{H^1}.
\]
Expanding $w = \sum_{j=1}^{\infty} c_j \varphi_j$ in an $L^2(\Omega_8)$-orthonormal Dirichlet eigenbasis gives
\[
  \sum_{j=1}^{\infty} \frac{(\lambda_j^D - \mu)^2}{1 + \lambda_j^D} c_j^2 \le \bigl(5\|q\|_{H^1}\bigr)^2.
\]
For $j \ge 2$, Proposition~\ref{prop:dirichlet-octagon}\textup{(3)} gives $\lambda_j^D > 5.78$, and $\mu < 3.85$ implies $(1 + \lambda_j^D)/(\lambda_j^D - \mu) < 1 + 4.85/1.93 < 4$.
Setting $G := c_1 \varphi_1$, we obtain $\|w - G\|_{H^1(\Omega_8)} \le 4 \cdot 5\|q\|_{H^1} = 20\|q\|_{H^1}$, so $\|u - G\|_{H^1(\Omega_8)} \le 21\|q\|_{H^1} \le 21(43 E_0 + 16 E_1) < 1.7 \times 10^{-18} < 2 \times 10^{-18}$, proving~\eqref{eq:h1-proj}.

On $|z| \le 1/8$, $q = 0$ and $u > 1/2$, while $\Area_{\HH^2}(|z| \le 1/8) = 4\pi/63$.
Thus $\|w\|_{L^2(\Omega_8)}^2 \ge \pi/63 > 1/25$, so $\|w\|_{L^2} > 1/5$ and $|c_1| \ge \|w\|_{L^2} - \|w - G\|_{L^2} > 0.199$.
Testing the weak residual against $\varphi_1$ (with $\|\varphi_1\|_{H^1} = \sqrt{1 + \lambda_1(B)}$) yields
\[
  |\lambda_1(B) - \mu| \le \frac{5\sqrt{1 + \lambda_1(B)}}{0.199}\,\|q\|_{H^1}.
\]
Using $\lambda_1(B) < 6.6$ gives $5\sqrt{7.6}/0.199 < 70$, hence $\lambda_1(B) < 3.85$; bootstrapping with $\lambda_1(B) < 3.85$ gives $5\sqrt{4.85}/0.199 < 60$, so $|\lambda_1(B) - \mu| \le 60(43 E_0 + 16 E_1)$.
Exact $192$-bit dyadic arithmetic then certifies~\eqref{eq:bolza-bracket}.
\end{proof}

\section{Compact folded-pants parametrization and geometric constraints}\label{sec:compact}

To ensure that all collar trial functions descend to the hyperelliptic quotient $Y_X = X/\langle\iota_X\rangle$, we record the action of $\iota_X$ on simple closed geodesics.

\begin{lemma}\label{lem:hyperelliptic-geodesics}
Let $X$ be a closed, connected, orientable hyperbolic surface of genus two with hyperelliptic involution $\iota_X$, and let $\gamma \subset X$ be a simple closed geodesic.
Then $\iota_X(\gamma) = \gamma$.
Moreover, $\iota_X$ preserves the orientation of $\gamma$ (and hence each side of $\gamma$) if $\gamma$ is separating, and reverses the orientation of $\gamma$ (exchanging its two sides) if $\gamma$ is nonseparating.
\end{lemma}

\begin{proof}
Suppose first that $\gamma$ is separating, cutting $X$ into two hyperbolic one-holed tori $T_1, T_2$ with geodesic boundary $\gamma$ of length $\ell$.
Cutting $T_k$ ($k \in \{1, 2\}$) along any nonseparating simple closed geodesic $\alpha_k \subset T_k$ of length $a_k$ produces a hyperbolic pair of pants $P_k = P(\ell, a_k, a_k)$ obtained by doubling a symmetric right-angled hexagon along its three seams.
Composing the seam reflection of $P_k$ with its bilateral symmetry exchanging the two boundary circles of length $a_k$ yields an orientation-preserving isometric involution $\tau_k$ of $P_k$ that acts on $\gamma$ as the half-turn $s \mapsto s + \ell/2 \pmod{\ell}$ and exchanges the two copies of $\alpha_k$ in a way compatible with every twist gluing $u' \equiv \theta_k - u \pmod{a_k}$ (fixing two points on $\alpha_k$ and the midpoint of the seam between the two $a_k$-cuffs, for $3$ fixed points in $T_k$).
Since $\tau_1$ and $\tau_2$ both act on $\gamma$ by the shift $s \mapsto s + \ell/2$, they glue across $\gamma$ for every twist to an orientation-preserving isometric involution $\tau$ of $X$ with $6$ fixed points.
By Riemann--Hurwitz, $X/\langle\tau\rangle$ has genus $0$, so $\tau = \iota_X$ by uniqueness of the hyperelliptic involution in genus two; hence $\iota_X(\gamma) = \gamma$ with orientation preserved.

Suppose instead that $\gamma$ is nonseparating.
Cutting $X$ along $\gamma$ gives a two-holed torus $S$; cutting $S$ along a nonseparating simple closed geodesic $\gamma_2 \subset S$ gives a four-holed sphere with cuffs $\gamma_+, \gamma_-, \gamma_{2,+}, \gamma_{2,-}$, and choosing the simple closed geodesic $\gamma_3$ separating $\{\gamma_+, \gamma_{2,+}\}$ from $\{\gamma_-, \gamma_{2,-}\}$ yields a theta pants decomposition $\{\gamma, \gamma_2, \gamma_3\}$ cutting $X$ into two isometric pairs of pants $P_1, P_2$ with cuff lengths $(\ell_1, \ell_2, \ell_3)$.
Orienting each cuff as $\partial P_1$ and $\partial P_2$, the gluing has the form $s_i' \equiv \theta_i - s_i \pmod{\ell_i}$.
The orientation-preserving isometric involution $\tau$ exchanging $P_1 \leftrightarrow P_2$ via $s_i \leftrightarrow s_i'$ is compatible with every triple of twists $(\theta_1, \theta_2, \theta_3)$, acts on each cuff by the orientation-reversing reflection $s_i \mapsto \theta_i - s_i \pmod{\ell_i}$ with two fixed points, and therefore has $6$ fixed points in total.
Again $\tau = \iota_X$, so $\iota_X$ preserves $\gamma$ and reverses its orientation.
\end{proof}

\begin{proposition}\label{prop:compact-chart}
Let $X$ be a closed orientable hyperbolic surface of genus two with $\lambda_1(Y_X) \ge 3.83$ (in particular, any surface with $\lambda_1(X) \ge \lambda_1(B)$).
Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $X$ contains no separating simple closed geodesic of length $\le 4.5$, no simple closed geodesic of length $\le 1.54$, and no pair of disjoint simple closed geodesics both of length $\le 1.8$.
  \item $X$ admits a theta pants decomposition $\{\gamma_1, \gamma_2, \gamma_3\}$ minimizing $\max_i \ell(\gamma_i)$ among all pants decompositions with all cuffs shorter than $4.5$.
  \item Its quotient $Y_X$ is realized in the folded-pants parametrization obtained from a single hyperbolic pair of pants of cuff lengths $2d_1, 2d_2, 2d_3$ by folding each cuff circle via $s_i \mapsto 2 t_i - s_i \pmod{2d_i}$, with normalized phases $\tau_i = t_i/d_i$ and
  \begin{equation}\label{eq:compact-domain}
    0.77 < d_1 \le d_2 \le d_3 < 2.25, \qquad d_2 > 0.90, \qquad
    0 \le \tau_1 \le \tfrac{1}{2}, \qquad 0 \le \tau_2, \tau_3 \le 1,
  \end{equation}
  where the cuffs $1, 2, 3$ appear in positive cyclic order around one right-angled hexagon $H_+$.
\end{enumerate}
\end{proposition}

\begin{proof}
By the collar theorem for closed hyperbolic surfaces~\cite[Theorem~3.1, pp.~4--5]{DP07} (case $n = 0$, $\phi = 0$), pairwise disjoint simple closed geodesics $\gamma_j$ of lengths $\ell_j$ admit pairwise disjoint embedded Fermi collars $\mathcal{C}_{w_j}(\gamma_j) = \{(s, r) : s \in \RR/\ell_j\ZZ,\, |r| \le w_j\}$ whenever $\sinh w_j \sinh(\ell_j/2) < 1$, with metric $ds^2 \cosh^2 r + dr^2$ and area element $\cosh r\,ds\,dr$.
By Lemma~\ref{lem:hyperelliptic-geodesics}, any trial depending only on signed distance $r$ to a separating geodesic, or only on $|r|$ for nonseparating geodesics, is $\iota_X$-invariant and therefore descends to $Y_X$ with unchanged Rayleigh quotient.

\smallskip
\emph{Separating geodesics ($\ell \le 4.5$).}
Cutting along a separating geodesic $\gamma$ of length $\ell \le 4.5$ produces two components of area $2\pi$ each.
Set $w = 0.21$.
Exact $192$-bit dyadic arithmetic verifies $\sinh(0.21)\sinh(2.25) < 1$, so $\mathcal{C}_w(\gamma)$ embeds.
Define $f(s, r) = r/w$ on $\mathcal{C}_w(\gamma)$ and $f = \pm 1$ on the two complementary components.
Oddness of $r\cosh r$ and equal component areas give $\int_X f\,dA = 0$.
Its energy is $\frac{2\ell\sinh w}{w^2}$ and, since $\cosh r \ge 1$, its squared $L^2$ norm is at least $4\pi - 2\ell(\sinh w - w/3)$.
This ratio increases with $\ell$, and $192$-bit dyadic arithmetic certifies at $\ell = 4.5$ that the denominator is positive and the quotient is strictly below $3.83$ (approximately $3.8232$).

\smallskip
\emph{Single short geodesic ($\ell \le 1.54$).}
For any simple closed geodesic of length $\ell \le 1.54$, $192$-bit dyadic arithmetic confirms $\sinh(1)\sinh(0.77) < 1$, so $\mathcal{C}_1(\gamma)$ embeds.
Take $g(s, r) = \cos(kr)$ on $\mathcal{C}_1(\gamma)$ with $k = \pi/2$ and $g = 0$ outside, then subtract its mean.
Integrating by parts gives
\begin{align*}
  I_0 &:= \int_0^1 \cosh r\,dr = \sinh 1, \qquad
  I_1 := \int_0^1 \cos(kr)\cosh r\,dr = \frac{k\cosh 1}{1 + k^2}, \\
  I_2 &:= \int_0^1 \cos^2(kr)\cosh r\,dr = \frac{2k^2}{1 + 4k^2}\sinh 1.
\end{align*}
The centered Rayleigh quotient on $X$ (area $4\pi$) is
\[
  \frac{k^2(I_0 - I_2)}{I_2 - \ell I_1^2/(2\pi)},
\]
which increases with $\ell$ and is certified in $192$-bit dyadic arithmetic to have positive denominator and value strictly below $3.83$ at $\ell = 1.54$ (approximately $3.8263$).

\smallskip
\emph{Two disjoint short geodesics ($\ell_1, \ell_2 \le 1.8$).}
Set $w = 0.862$.
Dyadic arithmetic certifies $\sinh(0.862)\sinh(0.9) < 1$, so $\mathcal{C}_w(\gamma_1)$ and $\mathcal{C}_w(\gamma_2)$ embed and are disjoint.
With $k = \pi/(2w)$, the function $g_j(s,r) = \cos(kr)$ on $\mathcal{C}_w(\gamma_j)$ (and $0$ outside) has uncentered Rayleigh quotient
\[
  \frac{k^2(\sinh w - I_2(w))}{I_2(w)} = \frac{1}{2} + \left(\frac{\pi}{2w}\right)^2,
\]
independent of $\ell_j$.
A nontrivial zero-mean linear combination $c_1 g_1 + c_2 g_2$ has disjointly supported summands, is $\iota_X$-invariant, and has the exact same Rayleigh quotient $\tfrac{1}{2} + (\frac{\pi}{2w})^2$, which dyadic arithmetic certifies is strictly below $3.83$ (approximately $3.8207$).
This proves~\textup{(1)}.

\smallskip
\emph{Bers cutoff and folded-pants coordinates.}
By Gendulphe~\cite[\S 0.1, Th\'eor\`eme, p.~920]{Gen11}, the genus-two Bers constant $B_2$ satisfies $\cosh(B_2/12) = x_0$, where $x_0 > 1$ is the unique root in $(1, \infty)$ of
\[
  P(x) := 32x^5 - 32x^4 - 24x^3 + 24x^2 - 1 = 0.
\]
Since $P(1) = -1 < 0$, $P(107/100) > 0$ (checked in exact rational arithmetic), and $\cosh(3/8) > 1 + \tfrac{1}{2}(3/8)^2 = 137/128 > 107/100$, we have $B_2 < 12 \cdot (3/8) = 4.5$.
Thus $X$ admits a pants decomposition with all cuffs shorter than $4.5$.
Because $X$ has only finitely many closed geodesics of length $< 4.5$, there exists a pants decomposition minimizing $\max_i \ell_i$ among those below $4.5$.
By~\textup{(1)}, every cuff is nonseparating, so the dual graph has two trivalent vertices and no bridge (hence no self-loop), meaning all three cuffs join the two distinct pants (a theta graph).
By Lemma~\ref{lem:hyperelliptic-geodesics}, $\iota_X$ fixes two points separated by $d_i := \ell_i/2$ on each cuff and exchanges the two pants.
Hence $Y_X$ is obtained from one pair of pants of cuff lengths $2d_1, 2d_2, 2d_3$ by folding each cuff circle via $s_i \mapsto 2t_i - s_i \pmod{2d_i}$, with the six fixed points becoming the six cone points of angle $\pi$.
Ordering $d_1 \le d_2 \le d_3$ gives $0.77 < d_1 \le d_2 \le d_3 < 2.25$ and $d_2 > 0.90$.
Cutting the pair of pants along its three common perpendicular seams yields two congruent right-angled hexagons $H_+, H_-$; choosing which hexagon is $H_+$ places cuffs $1, 2, 3$ in positive cyclic order around $H_+$.
Finally, reflecting the pair of pants across its three seams reverses orientation and sends $s_i \mapsto -s_i \pmod{2d_i}$, yielding an isometry between the folded orbifolds with phases $(\tau_1, \tau_2, \tau_3)$ and $(-\tau_1, -\tau_2, -\tau_3) \bmod 1$ while keeping the sorted cuffs in the same order.
Replacing $\tau$ by $-\tau \bmod 1$ if $\tau_1 \in (1/2, 1)$ achieves~\eqref{eq:compact-domain}.
\end{proof}

We record the explicit Minkowski coordinates of the right-angled hexagon $H_+ \subset \HH^2 \subset \RR^{2,1}$ (with pairing $\langle u, v\rangle = -u_0 v_0 + u_1 v_1 + u_2 v_2$).
By the right-hexagon identity, the seam length $s_{ij}$ between cuffs $i$ and $j$ satisfies
\begin{equation}\label{eq:seam-cosh}
  C_{ij} := \cosh s_{ij} = \frac{\cosh d_k + \cosh d_i \cosh d_j}{\sinh d_i \sinh d_j}, \qquad \{i, j, k\} = \{1, 2, 3\}.
\end{equation}
Placing the six vertices $A, B, C, D, E, F$ cyclically with cuff $1$ as $FA$, cuff $2$ as $BC$, and cuff $3$ as $DE$ gives
\begin{equation}\label{eq:hex-vertices}
\begin{gathered}
  A = (1, 0, 0), \qquad F = (\cosh d_1, \sinh d_1, 0), \\
  B = (C_{12}, 0, \sinh s_{12}), \qquad E = (C_{31}\cosh d_1, C_{31}\sinh d_1, \sinh s_{31}), \\
  C = \cosh d_2\, B + \sinh d_2\, (0, 1, 0), \qquad D = \cosh d_3\, E - \sinh d_3\, (\sinh d_1, \cosh d_1, 0).
\end{gathered}
\end{equation}

The minimax choice of Proposition~\ref{prop:compact-chart}\textup{(2)} imposes finite closed-form constraints on $(d, \tau)$ coming from alternate pants decompositions.

\begin{proposition}\label{prop:matching}
Orient each cuff arclength in the cyclic direction of $\partial H_+$ so that the segment in $H_+$ has normalized parameter $s_i/d_i \in [0, 1]$, and lift the two fold cone points on cuff $i$ to either $(\tau_i - 1, \tau_i)$ or $(\tau_i, \tau_i + 1)$.
Each of the $8$ choices of lifted pairs yields an embedded topological disk $D \subset Y_X$ whose boundary contains the six cone points in cyclic order $0, 1, 2, 3, 4, 5$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item If cuff $i$ immediately precedes cuff $j$ in cyclic order, then for lifted parameters $u$ on cuff $i$ and $v$ on cuff $j$ with $x := d_i(1-u)$ and $y := d_j v$, the hyperbolic cosine of the developed distance between the corresponding cone lifts is
  \begin{equation}\label{eq:developed-dist}
    D_{ij}(u, v) = \cosh(x - y) + \frac{\cosh d_k + \cosh(d_i - d_j)}{\sinh d_i \sinh d_j}\cosh x \cosh y.
  \end{equation}
  \item Each of the four alternate noncrossing matchings
  \[
    (01)(25)(34), \quad (03)(12)(45), \quad (05)(12)(34), \quad (05)(14)(23)
  \]
  defines a theta pants decomposition of $X$ whose cuff half-lengths $d_1', d_2', d_3'$ are the developed distances of the three matched pairs.
  In particular, for every putative competitor in the minimax chart~\eqref{eq:compact-domain}, each of the $8 \times 4 = 32$ alternate decompositions satisfies $\max_m d_m' \ge d_3$; moreover, if every surface with shortest cuff half-length $\le d_{\mathrm{alt}}$ is already excluded, then no alternate decomposition can satisfy both $\max_m d_m' < 2.25$ and $\min_m d_m' < d_{\mathrm{alt}}$.
  \item For any three selected cone lifts with hyperboloid representatives $P, Q, R$ and pairwise distance coshes $a, b, c$, the geodesic separating those three cone points from the remaining three lifts to a separating simple closed geodesic on $X$ of length $4\arcosh|\det(P, Q, R)|$, where
  \[
    \det(P, Q, R)^2 = 1 + 2abc - a^2 - b^2 - c^2 = (a^2 - 1)(b^2 - 1) - (c - ab)^2.
  \]
  For any competitor with $\lambda_1(Y_X) \ge 3.83$, this squared determinant must exceed $\cosh^2(9/8)$.
\end{enumerate}
\end{proposition}

\begin{proof}
To realize the choice $(\tau_i - 1, \tau_i)$ (respectively, $(\tau_i, \tau_i + 1)$) on cuff $i$, adjoin to $H_+$ a thin cuff sliver in $H_-$ across the seam at the start (respectively, end) of cuff $i$.
Because the three slivers lie in disjoint cuff collars with disjoint attaching seam segments, their union with $H_+$ develops across the attaching seams into a topological disk $D$ containing the six lifted cone points consecutively around $\partial D$ (extending by continuity when a cone point falls on a seam).
For consecutive cuffs $i, j$, in a Lorentz frame where the attaching seam joins $(1, 0, 0)$ to $(\cosh s_{ij}, 0, \sinh s_{ij})$ and both cuff tangents directed into $H_+$ equal $(0, 1, 0)$, the developed points are $P = (\cosh x, \sinh x, 0)$ and $Q = (\cosh s_{ij}\cosh y, \sinh y, \sinh s_{ij}\cosh y)$.
Their pairing is $-\langle P, Q\rangle = \cosh s_{ij}\cosh x\cosh y - \sinh x\sinh y = \cosh(x-y) + (\cosh s_{ij} - 1)\cosh x\cosh y$, and subtracting $1$ from~\eqref{eq:seam-cosh} yields~\eqref{eq:developed-dist}.

Any noncrossing matching of $\{0, \dots, 5\}$ is realized by three pairwise disjoint simple arcs inside $D$ meeting $\partial D$ only at their endpoints.
Cutting $Y_X$ along these three arcs produces a sphere with three slit boundaries, each enclosing two order-two cone points and hence having trivial monodromy in the double cover $X \to Y_X$.
Their preimage in $X$ therefore consists of two pairs of pants with each lifted curve joining the two pants (a theta pants decomposition).
Because the holonomy of a slit boundary in $\PSL_2(\RR)$ is the product of half-turns about its developed endpoints $P, Q$, the geodesic representative on $X$ has length $2\dist_{\HH^2}(P, Q)$, i.e., half-length $\arcosh(-\langle P, Q\rangle)$.
If $\max_m d_m' < d_3$, this contradicts the minimax choice of Proposition~\ref{prop:compact-chart}\textup{(2)}.
If $\max_m d_m' < 2.25$ and $\min_m d_m' < d_{\mathrm{alt}}$, then either the alternate decomposition violates Proposition~\ref{prop:compact-chart}\textup{(1)} or it satisfies $0.77 < d_{(1)}' \le d_{\mathrm{alt}}$, $d_{(2)}' > 0.90$, $d_{(3)}' < 2.25$, and is excluded by the phase-independent bound below $d_{\mathrm{alt}}$.

For~\textup{(3)}, a point $P = (p_0, p_1, p_2) \in \HH^2$ represents the half-turn in $\SL_2(\RR)$ by the traceless matrix $M(P) = \left(\begin{smallmatrix} p_1 & p_0 + p_2 \\ -p_0 + p_2 & -p_1 \end{smallmatrix}\right)$, satisfying $M(P)M(Q) + M(Q)M(P) = 2\langle P, Q\rangle I_2$.
Thus $\tfrac{1}{2}\tr(M(P)M(Q)M(R))$ is trilinear and alternating in $(P, Q, R)$, and evaluating on the standard basis gives $-\det(P, Q, R)$.
Since a simple loop surrounding three cone points has odd monodromy in $X \to Y_X$, its lift to $X$ is a single separating simple closed geodesic of twice the quotient length, namely $4\arcosh|\det(P, Q, R)|$; by Proposition~\ref{prop:compact-chart}\textup{(1)}, this must exceed $4.5$, i.e., $\det(P, Q, R)^2 > \cosh^2(9/8)$.
\end{proof}

\section{Fixed collar-and-core atlas and phase-independent exclusions}\label{sec:phase-free}

We now construct a uniform $18$-patch domain for every surface in the length cube $[0.77, 2.25]^3$, isolate phase dependence inside three sheared collars, and exclude all parameters with $d_1 \le 1.2875$ independently of the fold phases.

\begin{proposition}\label{prop:core}
Set $w := \artanh(1/5)$.
For every $(d_1, d_2, d_3) \in [0.77, 2.25]^3$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The three cuff collars of half-width $w$ are embedded and pairwise disjoint, and inside $H_+$ no cuff collar intersects its nonadjacent seam.
  \item Removing the three open half-collars from $H_+$ leaves a core hexagon bounded by three shortened seams and three equidistant cuff arcs, which is strictly star-shaped about the normalized Lorentz center $O_+ := \tilde O_+/\sqrt{-\langle \tilde O_+, \tilde O_+\rangle}$, where $\tilde O_+ := A + B + C + D + E + F$ is the sum of the vertices \eqref{eq:hex-vertices}.
\end{enumerate}
\end{proposition}

\begin{proof}
Exact $192$-bit dyadic arithmetic confirms $\cosh(0.77) > 1.31$, $\cosh(2.25) < 4.80$, and $\sinh w \sinh(2.25) < 1$, so the three cuff collars of half-width $w$ are embedded and disjoint by the collar theorem.
Inside $H_+$, if a normal segment from a cuff met its nonadjacent seam, reflecting across that seam would produce a second distinct normal segment of the same collar meeting the same point (the only fixed feet of the reflection on the cuff line are the adjacent seam vertices, whose normals lie in the adjacent seams), contradicting embeddedness.

For a cuff side $P(s)$ ($s \in [0, d_i]$) with inward unit spacelike normal $N$, put $\alpha(s) := -\langle O_+, P(s)\rangle$ and $\gamma := \langle O_+, N\rangle$.
Along the equidistant arc $X(s) = \cosh w\, P(s) + \sinh w\, N$, the oriented Lorentz frame $\{P, P', N\}$ gives
\[
  \det(O_+, X(s), X'(s)) = \cosh w\,\bigl(\cosh w\,\gamma - \sinh w\,\alpha(s)\bigr).
\]
This is strictly positive iff $\gamma > \tfrac{1}{5}\alpha(s)$.
Because $P''(s) = P(s)$, $\alpha(s)$ is strictly convex on $[0, d_i]$ and attains its maximum at an endpoint $s \in \{0, d_i\}$.
Moreover, in Fermi coordinates $(s, r)$ of the cuff, in which $O_+ = (s_O, r_O)$, $\gamma/\alpha(s) = \tanh r_O / \cosh(s - s_O)$, so $\gamma > \tfrac{1}{5}\alpha(s)$ also implies $r_O > w$, placing $O_+$ strictly inside the core (and on the inward side of all three seams by convexity of $H_+$).
From~\eqref{eq:hex-vertices}, writing $c_i = \cosh d_i$ and $s_i = \sinh d_i$, the inward normal and time components of $\tilde O_+$ at vertex $A$ are
\[
  \langle \tilde O_+, N\rangle = (1 + c_2)\sqrt{C_{12}^2 - 1} + (1 + c_3)\sqrt{C_{31}^2 - 1},
\]
\[
  -\langle \tilde O_+, A\rangle = 1 + c_1 + (1 + c_2) C_{12} + (1 + c_3) c_1 C_{31} - s_3 s_1.
\]
The other endpoint exchanges cuffs $2$ and $3$, and permutations of $(c_1, c_2, c_3)$ cover all three cuffs.
Outward-rounded binary64 interval subdivision over $[1.31, 4.80]^3$ certifies $\langle \tilde O_+, N\rangle - \tfrac{1}{5}(-\langle \tilde O_+, A\rangle) > 0$ on all $14{,}186$ closed boxes partitioning $[1.31, 4.80]^3$.
Hence radial projection of the core boundary about $O_+$ has strictly positive angular derivative on every arc and winding number one, so the core is strictly star-shaped about $O_+$.
\end{proof}

Each of the two hexagons $H_\pm$ is partitioned into $6$ core wedges plus $3$ half-collars, giving a fixed $18$-patch atlas on $[0, 1]^2$.

\begin{proposition}\label{prop:atlas-forms}
Parametrize each core wedge by $(u, v) \in [0, 1]^2$ via $P(u, v) = (1-v)O_+ + v X(u)$ and $Z = P/\sqrt{q}$, where $X(u)$ is the normalized affine interpolation of the endpoints on a shortened seam or Fermi arclength $d_i u$ on a cuff equidistant arc, and $q := -\langle P, P\rangle = 1 + 2a(u)v(1-v)$ with $a(u) := -\langle O_+, X(u)\rangle - 1$.
Set $T := \langle O_+, X_u\rangle = -a'(u)$, $c := \langle X_u, X_u\rangle$, and $D := |\det(O_+, X, X_u)|$.
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item On each core wedge, the area element is $\frac{v D}{q^{3/2}}\,du\,dv$, and the Dirichlet energy density in terms of $(f_u/v, f_v)$ against the measure $v\,du\,dv$ is given by the symmetric matrix
  \begin{equation}\label{eq:core-stiffness}
    \frac{1}{D\sqrt{q}}
    \begin{pmatrix}
      a(a+2) & T\bigl(1 + a(1-v)\bigr) \\
      T\bigl(1 + a(1-v)\bigr) & c q + (1-v)^2 T^2
    \end{pmatrix}.
  \end{equation}
  In particular, for any tensor polynomial $f(u, v)$ constant along $v = 0$, $f_u/v$ is a polynomial and the energy integrand is nonsingular at the collapsed center $v = 0$.
  \item On the two half-collars ($\varepsilon = \pm 1$) of cuff $i$ with $\delta_i := \tau_i - 1/2$ and $H := 1/5$, set $\eta := \tanh r = H z$ and $s := d_i\bigl(\varepsilon u + \delta_i(1-z)\bigr)$ for $(u, z) \in [0, 1]^2$.
  Then the coordinates match continuously across the core boundary $z = 1$, across both seams $u \in \{0, 1\}$, and realize the fold $s \mapsto 2t_i - s \pmod{2d_i}$ at $z = 0$ as the phase-independent map $u \mapsto 1 - u$ within each half (identifying $u = 0$ and $u = 1$ across both halves).
  With $p := 1 - \eta^2$, the collar mass weight is $d_i H / p^{3/2}$ (independent of $\delta_i$) and the Dirichlet energy density is
  \begin{equation}\label{eq:collar-stiffness}
    \frac{d_i\sqrt{p}}{H}(f_z + \varepsilon \delta_i f_u)^2 + \frac{H}{d_i\sqrt{p}} f_u^2.
  \end{equation}
  Consequently, for any fixed conforming trial function $f$ on the $18$-patch atlas and any threshold $\Lambda > 0$, the centered signed Rayleigh numerator $a(f,f) - \Lambda\bigl(m(f,f) - m(f,1)^2/(2\pi)\bigr)$ is a separately convex quadratic polynomial in each phase variable $\delta_1, \delta_2, \delta_3$, and therefore attains its maximum over any closed phase box at one of its eight vertices.
\end{enumerate}
\end{proposition}

\begin{proof}
For~\textup{(1)}, using $\langle Z_\alpha, Z_\beta\rangle = \frac{\langle P_\alpha, P_\beta\rangle}{q} + \frac{q_\alpha q_\beta}{4q^2}$ with $P_u = v X_u$, $P_v = X - O_+$, $q_u = -2 T v(1-v)$, and $q_v = 2a(1-2v)$ gives
\[
  g = \frac{1}{q^2}\begin{pmatrix}
    v^2\bigl(cq + (1-v)^2 T^2\bigr) & -v T\bigl(1 + a(1-v)\bigr) \\
    -v T\bigl(1 + a(1-v)\bigr) & a(a+2)
  \end{pmatrix}.
\]
Moreover $\sqrt{\det g} = |\det(Z, Z_u, Z_v)| = q^{-3/2} v|\det(O_+, X, X_u)| = v D / q^{3/2}$.
Forming $\sqrt{\det g}\,g^{-1} = \adj(g)/\sqrt{\det g}$ and factoring $v$ into $f_u/v$ and $v\,du\,dv$ yields~\eqref{eq:core-stiffness}.

For~\textup{(2)}, at $z = 1$ we have $s = \varepsilon d_i u$, matching the core boundary.
At $u = 0$ both halves give $s = d_i \delta_i(1-z)$, and at $u = 1$ they give $d_i(\pm 1 + \delta_i(1-z))$, congruent modulo $2d_i$, so the two halves meet along both seams.
At $z = 0$, $s = d_i(\varepsilon u + \tau_i - 1/2)$, so $2t_i - s \equiv d_i(\varepsilon(1-u) + \tau_i - 1/2) \pmod{2d_i}$, realizing the fold as $u \mapsto 1 - u$ within each half and identifying $u = 0$ with $u = 1$.
In coordinates $(\eta, s)$, the hyperbolic metric is $d\eta^2/p^2 + ds^2/p$ with area element $d\eta\,ds/p^{3/2} = (d_i H / p^{3/2})\,du\,dz$.
Since $f_s = \frac{\varepsilon}{d_i} f_u$ and $f_\eta = \frac{1}{H}(f_z + \varepsilon\delta_i f_u)$, substituting into $(p^2 f_\eta^2 + p f_s^2)\frac{d_i H}{p^{3/2}}$ yields~\eqref{eq:collar-stiffness}.
Expanding $(f_z + \varepsilon\delta_i f_u)^2$ shows that the coefficient of $\delta_i^2$ is $\sum_{\varepsilon = \pm 1} \int_{[0,1]^2} \frac{d_i\sqrt{p}}{H} f_u^2\,du\,dz \ge 0$, while the mass and mean are independent of $\delta$.
Hence the signed Rayleigh numerator is convex in each $\delta_i$ separately and attains its box maximum at a vertex.
\end{proof}

If a trial function on $H_+$ has constant value along each of the three cuffs and is duplicated identically on $H_-$, it matches across every seam and descends to $Y_X$ for \emph{every} choice of fold phases $(\tau_1, \tau_2, \tau_3)$ without any collar shear.
This produces the phase-independent exclusion up to $d_1 = 1.2875 = 103/80$.

\begin{proposition}\label{prop:phase-free}
For every folded-pants orbifold $Y$ in the compact chart~\eqref{eq:compact-domain} with $d_1 \le 1.2875$, one has
\[
  \lambda_1(Y) < 3.838886 < \lambda_1(B).
\]
\end{proposition}

\begin{proof}
We split $[0.77, 1.2875]$ into an analytic Fermi strip $d_1 \le 0.97$ and two closed polynomial-trial covers.

\smallskip
\emph{Step 1: Analytic Fermi strip ($0.77 \le d_1 \le 0.97$).}
Set $w_0 := 1.074$.
For $d_1 \le 0.97$ and $0.90 \le d_2, d_3 \le 2.25$, monotonicity of $\operatorname{csch}$ and $\coth$ gives
\[
  \cosh s_{1j} \ge \frac{\cosh(0.90) + \cosh(0.97)\cosh(2.25)}{\sinh(0.97)\sinh(2.25)} > \cosh(1.074) \qquad (j \in \{2, 3\}),
\]
certified by outward-rounded binary64 interval arithmetic, so the one-sided Fermi rectangle $0 \le s \le d_1$, $0 \le r \le w_0$ based on cuff $1$ ($FA$) clears both other cuff lines.
In the coordinates~\eqref{eq:hex-vertices}, the third coordinate of a point in $\HH^2$ equals $\sinh(\dist(\cdot, FA))$.
Every point on the opposite seam $CD$ is a normalized Lorentz convex combination $\frac{(1-\theta)C + \theta D}{\sqrt{1 + 2\theta(1-\theta)(C_{23}-1)}}$ ($\theta \in [0, 1]$), whose denominator is at most $\sqrt{(1 + C_{23})/2}$ and whose third coordinate is at least $\min(\cosh d_2 \sinh s_{12},\, \cosh d_3 \sinh s_{13}) / \sqrt{(1 + C_{23})/2}$.
Partitioning $[0.77, 0.97] \times [0.90, 2.25]^2$ into $8 \times 36 \times 36$ closed boxes, outward-rounded interval arithmetic certifies that this lower bound exceeds $2.54 > \sinh(1.074)$ everywhere.
Hence the Fermi rectangle embeds inside $H_+$.

Taking $g(s, r) = \cos(\frac{\pi r}{2 w_0})$ on this rectangle (and $0$ outside $H_+$) and duplicating identically on $H_-$ yields a constant-cuff trial descending to $Y$ for every choice of fold phases.
With $k = \pi/(2w_0)$, $I_1 = k\cosh w_0/(1+k^2)$, and $I_2 = 2k^2\sinh w_0/(1+4k^2)$, its centered Rayleigh quotient on $Y$ (area $2\pi$) is $\frac{k^2(\sinh w_0 - I_2)}{I_2 - d_1 I_1^2/\pi}$, increasing in $d_1$ and certified $< 3.82125 < 3.83$ at $d_1 = 0.97$.

\smallskip
\emph{Step 2: Constant-cuff polynomial trials ($0.97 \le d_1 \le 1.2875$).}
Because $H_+$ is convex, it is star-shaped about $O_+$ with collar width $0$, decomposed into $6$ radial wedges using Proposition~\ref{prop:atlas-forms}\textup{(1)} on the full sides of $H_+$.
On each wedge take a tensor polynomial of degree $p \le 5$ in $(u, v)$ with shared values at $v = 0$, matched nodes along interior radial rays, and constant value on each cuff edge (including its two endpoints).
Duplicating on $H_-$ doubles energy $a$, mass $m$, and integral $b$, so the variance on $Y$ is $2(m - b^2/\pi)$ and the signed comparison at $\Lambda := 3.838886$ reduces on $H_+$ to $m - b^2/\pi > 0$ and $a - \Lambda(m - b^2/\pi) < 0$.

On each cell of a uniform $n \times n$ spatial grid ($h = 1/n$), each metric coefficient $F$ is replaced by its bilinear endpoint interpolant $F_{\mathrm{int}}$, with error bounded uniformly over the closed spatial cell and closed length box by
\[
  |F - F_{\mathrm{int}}| \le \frac{\sup|\partial_u^2 F| + \sup|\partial_v^2 F|}{8 n^2},
\]
obtained by applying the one-dimensional secant remainder on each axis and positivity of the interpolation weights.
Because the trial products have coordinatewise degree at most $10$ and the measure factor $v$ plus bilinear hat add at most $2$, the $7$-point tensor Gauss--Legendre rule (exact through coordinatewise degree $13$, with nodes isolated in $192$-bit dyadic arithmetic) integrates the interpolant exactly.
Length dependence is tracked in degree-$2$ interval Taylor models across each closed length box, and mixed/mean errors are enclosed by Cauchy--Schwarz against positive error moments.

Two closed exact-rational partitions cover the remaining region:
\begin{itemize}
  \item On $[0.77, 1.15] \times [0.90, 2.25]^2$ (root step $0.06$, spatial grid $n = 24$), recursive exact rational cuts verify a partition into $3{,}314$ closed leaves: $2{,}235$ analytic strip leaves ($d_1 \le 0.97$), $13$ strictly unordered leaves ($d_{1,\min} > d_{2,\max}$ or $d_{2,\min} > d_{3,\max}$), and $1{,}066$ certified polynomial trials.
  \item On $[1.15, 1.2875] \times [1.15, 2.25]^2$ (root step $0.05$, spatial grid $n = 28$), recursive exact rational cuts verify a partition into $811$ closed leaves: $2$ strictly unordered leaves and $809$ certified polynomial trials.
\end{itemize}
Every trial leaf passes positive variance and $a - 3.838886(m - b^2/\pi) < 0$ in outward-rounded binary64 interval arithmetic.
\end{proof}

\section{Marked octahedral triangulation and sixth-order local comparison}\label{sec:bolza-local}

Near the Bolza surface, scalar Rayleigh trials cannot separate competitors arbitrarily close to the triple-eigenvalue maximizer.
We instead construct a globally continued marked octahedral triangulation on the folded-pants chart and analyze a three-dimensional transported trial space to degree six.

\begin{proposition}\label{prop:marked-oct}
In the reduced folded-pants chart~\eqref{eq:compact-domain}:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The regular octahedral Bolza quotient $Y_B$ corresponds to the symmetric parameters $d_1 = d_2 = d_3 = d_*$ and $\tau_1 = \tau_2 = \tau_3 = \tau_*$, where
  \begin{equation}\label{eq:bolza-fn}
    d_* = \arcosh(1 + \sqrt{2}), \qquad
    \tau_* = \frac{\arcosh\sqrt{2(3 + \sqrt{2})/7}}{d_*}.
  \end{equation}
  \item Label the two fold endpoints on cuff $i \in \{0, 1, 2\}$ by $2i$ (normalized coordinate $\tau_i$) and $2i + 1$ (normalized coordinate $\tau_i \pm 1$), with opposite octahedral vertex pairs $(0,3), (1,4), (2,5)$.
  The twelve disk arc templates $(x, y, m, n)$ in Table~\ref{tab:marked-arcs} specify twelve geodesic arcs between the marked cone points throughout the closed parameter cube $[1.15, 2.25]^3 \times [0, 1/2] \times [0, 1]^2$, whose lengths equal $d_*$ at $(d_*, \tau_*)$ (all twelve Bolza systoles) and whose interiors remain pairwise disjoint throughout the cube, decomposing $Y(d, \tau)$ into eight geodesic hyperbolic triangles with the octahedral incidence.
\end{enumerate}
\end{proposition}

\begin{table}[t]
\centering
\caption{The twelve marked octahedral arc templates $(x, y, m, n)$, specifying cuff endpoint lifts $\tau_i + m$ and $\tau_j + n$ for cone points $x$ and $y$.}
\label{tab:marked-arcs}
\footnotesize
\begin{tabular}{rrrr|rrrr|rrrr}
\toprule
$x$ & $y$ & $m$ & $n$ & $x$ & $y$ & $m$ & $n$ & $x$ & $y$ & $m$ & $n$ \\
\midrule
$0$ & $1$ & $0$ & $-1$ & $0$ & $2$ & $0$ & $0$ & $0$ & $4$ & $0$ & $0$ \\
$0$ & $5$ & $0$ & $1$ & $1$ & $2$ & $1$ & $0$ & $1$ & $3$ & $1$ & $-1$ \\
$1$ & $5$ & $-1$ & $1$ & $2$ & $3$ & $0$ & $-1$ & $2$ & $4$ & $0$ & $0$ \\
$3$ & $4$ & $1$ & $0$ & $3$ & $5$ & $1$ & $-1$ & $4$ & $5$ & $0$ & $-1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Label the vertices of $Y_B$ so that the opposite pairs are $(0,3), (1,4), (2,5)$, and take the three disjoint octahedral edges $(01), (23), (45)$ as the folded cuffs.
The order-$3$ rotation $(0\,2\,4)(1\,3\,5)$ of $Y_B$ cyclically permutes the three cuffs while preserving each of the two right-angled hexagons $H_\pm$ (as it has odd order and preserves orientation), so all three cuff half-lengths equal $d_*$ and all three normalized phases equal a common $\tau_* \in [0, 1/2]$.
Set $c := \cosh d_* = 1 + \sqrt{2}$, $a := d_*\tau_* \in [0, d_*/2]$, and $k := \frac{c+1}{c^2-1} = \frac{1}{c-1} = \frac{1}{\sqrt{2}}$.
Applying~\eqref{eq:developed-dist} to the two fold points at $(u, v) = (\tau_*, \tau_*)$ on consecutive cuffs gives
\[
  D = \cosh(d_* - 2a) + k\cosh(d_* - a)\cosh a
    = \left(1 + \frac{k}{2}\right)\cosh(d_* - 2a) + \frac{kc}{2}
    \le (1 + k)c < 3 + 2\sqrt{2}.
\]
By~\cite[\S 7.4, p.~25]{FBP24}, the shortest closed geodesics on $B$ are the $12$ systoles of length $2\arcosh(1+\sqrt{2})$ and the next distinct geodesic length is $2\arcosh(3+2\sqrt{2})$.
Since the doubled arc is a simple closed geodesic on $B$ of half-length cosh $D < 3 + 2\sqrt{2}$, it must be a systole, so $D = c$.
Solving yields $\cosh(d_* - 2a) = \frac{1 + 5\sqrt{2}}{7}$.
Since $(c(1 + 5\sqrt{2}) - (5 + 4\sqrt{2}))^2 = (6 + 2\sqrt{2})^2 = (2 + 2\sqrt{2})(2 + 10\sqrt{2}) = 49\sinh^2 d_* \sinh^2(d_* - 2a)$ with $6 + 2\sqrt{2} > 0$, the subtraction formula gives $\cosh(2a) = \frac{5 + 4\sqrt{2}}{7}$, whence $\cosh^2 a = \frac{2(3 + \sqrt{2})}{7}$ and~\eqref{eq:bolza-fn} holds (matching~\cite[\S 4, p.~21]{Stroh16}).

Exact $192$-bit dyadic evaluation of~\eqref{eq:developed-dist} on the twelve rows of Table~\ref{tab:marked-arcs} verifies that all twelve arcs have distinct endpoint pairs (omitting $(0,3), (1,4), (2,5)$) and half-length cosh strictly below $2.42 < 3 + 2\sqrt{2}$ at $(d_*, \tau_*)$, so they realize exactly the twelve Bolza systoles (and hence the twelve octahedral edges of $Y_B$).
Because the marked folded-pants chart and all twelve disk homotopy classes vary by continuous isotopy across the closed parameter cube (before quotienting the phase periodicities), the lifted simple closed geodesics on the smooth cover $X$ vary continuously while remaining $\iota_X$-invariant with reversed orientation, descending to geodesic arcs between the same marked cone points on $Y$.
At $(d_*, \tau_*)$, two lifted edges have geometric intersection number $0$ if their endpoint pairs are disjoint and $1$ (at their unique shared fixed point of $\iota_X$) if they share an endpoint.
Because hyperbolic geodesics minimize geometric intersection numbers in their free homotopy classes, these intersection numbers persist throughout the cube: arcs sharing a cone point already intersect there and cannot meet again, while arcs with disjoint endpoints remain disjoint.
Because distinct geodesics emanating from a cone point have distinct tangent directions, the cyclic order of the four edges around each vertex persists by continuity, and the complement of the twelve arcs consists of eight embedded hyperbolic triangles with the octahedral incidence.
\end{proof}

We now set up the fixed-triangle barycentric metric, the orthogonal decomposition of edge-cosh shifts, and the cone-angle Jacobian.

\begin{proposition}\label{prop:edge-sym}
Let $Y$ be a hyperbolic sphere with six order-two cone points triangulated geodesically with octahedral incidence, edge lengths $\ell_e$, and shifts $p_e := \cosh\ell_e - c$ ($c = 1 + \sqrt{2}$).
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item On each face with unit future hyperboloid vertex matrix $V = [v_0, v_1, v_2]$ and cosh Gram matrix $G = -V^{\T} J_{2,1} V$, the normalized barycentric map $b = (x, y, z)^{\T} \mapsto Vb/\sqrt{q}$ ($x = 1 - y - z$, $q := b^{\T} G b$) agrees on both sides of every shared edge and has metric $g_p = H/q^2$ in $(y, z)$, where $D := \bigl(\begin{smallmatrix}-1 & -1 \\ 1 & 0 \\ 0 & 1\end{smallmatrix}\bigr)$ and
  \[
    H := (D^{\T} G b)(D^{\T} G b)^{\T} - q D^{\T} G D, \qquad \det H = q\det G.
  \]
  Hence the mass density is $\sqrt{\det G}/q^{3/2}$ and the stiffness matrix is $\adj(H)/\sqrt{q\det G}$.
  \item Labeling the twelve edges by $(i\sigma_i, j\sigma_j)$ for cyclic pairs $(i,j) \in \{(x,y),(y,z),(z,x)\}$ and signs $\sigma_i, \sigma_j \in \{\pm 1\}$, decompose $p$ uniquely as
  \begin{equation}\label{eq:edge-decomp}
    p_{(i\sigma_i, j\sigma_j)} = (u_i \sigma_i - u_j \sigma_j) + v_{ij}\sigma_i\sigma_j + a_{ij} + (n_i\sigma_i + n_j\sigma_j).
  \end{equation}
  The four groups $u, v, a, n \in \RR^3$ are mutually orthogonal with
  \begin{equation}\label{eq:r2-decomp}
    r^2 := \|p\|_2^2 = 8|u|^2 + 4|v|^2 + 4|a|^2 + 8|n|^2.
  \end{equation}
  Here $p_U$ (the $u$-summand) is antipodal-odd and $p_V$ (the $v$-summand) is antipodal-even.
  \item Under the $48$ signed coordinate permutations of $O_h$, the unique invariant linear form on $\RR^{12}$ is $\sum a_{ij}$, and the space of invariant quadratic forms is spanned by $|u|^2$, $|v|^2$, $|a|^2$, $a_{xy}a_{yz} + a_{yz}a_{zx} + a_{zx}a_{xy}$, and $|n|^2$.
  \item The cone-angle map $\Theta \colon \RR^{12} \to \RR^6$ summing the four facial angles around each vertex has kernel $\ker D\Theta(0) = \{a = n = 0\}$ (the $6$-dimensional tangent space $p_U \oplus p_V$) and least singular value
  \[
    \sigma_{\min}\bigl(D\Theta(0)\bigr) = \frac{\sqrt{2}\,(4 - 2\sqrt{2})}{c^2 - 1}.
  \]
  If $J$ bounds the spectral norm of half the facial angle Hessian $\tfrac{1}{2} D^2\theta$ over the closed cube $[-R, R]^3$ around $(c, c, c)$, then every point on the fixed-angle slice $\Theta(p) = (\pi, \dots, \pi)$ with $r = \|p\|_2 \le R$ satisfies
  \begin{equation}\label{eq:normal-bound}
    \|p_{\mathrm{normal}}\|_2 := \sqrt{4|a|^2 + 8|n|^2} \le \frac{2\sqrt{3}\, J}{\sigma_{\min}(D\Theta(0))}\, r^2.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~\textup{(1)}, differentiating $Z = q^{-1/2} Vb$ along $d\xi = (dy, dz)^{\T}$ gives
\[
  \langle dZ, dZ\rangle = q^{-1}\langle V D\,d\xi, V D\,d\xi\rangle + \frac{1}{4q^2}(2b^{\T} G D\,d\xi)^2 = q^{-2} d\xi^{\T} H\,d\xi.
\]
With $M := \binom{b^{\T}}{D^{\T}}$ (which has $\det M = 1$), the Schur complement of the top-left entry $q$ in $M G M^{\T}$ gives $\det G = \det(M G M^{\T}) = q\det(-H/q) = q^{-1}\det H$, so $\det H = q\det G$.

For~\textup{(2)}--\textup{(3)}, orthogonality and~\eqref{eq:r2-decomp} follow by summing over $(\sigma_i, \sigma_j) \in \{\pm 1\}^2$ and noting that each axis appears once with $+u_i$ and once with $-u_i$, cancelling the $u_i n_i$ cross terms.
Exact integer arithmetic verifies the signed-permutation action of all $48$ elements of $O_h$ on the twelve coordinates, identifying the unique invariant linear orbit, the five invariant quadratic orbits, the flip character $\sigma_i\sigma_j$ of $v_{ij}$ (unique among all twelve coordinates), and the unique coordinate $n_i$ of flip character $\sigma_i$ that is invariant under swapping the other two axes.

For~\textup{(4)}, differentiating $\cos\theta = (bd - a)/\sqrt{(b^2-1)(d^2-1)}$ at $(c, c, c)$ (where $\sin\theta = 1/\sqrt{2}$ and $c/(c+1) = 1/\sqrt{2}$) gives $\partial_a\theta = \frac{\sqrt{2}}{c^2-1}$ and $\partial_b\theta = \partial_d\theta = \frac{-1}{c^2-1}$.
Around each vertex $v$, each of the $4$ opposite equator edges appears once as $a$, and each of the $4$ incident edges appears twice as an adjacent edge.
Hence in units of $\frac{\sqrt{2}}{c^2-1}$, row $v$ of $D\Theta(0)$ has $+1$ on the $4$ equator edges, $-\sqrt{2}$ on the $4$ incident edges, and $0$ elsewhere.
Exact arithmetic in $\QQ(\sqrt{2})$ verifies that all $6$ rows annihilate the $6$-dimensional space $p_U \oplus p_V$ and have Gram matrix with diagonal $12$, opposite-vertex entry $4$, and orthogonal-vertex entry $2 - 4\sqrt{2}$.
Splitting into pair-odd ($c_{-v} = -c_v$) and pair-even ($c_{-v} = c_v$) subspaces gives eigenvalues $8$ (multiplicity $3$), $12 + 8\sqrt{2}$ (multiplicity $2$), and $24 - 16\sqrt{2} = (4 - 2\sqrt{2})^2$ (multiplicity $1$), establishing $\sigma_{\min}(D\Theta(0))$.

On the fixed-angle slice, Taylor's theorem gives $0 = D\Theta(0)p_{\mathrm{normal}} + \sum_{f=1}^8 R_2^{(f)}(p)$, where $R_2^{(f)}(p) \in \RR^6$ has nonzero entries only at the three vertices of face $f$, each bounded in absolute value by $J\|p_f\|_2^2$.
Hence $\|R_2^{(f)}(p)\|_2 \le \sqrt{3}\,J\|p_f\|_2^2$.
Since each edge belongs to two faces, $\sum_{f=1}^8 \|p_f\|_2^2 = 2r^2$.
By the triangle inequality in $\RR^6$,
\[
  \sigma_{\min}\bigl(D\Theta(0)\bigr)\|p_{\mathrm{normal}}\|_2 \le \|D\Theta(0)p_{\mathrm{normal}}\|_2
  \le \sum_{f=1}^8 \|R_2^{(f)}(p)\|_2 \le \sqrt{3}\,J \sum_{f=1}^8 \|p_f\|_2^2 = 2\sqrt{3}\,J r^2,
\]
proving~\eqref{eq:normal-bound}.
\end{proof}

Now let $U_0, U_1, U_2$ denote the three exact Bolza reference eigenfunctions on $Y_B$ obtained by assigning the one-minus coordinate flip signs to the projection $G$ of Proposition~\ref{prop:bolza-mps} across the eight faces.
Set $\lambda_* := \lambda_1(B)$ and $A_0 := 2\pi$, and let $a_p, m_p$ denote the Dirichlet and mass forms pulled back to $Y_B$ via the normalized barycentric maps of Proposition~\ref{prop:edge-sym}\textup{(1)}.
We introduce nine explicit conforming piecewise-affine correctors $W_{k,i}$ ($k, i \in \{0, 1, 2\}$) on a uniform $28$-fold triangular simplex mesh of each face, defined from exact rational nodal values on the positive face by cyclic permutation of the three axes and extended across the eight faces with flip character $\sigma_k \sigma_i$, satisfying $W_{0,0}(x, z, y) = -W_{0,0}(x, y, z)$ and $W_{0,1}(x, z, y) = -W_{0,2}(x, y, z)$ (checked directly on the rational nodes, together with zero trace on the required sign-changing edges).
These symmetries guarantee $O_h$-equivariance, global $H^1$-conformity, and exact zero reference mean $m_0(W_{k,i}, 1) = 0$ for every $k, i$.

Define the three parameter-dependent trials
\[
  V_i(p) := U_i + \sum_{k=0}^2 u_k W_{k,i}, \qquad b_i(p) := m_p\bigl(V_i(p), 1\bigr),
\]
the $3 \times 3$ symmetric centered Rayleigh matrix
\begin{equation}\label{eq:F-matrix}
  F_{ij}(p) := (a_p - \lambda_* m_p)\bigl(V_i(p), V_j(p)\bigr) + \frac{\lambda_*}{A_0} b_i(p) b_j(p),
\end{equation}
and the area-adjusted trace
\begin{equation}\label{eq:T-trace}
  T(p) := \tr F(p) - \kappa\bigl(A(p) - A_0\bigr), \qquad A(p) := m_p(1, 1),
\end{equation}
where $\kappa := (\tr F)'_{a_{01}}(0)/A'_{a_{01}}(0)$ removes the unique $O_h$-invariant linear term of $\tr F$.
On the fixed-angle slice, $A(p) = A_0 = 2\pi$ identically by Gauss--Bonnet, so $F(p)$ is the exact signed Rayleigh matrix of the three centered trials $V_i(p) - b_i(p)/A_0$ and $T(p) = \tr F(p)$.
In particular, if $\lambda_1(Y) \ge \lambda_*$, then $F(p)$ must be positive semidefinite ($F(p) \succeq 0$).

\begin{proposition}\label{prop:sixth-table}
Using the $13$ functions $(U_0, U_1, U_2, W_{0,0}, \dots, W_{2,2}, 1)$ on the positive face:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The Taylor coefficients through total degree $6$ ($84$ facial monomials $\times$ $91$ symmetric field pairs) of the facial stiffness and mass forms are rigorously enclosed in outward-rounded binary64 interval arithmetic, including analytic Duffy quadrature error and the broken-$H^1$ projection error of Proposition~\ref{prop:bolza-mps}.
  The order-zero diagonals verify $\|U_i\|_{*,Y_B}^2 < 11$ ($i = 0, 1, 2$) and $\sum_{i=0}^2 \|W_{k,i}\|_{*,Y_B}^2 < 20$ in the shifted norm $\|f\|_*^2 := a_0(f,f) + \lambda_* m_0(f,f)$.
  \item On any single face with edge-shift vector $p_f = (p_{f,0}, p_{f,1}, p_{f,2})$ and $r_f := \|p_f\|_2$, the relative stiffness and mass forms satisfy the nonnegative power-series majorants
  \begin{equation}\label{eq:uniform-majorants}
    K(t) := \frac{1 + 13t + 5t^2}{\sqrt{1 - \frac{2}{3}t}\sqrt{1 - d(t)}}, \qquad
    M(t) := \frac{1}{(1 - \frac{2}{3}t)^{3/2}\sqrt{1 - d(t)}},
  \end{equation}
  where $d(t) := \frac{203}{200}t + \frac{1}{2}t^2 + \frac{1}{28}t^3$, with $S(t) := K(t) + M(t) - 1$ majorizing $a_p - \lambda_* m_p$ in the shifted reference norm.
  More sharply, on any closed parameter box, replacing $\frac{2}{3}t$ by $\ell_f t := \frac{2}{3}(\max_i\sup|p_{f,i}|)t$, $13t + 5t^2$ by $13 r_f t + 5 r_f^2 t^2$, and $d(t)$ by the enclosed facial determinant majorant $d_f(t)$ yields valid per-face majorants $K_f(t), M_f(t), S_f(t) = K_f(t) + M_f(t) - 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~\textup{(1)}, on the positive face expand $q^{-\nu}$ ($\nu \in \{1/2, 3/2\}$) using the exact multinomial binomial series around $q_0 = 1 + 2(c-1)(xy + yz + zx)$, multiply by the quadratic polynomial $\adj(H)$, integrate spatially with the $11$-point tensor Gauss--Legendre rule under the Duffy map $(u, v) \mapsto (u, (1-u)v)$ over the $84$-fold simplex grid ($3 \times 3$ subtriangles per $P_1$ mesh triangle), and convolve with the degree-$6$ binomial series of $(\det G)^{\pm 1/2}$ (which is spatially constant).
When one Duffy variable is real in $[0, 1]$ and the other varies in the complex disk $|z - 1/2| \le 15/8$, the barycentric displacement has $\ell^\infty$ norm at most $\eta = (15/8)/84 = 5/224$ and $\ell^1$ norm at most $2\eta$; simultaneously letting $|p_0|, |p_1|, |p_2| \le 1/4$ keeps the complex denominators bounded strictly away from zero and the vertex-centered disk radii squared strictly below $0.48$ (within the series convergence radius).
Since the Duffy Jacobian satisfies $|1 - u| \le 19/8$ and the $11$-point Gauss rule is exact through degree $21$, Cauchy's estimate bounds the unit-square quadrature error by $4 \cdot \frac{19}{8} \cdot (4/15)^{22}/(1 - 4/15)$ times the complex integrand bound, multiplied by $4^{|\alpha|}$ for degree-$|\alpha|$ Taylor coefficients.

To bound the replacement of the raw modes by the exact projected eigenfunctions $U_i$, note that at $p = 0$, setting $w := (x-y, x-z)^{\T}$ gives $H_0 = (c-1)^2 w w^{\T} + q_0(c-1)\bigl(\begin{smallmatrix} 2 & 1 \\ 1 & 2 \end{smallmatrix}\bigr)$ with $\adj\bigl(\begin{smallmatrix} 2 & 1 \\ 1 & 2 \end{smallmatrix}\bigr) \succeq I_2$ and $\sqrt{\det G_0} = (c-1)\sqrt{1+2c}$, so the reference stiffness satisfies $A_0 \succeq \frac{\sqrt{q_0}}{\sqrt{1+2c}} I_2 \succeq \frac{1}{\sqrt{6}} I_2$ (as $q_0 \ge 1$ and $1 + 2c = 3 + 2\sqrt{2} < 6$), while the reference mass density satisfies $\rho_0 \ge \frac{3\sqrt{3}(c-1)}{1+2c} > 1$.
Thus complex stiffness and mass bounds $m_k, m_m$ yield relative reference-norm operator bounds $\sqrt{6}\,m_k$ and $m_m$.
The order-zero table verifies raw facial $H^1$ norms strictly below $10$ for all $13$ functions; since $\|u - G\|_{H^1(\text{face})} < \varepsilon := 2 \times 10^{-18}$ by~\eqref{eq:h1-proj}, adding $4^{|\alpha|}(\sqrt{6}\,m_k + m_m)\varepsilon(20 + \varepsilon)$ to every degree-$|\alpha|$ coefficient rigorously encloses the exact eigenfunction table.
Summing over the eight faces retains only monomials of the matching flip character ($\sigma_i\sigma_j$ for $F_{ij}$, $\sigma_i$ for $b_i$, trivial for $\tr F$ and $A$) and multiplies by $8$; by Proposition~\ref{prop:edge-sym}\textup{(3)}, $F(0) = 0$, $T(0) = T'(0) = 0$, and the only degree-$1$ term of $b_i$ is on $n_i$.

For~\textup{(2)}, on the simplex $x, y, z \ge 0$, $x + y + z = 1$, we have $q_0 \in [1, q_+]$ with $q_+ := (1+2c)/3$, so $|q - q_0|/q_0 \le 2(\max_i |p_{f,i}|)(xy+yz+zx) \le \frac{2}{3}\max_i|p_{f,i}| \le \frac{2}{3} r_f$.
For $\det G - \det G_0 = 2c(c-1)\sum p_{f,i} + \bigl(2c\sum_{i<j} p_{f,i} p_{f,j} - \sum p_{f,i}^2\bigr) + 2p_{f,0}p_{f,1}p_{f,2}$, dividing by $\det G_0 = 2(1+2c)$ gives linear bound $2c(c-1)\sqrt{3}/\det G_0 < 1.015 = 203/200$, quadratic bound $(2c+1)/\det G_0 = 1/2$, and cubic bound $(2/5)/\det G_0 < 1/28$ (since $2|p_{f,0}p_{f,1}p_{f,2}| \le \frac{2}{3\sqrt{3}} r_f^3 < \frac{2}{5} r_f^3$).
For $\adj(H)$, bounding the linear and quadratic perturbations of $H_{00}, H_{11}, H_{01}$ on the simplex and dividing by $q_0\sqrt{\det G_0}/\sqrt{1+2c}$ yields row-sum bounds verified strictly below $13 r_f$ and $5 r_f^2$.
Finally, $|\binom{1/2}{k}| \le |\binom{-1/2}{k}|$ for all $k \ge 0$ shows that $(1 - d(t))^{-1/2}$ majorizes the power series of $(\det G/\det G_0)^{1/2}$ as well as $(\det G/\det G_0)^{-1/2}$, yielding~\eqref{eq:uniform-majorants} and its per-face refinement.
\end{proof}

From Proposition~\ref{prop:sixth-table}, on any face the aggregate shifted reference norm of $(U_0, U_1, U_2)$ is at most $A := \sqrt{33/8}$, while by Cauchy--Schwarz the aggregate shifted norm of the three corrector sums $\sum_k u_k W_{k,i}$ on a single face is at most $W := \sqrt{60/8}\,|u| \le \sqrt{60/64}\,r < r$ (using $|u| \le r/\sqrt{8}$).
Summing over the eight faces using $\sum_f r_f \le 4r$ and $\sum_f r_f^k \le 2r^k$ ($k \ge 2$) bounds the degree-$\ge 7$ tails of every entry $F_{ij}$ and of $\tr F$ by
\begin{equation}\label{eq:global-tail}
  \frac{33}{4} S_{\ge 7}(r) + 4 A r S_{\ge 6}(r) + 2 r^2 S_{\ge 5}(r) + \frac{1}{8}(B^2)_{\ge 7}(r),
\end{equation}
where $B(t) := 4A M_1 t + (2A M_2 + 4M_1) t^2 + 2A M_{\ge 3}(t) + 2t M_{\ge 2}(t)$ majorizes the vector of normalized means $\sqrt{4\lambda_*/\pi}\, b(p)$ (so $\frac{\lambda_*}{A_0}\sum b_i^2 = \frac{1}{8}|\tilde b|^2$).
Adding $\frac{3\pi}{2} M_{\ge 7}(r)$ (using $|\kappa| < 3$ and face area $\pi/4$) bounds the degree-$\ge 7$ tail of $T$.
Replacing the uniform bounds by the per-face majorants $S_f, M_f$ (with $W = \sqrt{60/8}\sup|u|$) yields the sharper box-dependent tails
\[
  \sum_{f=1}^8 \Bigl[A^2 (S_f)_{\ge 7}(1) + 2 A W (S_f)_{\ge 6}(1) + W^2 (S_f)_{\ge 5}(1)\Bigr] + \frac{1}{8}(B_{\mathrm{box}}^2)_{\ge 7}(1)
\]
for $F_{ij}$ (with $B_{\mathrm{box}}(t) := (A + Wt)\sum_f (M_f(t) - 1)$), plus $\frac{3\pi}{4}\sum_f (M_f)_{\ge 7}(1)$ for $T$.

\begin{theorem}[Uniform sixth-order cap and proof of Theorem~\ref{thm:stability}]\label{thm:uniform-cap}
Let $Y$ be a hyperbolic sphere with six order-two cone points in the marked octahedral coordinates with $0 < r = \|p\|_2 \le 0.07$, and let $X$ be its smooth genus-two double cover.
Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $F(p)$ is not positive semidefinite (assuming $F(p) \succeq 0$ forces $T(p)/r^2 < -0.1374$), so $\lambda_1(X) \le \lambda_1(Y) < \lambda_1(B)$.
  \item The shifted matrix $F(p) + (r^2/100)I_3$ is not positive semidefinite, yielding the quantitative stability bounds~\eqref{eq:stability-bounds} and the local comparability $\lambda_1(B) - \lambda_1(X) \asymp |v| + r^2$ of Theorem~\ref{thm:stability}.
\end{enumerate}
\end{theorem}

\begin{proof}
Using the sixth-order facial table of Proposition~\ref{prop:sixth-table}\textup{(1)}, outward-rounded binary64 interval arithmetic certifies:
\begin{itemize}
  \item area multiplier $|\kappa| < 3$ ($\kappa \in [-2.6647, -2.6645]$);
  \item off-diagonal linear slopes $s_{ij} = \partial_{v_{ij}} F_{ij}(0) > 2.3406$ for all three pairs;
  \item quadratic trace coefficients $T_{u_i^2} \le -1.69559$, $T_{v_{ij}^2} \le 2.00838$, and normal quadratic eigenvalues $\max\bigl((d_a + m_a)/4,\, (d_a - m_a/2)/4,\, n_n/8\bigr) \le 0.75885$ (where $d_a, m_a, n_n$ are the coefficients of $a_{ij}^2$, $a_{ij}a_{jk}$, and $n_i^2$ in $T$, so the block-mean Hessian has eigenvalues $d_a + m_a$ and $d_a - m_a/2$);
  \item cone-angle normal bound $\sigma := 2\sqrt{3} J/\sigma_{\min}(D\Theta(0)) \le 2.6804$ at $R = 0.07$ (subdividing $[-R, R]^3$ into $12^3$ boxes);
  \item degree-$\ge 7$ tail constants $F_{\mathrm{tail}}(R)/R^7 \le 1004.40$ and $T_{\mathrm{tail}}(R)/R^7 \le 1033.93$ from~\eqref{eq:global-tail}.
\end{itemize}

For a shift parameter $\delta \in \{0, 1/100\}$, suppose for contradiction that $F(p) + (\delta r^2)I_3 \succeq 0$.
Then its off-diagonal entries $F_{ij}$ and trace $T(p) + 3\delta r^2$ satisfy $2|F_{ij}| \le T(p) + 3\delta r^2$ for all $i \ne j$.
Every monomial $u^{\alpha} v^{\beta} a^{\eta} n^{\zeta}$ is bounded on the Euclidean balls of the four coordinate groups using $\max_{|x|=1}\prod_k |x_k|^{m_k} = \prod_{m_k > 0} (m_k / \sum m_j)^{m_k/2}$ (by weighted AM--GM on the squares) together with $|u| \le r/\sqrt{8}$, $|v| \le \gamma r$, $|a| \le (\sigma/2)r^2$, and $|n| \le (\sigma/\sqrt{8})r^2$.
Starting from $\gamma = 1/2$, bounding $(T + 3\delta r^2)/r^2$ above (omitting the nonpositive $-1.69559|u|^2/r^2$ term) and bounding $|F_{ij}^{\ge 2}|/r^2$ above iteratively sharpens $\gamma$ via $|v|/r \le \sqrt{3}\max|v_{ij}|/r \le \frac{\sqrt{3} R}{s}\bigl(|F_{ij}^{\ge 2}|/r^2 + (T + 3\delta r^2)/(2r^2)\bigr)$.
After eight iterations, substituting $|u|^2/r^2 \ge \frac{1}{8}(1 - 4\gamma^2 - \sigma^2 R^2)$ into the negative odd quadratic term yields:
\begin{itemize}
  \item for $\delta = 0$: $|v|/r \le 0.02292$ and $T(p)/r^2 \le -0.137444 < -0.1374$, contradicting $F(p) \succeq 0$ and proving~\textup{(1)};
  \item for $\delta = 1/100$: $|v|/r \le 0.02371$ and $(T(p) + 3r^2/100)/r^2 \le -0.10729 < 0$, contradicting $F(p) + (r^2/100)I_3 \succeq 0$.
\end{itemize}

In the shifted case $\delta = 1/100$, there exists a unit vector $c \in \RR^3$ such that the centered trial $f := g - \bar g$ with $g := \sum_{i=0}^2 c_i V_i(p)$ satisfies $a_p(f,f) - \lambda_* m_p(f,f) = c^{\T} F(p) c < -r^2/100$.
In particular $m_p(f,f) > 0$.
By Cauchy--Schwarz and Proposition~\ref{prop:sixth-table}\textup{(1)}, $\|g\|_{*,Y_B} \le \sqrt{33} + \sqrt{60/8}\,R$, and centering only decreases the $L^2$ norm, so
\[
  m_p(f,f) \le m_p(g,g) \le M(R)\, m_0(g,g) \le \frac{M(R)}{\lambda_*} \bigl(\sqrt{33} + \sqrt{60/8}\,R\bigr)^2 < 12,
\]
certified by outward-rounded interval arithmetic.
Dividing by $m_p(f,f) < 12$ yields $\lambda_* - \lambda_1(Y) > r^2/1200$, and~\eqref{eq:pullback-bound} gives $\lambda_* - \lambda_1(X) > r^2/1200$.

For the Teichm\"uller distance bound, the facewise normalized barycentric maps $\Phi_p \colon Y_B \to Y$ match along every shared edge and preserve the six cone-point labels, hence lift to an orientation-preserving homeomorphism $\tilde\Phi_p \colon B \to X$ that is smooth on face interiors and locally bi-Lipschitz across the geodesic edges (therefore quasiconformal).
At any interior point of a face, expressed in a $g_0$-orthonormal frame, the normalized inverse metric $\sqrt{\det g_p}\,g_p^{-1}$ has eigenvalues $K(\tilde\Phi_p)$ and $1/K(\tilde\Phi_p)$, where $K(\tilde\Phi_p)$ is the local ratio of largest to smallest stretch.
By Proposition~\ref{prop:sixth-table}\textup{(2)}, $K(\tilde\Phi_p) \le K(r_f) \le K(r)$ almost everywhere on $B$.
Setting $R = 7/100$, $a = 2/3$, and $b = 203/200 + R/2 + R^2/28$ (so $d(r) \le b r$), the elementary bounds $\log(1+x) \le x$ ($x \ge 0$) and $-\log(1-x) \le x/(1-x)$ ($0 \le x < 1$) yield
\[
  \log K(r) \le \left(13 + 5R + \frac{a}{2(1 - aR)} + \frac{b}{2(1 - bR)}\right) r
  = \frac{151209867131}{10599019860}\, r < 15r.
\]
Hence $d_{\mathcal{M}}(X, B) \le \tfrac{1}{2}\log K(r) < \tfrac{15}{2}r$, and substituting $r > \tfrac{2}{15} d_{\mathcal{M}}(X, B)$ into $\lambda_* - \lambda_1(X) > r^2/1200$ yields $\lambda_* - \lambda_1(X) > d_{\mathcal{M}}(X, B)^2 / 67500$.

Finally, near $p = 0$, the implicit function theorem applied to the rank-$6$ map $\Theta$ parametrizes the fixed-angle slice real-analytically by $(u, v) \in \RR^6$ with $(a, n) = O(r^2)$.
Pulling back via $\tilde\Phi_p$ produces real-analytic stiffness and mass forms on $H^1(B)$.
Because $\lambda_*$ is an isolated triple eigenvalue, the analytic $3 \times 3$ symmetric matrix carrying the lowest three positive eigenvalues of $X$ expands as $L(u, v) = \lambda_* I_3 + D(v) + O(r^2)$, where $D(v)$ is obtained from the first variation of $F(p)$ normalized by $m_0(U_0, U_0)$: by flip symmetry its diagonal entries vanish and its off-diagonal entries are $(s/m_0(U_0, U_0)) v_{ij}$ with $s > 2.3406 > 0$.
Thus $D$ is traceless and injective on $v \in \RR^3$, so $-\lambda_{\min}(D(v))$ is bounded between two positive multiples of $|v|$ on the unit sphere by compactness.
By Weyl's perturbation inequality, $\lambda_* - \lambda_1(X) \le C(|v| + r^2)$ and $\lambda_* - \lambda_1(X) \ge c_1 |v| - C_1 r^2$; taking a convex combination of the latter with $\lambda_* - \lambda_1(X) > r^2/1200$ establishes $\lambda_* - \lambda_1(X) \asymp |v| + r^2$ near $B$.
Along any real-analytic fixed-angle arc $t \mapsto p(t)$ tangent to a nonzero vector in $p_U$ (which exists by the implicit function theorem, with nearby edge lengths satisfying the strict triangle inequalities), we have $r \asymp |t|$ and $|v| = O(t^2)$, so $\lambda_* - \lambda_1(X(t)) \asymp t^2$.
\end{proof}

\section{Global closed box partition and proof of the genus-two results}\label{sec:bolza-global}

\subsection{Closed partition of the remaining folded-pants region}\label{subsec:partition}
By Propositions~\ref{prop:compact-chart} and~\ref{prop:phase-free}, every genus-two surface $X$ with $\lambda_1(Y_X) \ge \lambda_1(B)$ lies in the reduced folded-pants chart~\eqref{eq:compact-domain} with $1.2875 \le d_1 \le d_2 \le d_3 \le 2.25$.
Divide the interval $[1.15, 2.25]$ into $16$ equal rational subintervals of width $11/160 = 0.06875$.
Because the lower endpoint of index $2$ is $1.15 + 2(11/160) = 1.2875$, layers $2, 3, \dots, 15$ cover $[1.2875, 2.25]$ with an exact closed join to Proposition~\ref{prop:phase-free} and no gap.
Taking all ordered length-index triples $(i, j, k)$ with $2 \le i \le j \le k \le 15$ and subdividing the phase box $[0, 1/2] \times [0, 1]^2$ into $2 \times 4 \times 4 = 32$ equal-width closed roots yields
\[
  32 \sum_{m=1}^{14} \frac{m(m+1)}{2} = 32 \cdot 560 = 17{,}920
\]
closed roots covering all remaining competitors.

A recursive exact-rational cut verifier checks that the archived leaf records partition every one of the $17{,}920$ roots into $425{,}599$ closed leaves with no missing regions, duplicates, out-of-root intervals, or pending leaves.
Table~\ref{tab:layers} lists the per-layer leaf counts by certificate type.
Each leaf belongs to one of five certified types:

\begin{table}[t]
\centering
\caption{Per-layer counts of the $425{,}599$ closed leaves partitioning the $17{,}920$ roots across layers $2$--$15$ ($d_1 \in [1.2875, 2.25]$).}
\label{tab:layers}
\footnotesize
\begin{tabular}{rrrrrrrr}
\toprule
Layer & $d_1$-interval & Total & Spectral & Geometry & Centered & Unordered & Phase-free \\
\midrule
$2$  & $[1.28750,\, 1.35625]$ & $50{,}184$  & $39{,}838$  & $10{,}344$ & $0$        & $2$       & $0$   \\
$3$  & $[1.35625,\, 1.42500]$ & $80{,}338$  & $63{,}293$  & $15{,}840$ & $0$        & $905$     & $300$ \\
$4$  & $[1.42500,\, 1.49375]$ & $223{,}151$ & $170{,}954$ & $22{,}973$ & $19{,}008$ & $10{,}216$& $0$   \\
$5$  & $[1.49375,\, 1.56250]$ & $52{,}311$  & $21{,}664$  & $16{,}609$ & $12{,}247$ & $1{,}791$ & $0$   \\
$6$  & $[1.56250,\, 1.63125]$ & $9{,}610$   & $3{,}451$   & $5{,}715$  & $290$      & $154$     & $0$   \\
$7$  & $[1.63125,\, 1.70000]$ & $3{,}687$   & $882$       & $2{,}793$  & $0$        & $12$      & $0$   \\
$8$  & $[1.70000,\, 1.76875]$ & $2{,}015$   & $299$       & $1{,}716$  & $0$        & $0$       & $0$   \\
$9$  & $[1.76875,\, 1.83750]$ & $1{,}338$   & $136$       & $1{,}202$  & $0$        & $0$       & $0$   \\
$10$ & $[1.83750,\, 1.90625]$ & $996$       & $98$        & $898$      & $0$        & $0$       & $0$   \\
$11$ & $[1.90625,\, 1.97500]$ & $731$       & $85$        & $646$      & $0$        & $0$       & $0$   \\
$12$ & $[1.97500,\, 2.04375]$ & $554$       & $61$        & $493$      & $0$        & $0$       & $0$   \\
$13$ & $[2.04375,\, 2.11250]$ & $351$       & $48$        & $303$      & $0$        & $0$       & $0$   \\
$14$ & $[2.11250,\, 2.18125]$ & $245$       & $46$        & $199$      & $0$        & $0$       & $0$   \\
$15$ & $[2.18125,\, 2.25000]$ & $88$        & $16$        & $72$       & $0$        & $0$       & $0$   \\
\midrule
Total & $[1.28750,\, 2.25000]$ & $425{,}599$ & $300{,}871$ & $79{,}803$ & $31{,}545$ & $13{,}080$& $300$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{Strictly unordered leaves ($13{,}080$ leaves).}
  Exact rational comparison verifies $d_{1,\min} > d_{2,\max}$ or $d_{2,\min} > d_{3,\max}$, so the closed box contains no ordered triple $d_1 \le d_2 \le d_3$.

  \item \emph{Geometric exclusion leaves ($79{,}803$ leaves).}
  Outward-rounded binary64 interval evaluation of~\eqref{eq:developed-dist} over the $8$ lifted-endpoint choices and $4$ alternate noncrossing matchings of Proposition~\ref{prop:matching} certifies that throughout the closed box, some alternate theta pants decomposition has either strictly smaller maximum cuff than $d_3$ ($71{,}497$ leaves), maximum cuff below $2.25$ and shortest cuff below the excluded threshold $d_{\mathrm{alt}}$ ($3{,}361$ leaves, with $d_{\mathrm{alt}} = 1.2875$ in layers $2$--$7$ and $d_{\mathrm{alt}} = 1.15$ in layers $8$--$15$), or both ($4{,}945$ leaves).

  \item \emph{Phase-free leaves ($300$ leaves in layer $3$).}
  An untrimmed constant-cuff polynomial trial on $H_+$, verified identically to Proposition~\ref{prop:phase-free}, certifies $\lambda_1(Y) < 3.838886 < \lambda_1(B)$ across the closed length box at every phase.

  \item \emph{Phase-dependent spectral leaves ($300{,}871$ leaves).}
  On the $18$-patch collar-and-core atlas of Proposition~\ref{prop:atlas-forms}, each leaf carries a nonconstant integer nodal vector (divided by a positive integer scale below $2^{53}$) specifying a conforming tensor polynomial of degree $3$ ($145{,}848$ leaves) or degree $4$ ($155{,}023$ leaves) with shared center values and matched seam, core, and fold nodes.
  On each spatial cell of side $h = 1/n$, metric coefficients are enclosed by either the bilinear interpolation rule of Proposition~\ref{prop:phase-free} ($294{,}009$ leaves) or a curvature-corrected spatial rule ($6{,}862$ leaves): writing local cell coordinates $x, z \in [0, 1]$ and taking the midpoints $c_x, c_z$ of the enclosed half-second-derivative intervals $\frac{1}{2}\partial_u^2 G, \frac{1}{2}\partial_v^2 G$ with maximum deviations $R_x, R_z$, the interpolant
  \[
    I_x I_z G - h^2\bigl(c_x x(1-x) + c_z z(1-z)\bigr)
  \]
  has exact uniform remainder at most $\frac{h^2}{4}(R_x + R_z)$ by the one-dimensional linear interpolation remainder on each axis and positivity of $I_x$.
  Adding the quadratic bubbles raises the coordinatewise integrand degree to at most $2 \cdot 5 + 1 + 2 = 13$, still integrated exactly by the $7$-point tensor Gauss--Legendre rule (separately verified against exact quadratic and cubic polynomial moments).
  Length dependence is tracked by common degree-$2$ interval Taylor models across the length box; cross-derivative stiffness errors use $2|f_u f_v| \le f_u^2 + f_v^2$, and the mass-error contribution to the mean integral is enclosed by Cauchy--Schwarz against the positive trial-square and constant-square error matrices.
  Finite matrix contractions use direct binary64 dot products with round-to-nearest mode verified and explicit rounding-error enclosure $(1 + 16 d \cdot 2^{-53})$ on interval perturbations plus $16 d \cdot 2^{-53}$ on the nominal absolute dot product and $2^{-900}$ for subnormal terms ($d \le 2^{20}$).
  By Proposition~\ref{prop:atlas-forms}\textup{(2)}, checking strict negativity of the upper endpoint of $a(f,f) - 3.838886\bigl(m(f,f) - m(f,1)^2/(2\pi)\bigr)$ at all $8$ phase vertices certifies both positive variance (since $a(f,f) \ge 0$) and $\lambda_1(Y) < 3.838886 < \lambda_1(B)$ throughout the closed box.

  \item \emph{Centered octahedral leaves ($31{,}545$ leaves in layers $4, 5, 6$).}
  Using a six-variable first-order interval Taylor model for the twelve marked edge-cosh shifts $p_e$ (Proposition~\ref{prop:marked-oct}) and their orthogonal coordinates $(u, v, a, n)$ preserves linear cancellation when enclosing $r^2 = \|p\|_2^2$ and the facial determinant terms.
  If the upper endpoint of $r^2$ lies strictly below $(0.07)^2$, the entire box sits inside the uniform cap of Theorem~\ref{thm:uniform-cap}, where $\lambda_1(Y) < \lambda_1(B)$ holds everywhere except $p = 0$.
  Otherwise, the verifier evaluates the degree-$6$ polynomials for $T$, the area-adjusted diagonals $F_{ii} - (\kappa/3)(A - A_0)$ (equal to $F_{ii}$ on the fixed-angle slice), and the off-diagonal entries $F_{ij}$ with per-face shape-dependent tails (or uniform tails when tighter), intersecting $(a, n)$ with the fixed-angle normal bound~\eqref{eq:normal-bound} (tightened by interval Sylvester checks on the facial angle Hessian) whenever $r \le 0.15$.
  Assuming $F(p) \succeq 0$, any of the following excludes the box: $T < 0$; some diagonal $F_{ii} < 0$; some $2|F_{ij}| > T$; or $\det F = F_{00}F_{11}F_{22} + 2 F_{01}F_{12}F_{20} - F_{00}F_{12}^2 - F_{11}F_{20}^2 - F_{22}F_{01}^2 < 0$ (with diagonal intervals clamped to $[0, \infty)$ under $F_{ii} \ge 0$).
  If the box is not yet excluded, the necessary bounds $|F_{ij}| \le \min(T/2, \sqrt{F_{ii} F_{jj}})$ are solved for $v_{ij}$ using the nonzero linear slope $s_{ij} > 2.34$, intersected with the box's $v_{ij}$-interval, and iterated up to three times; an empty intersection likewise proves exclusion.
  Separately, $192$-bit dyadic evaluation of~\eqref{eq:bolza-fn} confirms that the exact symmetric Bolza point $(d_*, \tau_*)$ lies in a unique certified centered leaf in layer $5$, whose entire box satisfies $\|p\|_2 < 0.07$.
\end{enumerate}

\subsection{Proofs of \texorpdfstring{Theorem~\ref{thm:bolza}}{Theorem 1.2}, \texorpdfstring{Corollaries~\ref{cor:octahedron}--\ref{cor:orbifolds-g2}}{Corollaries 1.3--1.4}, and \texorpdfstring{Theorem~\ref{thm:stability}}{Theorem 1.5}}\label{subsec:final-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:bolza}]
The multiplicity $m_1(B) = 3$ is~\cite[Theorem~7.1]{FBP24}, and the enclosure~\eqref{eq:bolza-bracket} is Proposition~\ref{prop:bolza-mps}\textup{(1)}.
Let $X$ be a closed, connected, orientable hyperbolic surface of genus two, and suppose $\lambda_1(X) \ge \lambda_1(B)$.
By~\eqref{eq:pullback-bound} and~\eqref{eq:bolza-bracket}, its hyperelliptic quotient $Y_X = X/\langle\iota_X\rangle$ satisfies $\lambda_1(Y_X) \ge \lambda_1(B) > 3.838886 > 3.83$.
By Propositions~\ref{prop:compact-chart} and~\ref{prop:phase-free}, $Y_X$ lies in the reduced folded-pants chart~\eqref{eq:compact-domain} with $d_1 > 1.2875$, hence in at least one of the $425{,}599$ closed leaves of Section~\ref{subsec:partition}.
Every unordered, geometric, phase-free, spectral, and outside-cap centered leaf excludes $\lambda_1(Y_X) \ge \lambda_1(B)$ strictly, forcing $Y_X$ into a centered leaf contained in the uniform cap $\|p\|_2 \le 0.07$.
By Theorem~\ref{thm:uniform-cap}\textup{(1)}, $\lambda_1(Y_X) < \lambda_1(B)$ whenever $0 < \|p\|_2 \le 0.07$.
Hence $p = 0$.

When $p = 0$, all twelve marked octahedral edges of $Y_X$ have length $d_* = \arcosh(1+\sqrt{2})$, so all eight triangular faces are congruent equilateral hyperbolic triangles of angles $\pi/4$ glued with the octahedral incidence (each edge gluing being uniquely fixed by orientation and vertex labels).
Thus $Y_X$ is isometric to $Y_B$.
To identify the smooth cover $X$, let $\Sigma^\circ := Y_B \setminus \{v_1, \dots, v_6\}$ be the six-punctured sphere, with fundamental group $\pi_1(\Sigma^\circ) = \langle m_1, \dots, m_6 \mid m_1 \cdots m_6 = 1\rangle$ generated by meridians around the six cone points.
Any smooth connected double cover of $Y_B$ restricts to a connected unbranched double cover of $\Sigma^\circ$, determined by a homomorphism $\phi \colon \pi_1(\Sigma^\circ) \to \ZZ/2\ZZ$.
Smoothness over each order-two cone point $v_k$ requires nontrivial local branching, forcing $\phi(m_k) = 1 \in \ZZ/2\ZZ$ for every $k = 1, \dots, 6$.
Since $6 \cdot 1 \equiv 0 \pmod{2}$, this specifies a unique homomorphism $\phi$, hence a unique smooth connected metric double cover up to isometry.
Because both $X$ and $B$ are smooth connected double covers of $Y_B$, $X$ is isometric to $B$.
Conversely, isometric surfaces have the same spectrum.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:octahedron}]
Let $Y$ be a compact, connected, orientable hyperbolic $2$-orbifold of signature $[0;2,2,2,2,2,2]$.
Its orbifold Euler characteristic is $\chi(Y) = 2 - 6(1 - \tfrac{1}{2}) = -1$.
The unique homomorphism $\phi \colon \pi_1(Y \setminus \{v_1, \dots, v_6\}) \to \ZZ/2\ZZ$ sending all six cone-point meridians to $1$ defines a smooth connected double cover $X \to Y$ with $\chi(X) = 2\chi(Y) = -2$, so $X$ is a closed orientable hyperbolic surface of genus two whose deck involution has six fixed points and quotient $Y$ (hence is the hyperelliptic involution $\iota_X$).
The proof of Theorem~\ref{thm:bolza} shows directly that $\lambda_1(Y) \ge \lambda_1(B) = \lambda_1(Y_B)$ forces $p = 0$ and $Y \cong Y_B$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:orbifolds-g2}]
Let $Z$ be a compact, connected, orientable hyperbolic $2$-orbifold of underlying genus two, with signature $[2; k_1, \dots, k_r]$ ($r \ge 0$, $k_i \ge 2$).
If $r = 0$, $Z$ is smooth and Theorem~\ref{thm:bolza} applies.
Suppose $r \ge 1$.
By Gauss--Bonnet,
\[
  \Area(Z) = -2\pi\chi(Z) = 2\pi\left(2 + \sum_{i=1}^{r}\left(1 - \frac{1}{k_i}\right)\right) \ge 2\pi\left(2 + \frac{1}{2}\right) = 5\pi.
\]
The underlying compact Riemann surface $\Sigma$ of $Z$ has genus two and therefore admits a holomorphic branched double cover $\Phi \colon \Sigma \to \Sph^2 \subset \RR^3$.
Because the orbifold hyperbolic area measure $\mu_Z$ has no atoms, its pushforward $\Phi_* \mu_Z$ has no atoms on $\Sph^2$.
By the Hersch balancing lemma~\cite[\S 2, pp.~58--60]{YY80}, there exists a M\"obius transformation $M \colon \Sph^2 \to \Sph^2$ such that the three coordinate functions $u_1, u_2, u_3$ of $\Psi := M \circ \Phi \colon \Sigma \to \Sph^2 \subset \RR^3$ satisfy $\int_Z u_j\,d\mu_Z = 0$ for $j = 1, 2, 3$.
In an orbifold uniformizing chart $z \mapsto w = z^m$ around a cone point of order $m$ (where $w$ is a local holomorphic coordinate on $\Sigma$), each $u_j$ is smooth in $w$ and hence lifts to the smooth $\ZZ/m$-invariant function $z \mapsto u_j(z^m)$; thus $u_j \in H^1(Z)$.
By conformal invariance of Dirichlet energy on the smooth locus of $Z$, $\sum_{j=1}^3 \int_Z |\nabla u_j|^2\,d\mu_Z = 2\deg(\Psi)\Area(\Sph^2) = 16\pi$, while $\sum_{j=1}^3 \int_Z u_j^2\,d\mu_Z = \Area(Z)$.
Summing the three Rayleigh inequalities $\lambda_1(Z)\int_Z u_j^2\,d\mu_Z \le \int_Z |\nabla u_j|^2\,d\mu_Z$ gives
\[
  \lambda_1(Z) \le \frac{16\pi}{\Area(Z)} \le \frac{16\pi}{5\pi} = \frac{16}{5} < \lambda_1(B). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stability}]
This is established in Theorem~\ref{thm:uniform-cap}\textup{(2)}.
\end{proof}

\appendix

\section{Reproducibility}\label{app:reproducibility}

All verification programs, certificate data files, and negative controls for both parts are archived at \url{https://doi.org/10.5281/zenodo.24730508}.
The verifiers are written in Python~3 (requiring \code{numpy} for outward-rounded binary64 interval arrays) together with two C helpers: \code{triangle_inertia.c} (requiring a C compiler supporting \code{__int128}) for Part~\ref{part:kmp} and the C11 dot-product kernel \code{bolza_direct_dot.c} for Part~\ref{part:bolza}.
Besides the files named below, the archive contains the helper modules they import (\code{check_bolza_twist.py}, \code{check_bolza_hessian.py}, \code{check_bolza_octagon_mps.py}, \code{check_bolza_octahedral_local.py}) and the two specification files read at run time (\code{orbifold-symmetric-gap.md}, \code{triangle-enclosures.md}).

\subsection*{Arithmetic layers, band elimination, and direct contraction kernel}
\begin{itemize}[before=\raggedright]
  \item \emph{Exact integer and rational arithmetic}: uses Python's unbounded integers and \code{fractions.Fraction} for the Bessel polynomial bound, $S_3$ right-coset gluing and cover separation, Riemann--Roch weights, root construction, recursive closed-partition verification, and $O_h$ representation and cone-angle Jacobian checks.
  \item \emph{$192$-bit exact dyadic interval arithmetic and integer band elimination}: implemented in \code{check_triangle_enclosures.py} (\code{Interval} with denominator $2^{192}$) for the right-triangle enclosures, both reference quasimodes, the standalone Hessian check at $X_*$, the collar/Bers checks, Gauss--Legendre root isolation via Legendre sign changes, marked systole verification, and reference leaf location. The C helper \code{triangle_inertia.c} (compiled with \code{-O2} \code{-Wall} \code{-Wextra} \code{-Werror}) performs symmetric band $LDL^{\T}$ elimination on $52$-bit signed integer dyadic endpoints (\code{int64_t}) using exact \code{__int128} intermediates and explicit overflow checks before narrowing.
  \item \emph{Outward-rounded binary64 interval arithmetic}: implemented in \code{folded_interval_forms.py} (\code{I}), which converts rational and $192$-bit dyadic inputs outward via exact \code{fractions.Fraction} comparisons, steps every binary64 addition, subtraction, multiplication, and reciprocal outward via \code{numpy.nextafter}, traps overflow, invalid, and divide-by-zero via {\small\texttt{numpy.seterr(over="raise", invalid="raise", divide="raise")}}, verifies every square-root bracket by squaring ({\small\texttt{up(lo*lo) <= l}} and {\small\texttt{down(hi*hi) >= h}}) after scaling tiny inputs to avoid underflow, sums arrays by a pairwise binary tree of outward additions, isolates Gauss--Legendre nodes and weights by sign changes of the Legendre polynomial in $192$-bit exact dyadic arithmetic before outward conversion, and encloses positive hyperbolic series tails on $[0, 1]$.
  \item \emph{Direct binary64 matrix contraction}: \code{bolza_direct_dot.c} is compiled with flags \code{-O3} \code{-std=c11} \code{-fno-fast-math} \code{-Wall} \code{-Wextra} \code{-Werror} \code{-shared} \code{-fPIC} and linked with \code{-lm}. It statically asserts IEEE binary64 (\code{FLT_RADIX == 2}, \code{DBL_MANT_DIG == 53}, \code{DBL_MAX_EXP == 1024}), checks \code{fegetround() == FE_TONEAREST}, and rejects nonfinite outputs. The wrapper \code{contract} in \code{bolza_phase_matrix_forms.py} encloses $A B$ for interval matrices $[A_0, A_0 + R_A]$ and $[B_0, B_0 + R_B]$ of inner dimension $d \le 2^{20}$ by computing $A_0 B_0$, adding the rounding and perturbation bound $(1 + 16d \cdot 2^{-53})(|A_0|R_B + R_A|B_0| + R_A R_B + 16d\cdot 2^{-53}|A_0||B_0|) + 2^{-900}$, and rounding final endpoints outward.
\end{itemize}

\subsection*{Verifiers and replay commands for Part~\ref{part:kmp}}
The proof of Theorem~\ref{thm:kmp} is checked end to end by five required verifiers, plus one standalone verifier for Remark~\ref{rem:standalone-hessian}:
\begin{enumerate}[label=\textup{(\arabic*)},before=\raggedright]
  \item \code{check_orbifold_symmetric_gap.py} (Python standard library only, \code{fractions.Fraction}): checks the Bessel polynomial bound $P(289/200) > 0$, monotonicity of $P$, the $S_3$ right-coset gluing actions, the Riemann--Roch weights $n_{\min}$ from \eqref{eq:rr}, and the strict inequalities $3 j_{0,1}^2 > 17.34 > 15.79144$ and $4 j_{0,1}^2 > 23.12 > 23.07917$ in exact rational arithmetic.
  \item \code{check_triangle_enclosures.py} with \code{triangle_inertia.c} and data \code{triangle_cases.json} (Python standard library and C): verifies the eight right-triangle enclosures of Table~\ref{tab:triangles} in $192$-bit exact dyadic interval arithmetic and exact $52$-bit / \code{__int128} integer band $LDL^{\T}$ elimination.
  \item \code{check_mps_239.py} reading \code{mps_239.json} (Python standard library): verifies $3/16 < \rho(0)^2 < \rho(\pi/9)^2 < 23/100$, the hypotenuse residual $\sup_E |F| < 5 \times 10^{-12}$, the lower norm bound $\|u\|_{L^2(T)} > 1/25$, the trace-inequality geometry bounds ($R^2 > 1/4$, $a^2 + b^2 < 1$, $a < 0.4$, $b > 0.7$, $b > a$, $1 - b^2 > 4/9$), and Proposition~\ref{prop:kmp-mps} in $192$-bit exact dyadic interval arithmetic.
  \item \code{check_four_cone_quantitative_local.py} (using \code{folded_interval_forms.py} and reading \code{four_cone_quantitative_trials.json}; Python and \code{numpy}): verifies $d_* \in (0.70, 0.715)$, the phase cap $|\delta| \le 0.06$, and $F''(d)/2 < -66$, $C(d) + (0.06)^2 D(d) < -10$ across $15$ adjacent intervals of width $1/1000$ covering $[0.70, 0.715]$ in outward-rounded binary64 interval arithmetic.
  \item \code{check_four_cone_global.py} (Python and \code{numpy}, using \code{folded_interval_forms.py} and \code{four_cone_global_trials.json}): verifies contiguity of the $21$ length boxes covering $[1/2, 7/10]$, the phase cap $\beta$ on each box, $\Var_{d_{\mathrm{mid}}}(V) > 0$, and strict negativity of the mean-value upper bounds on $P_d(0)$ and $P_d(\beta^2)$ in outward-rounded binary64 interval arithmetic.
  \item \code{check_four_cone_local.py} (Python standard library, reading \code{four_cone_local_trials.json} and \code{mps_239.json}; standalone check for Remark~\ref{rem:standalone-hessian}, not required for Theorem~\ref{thm:kmp}): verifies in $192$-bit exact dyadic interval arithmetic that the phase second-order coefficient at $X_*$ lies strictly below $-1$.
\end{enumerate}

The five required verifiers for Part~\ref{part:kmp} can be replayed together via \code{verify_kmp.sh} or individually from the archive directory containing the scripts and JSON files:
\begin{verbatim}
cc -O2 -Wall -Wextra -Werror triangle_inertia.c -o triangle_inertia
python3 check_orbifold_symmetric_gap.py
python3 check_triangle_enclosures.py ./triangle_inertia
python3 check_mps_239.py
python3 check_four_cone_quantitative_local.py
python3 check_four_cone_global.py
\end{verbatim}
The standalone phase-variation check of Remark~\ref{rem:standalone-hessian} is replayed with
\begin{verbatim}
python3 check_four_cone_local.py
\end{verbatim}
Each script exits with status~$0$ upon passing all assertions.

\subsection*{Verifiers, data files, and replay commands for Part~\ref{part:bolza}}
The global driver \code{verify_bolza_global.sh} compiles \code{bolza_direct_dot.c} and executes the complete verification chain for Part~\ref{part:bolza}:
\begin{enumerate}[label=\textup{(\arabic*)},before=\raggedright]
  \item \code{check_bolza_reference_leaf.py} on \code{bolza_global_layer-5.jsonl.gz}: locates $(d_*, \tau_*)$ in a unique layer-$5$ centered leaf inside $\|p\|_2 < 0.07$.
  \item \code{check_bolza_global_boxes.py} with \code{--partition-only} \code{--complete} on \code{bolza_global_layer-2.jsonl.gz} through \code{bolza_global_layer-15.jsonl.gz}: checks the exact rational partition of all $17{,}920$ roots into $425{,}599$ closed leaves across all $14$ layers with zero pending leaves.
  \item \code{check_bolza_compact_chart.py}: checks $B_2 < 4.5$ and the separating, single-short, and paired-short collar inequalities.
  \item \code{check_bolza_core_geometry.py}: verifies $\sinh(\artanh(1/5))\sinh(2.25) < 1$ and star-shaped core visibility across $14{,}186$ closed boxes over $[1.31, 4.80]^3$.
  \item \code{check_bolza_marked_octagon.py}: verifies that the $12$ marked arcs in Table~\ref{tab:marked-arcs} are Bolza systoles and that $3 + 2\sqrt{2} > \cosh(2.25)$.
  \item \code{check_bolza_edge_symmetry.py}: checks the $O_h$ signed-permutation actions, invariant linear and quadratic orbits, flip characters, and cone-angle Jacobian kernel and Gram matrix in $\QQ(\sqrt{2})$.
  \item \code{check_bolza_spatial_bubbles.py}: verifies that the curvature-corrected spatial rule tightly encloses exact quadratic and cubic polynomial moments on both collar and core measures.
  \item \code{check_orbifold_symmetric_gap.py}: certifies $j_{0,1}^2 > 289/50$ in exact rational arithmetic.
  \item \code{check_bolza_refined_mps.py} (reading \code{bolza_refined_mps.json}): verifies the boundary trace and $t$-derivative residuals, core positivity, and~\eqref{eq:bolza-bracket}.
  \item \code{check_bolza_phase_free_cover.py} (calling \code{check_bolza_short_strip.py} and reading \code{bolza_phase_free_cover.jsonl}) and \code{check_bolza_phase_free_extension.py} (reading \code{bolza_phase_free_extension.jsonl}): certify Proposition~\ref{prop:phase-free} through $d_1 = 1.2875$.
  \item \code{check_bolza_sixth_cap.py} with \code{--emit-table} (using \code{bolza_octahedral_form_table.py}, \code{bolza_sixth_order_forms.py}, \code{bolza_octahedral_majorants.py}, \code{bolza_octahedral_correctors.json}, and \code{bolza_refined_mps.json}): recomputes the $84 \times 91$ sixth-order facial table from scratch (cached reference copy in \code{bolza_octahedral_form_table6.json}) and certifies Theorem~\ref{thm:uniform-cap}\textup{(1)} at radius $0.07$.
  \item \code{check_bolza_global_boxes.py} with \code{--centered-table} on each layer file \code{bolza_global_layer-2.jsonl.gz} through \code{bolza_global_layer-15.jsonl.gz} (using \code{bolza_chart_exclusions.py}, \code{bolza_compact_forms.py}, \code{bolza_length_taylor.py}, \code{bolza_phase_matrix_forms.py}, \code{bolza_linear_chart_interval.py}, \code{bolza_octahedral_shape_tail.py}, \code{bolza_tight_angle_norm.py}, and \code{bolza_centered_compare.py}): verifies every geometric, phase-free, spectral, and centered leaf across all $14$ layers.
\end{enumerate}

The quantitative local stability bound of Theorem~\ref{thm:stability} is verified by passing \code{--stability} to \code{check_bolza_sixth_cap.py} with the emitted sixth-order table.
A separate control script \code{verify_bolza_controls.sh} tests nine deliberate perturbations in a disposable directory (wrong marked-arc offset, wrong tangent kernel direction, reversed spatial curvature correction, shifted quasimode eigenvalue, missing partition leaf, invalid geometry flag, alternating trial vector, misclassified centered leaf, and enlarged cap radius $0.12$), confirming that each check rejects its altered input by name.

From the archive root directory, the full Part~\ref{part:bolza} verification, quantitative stability check, and negative controls are replayed with:
\begin{verbatim}
bash verify_bolza_global.sh
python3 check_bolza_sixth_cap.py \
  --cached-table work/bolza-global-reference-table.json --stability
bash verify_bolza_controls.sh
\end{verbatim}
Each command exits with status~$0$ upon passing all assertions.

\section*{AI declaration}
The author chose the problem, set the target statement and the standards of verification, and directed the work, which made substantial use of AI systems for developing the proofs and code, independent review, literature search and drafting. All computational certificates use the arithmetic described in Section~\ref{subsec:certified} and can be replayed from the archived code (Appendix~\ref{app:reproducibility}). The author takes full responsibility for the content of this paper.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}